%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{appthm}[lemma]{Theorem}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\op}{\mathrm{op}}

\title{Local minima of ReLU networks with a learned linear skip connection: a counterexample in dimension three and a theorem for orthonormal teachers}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A two-layer ReLU student with a learned linear term is trained on a ReLU teacher with Gaussian inputs. For teacher neurons in a plane, every local minimum of the population loss with non-negative output weights is an exact fit once the student is as wide as the teacher. We show that this does not extend to dimension three: there is a teacher with five neurons in $\mathbb R^3$ for which a local minimum with positive loss exists at every student width at least five. The proof uses finitely many rational inequalities, checked in integer arithmetic with outward rounding, and a splitting argument that passes from one width to all widths. For orthonormal teachers with any number of neurons we prove that every local minimum of a student of the same width is an exact fit, in every dimension. More generally, for a student at least as wide as the teacher, at every local minimum of an orthonormal teacher the student rows span exactly the teacher space, every local minimum with at most as many distinct student lines as teacher neurons is an exact fit, and no local minimum has one more line when every line has at most two nonzero coordinates along the teacher rows. We also give an explicit loss threshold of order $k^{-3}$ in the number $k$ of teacher neurons, independent of the student width, below which every stationary point is an exact fit. In experiments with random starts, the learned linear term solves more runs than one additional neuron with the same number of parameters for teachers of 16 and 32 neurons.
\end{abstract}

\section{Introduction}\label{sec:intro}

\paragraph{Background.}
In the student-teacher setting a student network is trained to reproduce the output of a fixed teacher network of the same kind. The population loss, the expected squared error over the input distribution, is studied because it separates the question of the landscape from sampling effects. A local minimum of this loss with positive value is a spurious local minimum: a point where gradient descent can stop without recovering the teacher. For a two-layer ReLU network a positive output weight can be absorbed into the length of its input row, so the student is a sum of ReLU units $\sigma(w_i^Tx)$ with free rows $w_i$, and a teacher is a sum $\sum_j\sigma(v_j^Tx)$.

\paragraph{What a linear skip connection changes.}
Adding a learned linear term $\ell^Tx$ to the student has a precise effect on the loss. Since $\sigma(z)=(|z|+z)/2$, the difference between student and teacher splits into an even part, built from absolute values, and an odd part, which is linear. For Gaussian inputs these parts are orthogonal, and the learned linear term cancels the odd part exactly. The loss at the best linear term is
\[
\tfrac18\,\E\Big(\sum_i|w_i^TX|-\sum_j|v_j^TX|\Big)^2,
\]
so the question becomes one about sums of absolute values of Gaussian linear forms (Section~\ref{sec:setting} and Appendix~\ref{app:prelim}). This even model has an explicit kernel, and the landscape can be analysed with exact formulas.

\paragraph{Previous best bounds.}
Table~\ref{tab:previous} lists the closest statements known to the author and what is proved here.

\begin{table}[ht]
\centering\small
\begin{tabular}{|p{3.6cm}|p{5.2cm}|p{5.3cm}|}
\hline
Setting & Previous best bound & This paper\\
\hline
Teacher neurons in a plane, learned linear skip, non-negative output weights &
Every local minimum is an exact fit once the student is as wide as the teacher \cite{ZBGL}. &
Does not extend to dimension three (Theorem~\ref{thm:counter}). For orthonormal teachers every local minimum at matched width is an exact fit, in every dimension (Theorem~\ref{thm:ortho}).\\
\hline
Absolute-value model, $d$ orthonormal teacher neurons in $\mathbb R^d$, positive output weights of comparable size &
Truncated gradient descent from random initialization on a network of polynomial width reaches a small population loss with high probability \cite{LMZ}. &
Statements about local minima at every width in the stated range (Theorem~\ref{thm:ortho}).\\
\hline
Teacher with sufficiently separated directions, student width at least that of the teacher &
Gradient descent converges to zero loss once the loss is below a threshold \cite{ZGJ}. &
Explicit threshold for orthonormal teachers, inverse polynomial in the number of teacher neurons and independent of the student width (Theorem~\ref{thm:gap}).\\
\hline
\end{tabular}
\caption{Previous best bounds and the corresponding statements of this paper.}\label{tab:previous}
\end{table}

In \cite{ZBGL} the planar case is proved. The results here treat higher dimension, and they do not contradict it: the teacher of Theorem~\ref{thm:counter} has rows that span $\mathbb R^3$. The existence of a loss threshold below which gradient descent converges, inverse polynomial in the number $k$ of teacher neurons and independent of the student width, follows from \cite{ZGJ} for every separated teacher; Theorem~\ref{thm:gap} gives explicit constants for orthonormal teachers. The paper \cite{ZZZ} concerns the loss of a finite Gaussian sample for planar teachers, while all results here are about the population loss.

\paragraph{Results.}
Let the teacher and the student be
\[
f^*(x)=\sum_{j\le k}\sigma(v_j^Tx),\qquad f(x)=\ell^Tx+\sum_{i\le m}\sigma(w_i^Tx),
\]
with free $\ell\in\mathbb R^d$ and $w_i\in\mathbb R^d$, and let the loss be $\frac12\E(f-f^*)^2$ for standard Gaussian $x$ (Section~\ref{sec:setting}). The four theorems below concern local minima of this loss in all parameters and, in Theorem~\ref{thm:gap}, all stationary points. The first concerns orthonormal teacher rows.

\begin{theorem}[orthonormal teachers]\label{thm:ortho}
Let the teacher rows be orthonormal, $k\le d$ and $m\ge k$.
\begin{enumerate}
\item[(i)] \emph{Matched width.} Every local minimum with at most $k$ distinct student lines is an exact fit. This includes every local minimum for $m=k$, for all $k$ and $d$.
\item[(ii)] \emph{Rank.} At every local minimum the student rows span exactly the space of the teacher rows. So there are at least $k$ distinct student lines, and by (i) a local minimum with positive loss has at least $k+1$. In particular no local minimum with positive loss arises by dividing the rows of a network with at most $k$ distinct lines.
\item[(iii)] \emph{One more line, rows on few coordinates.} For every $k$ and every $m>k$, no local minimum has exactly $k+1$ distinct student lines if each of them has at most two nonzero coordinates along the teacher rows. For $k=3$ there is also none with four lines if the set of lines is invariant under all changes of coordinate signs.
\item[(iv)] \emph{Blocks.} If the teacher rows split into groups of one or two and each student row lies in the span of one group, every local minimum is an exact fit.
\end{enumerate}
\end{theorem}

The second theorem shows that the planar statement does not extend to dimension three.

\begin{theorem}[counterexample]\label{thm:counter}
Let the teacher have the five rows $(0,0,1)$, $(1,-1,1)$, $(-1,2,3)$, $(2,1,0)$, $(-2e,e,0)$.
\begin{itemize}
\item $e=1/100$: for every width $m\ge5$ the loss has a local minimum with positive loss, about $3.37\cdot10^{-6}$.
It comes from a strict local minimum with four rows by dividing the first row into $m-3$ parallel rows of any positive lengths with the same sum.
\item $e=3/200$: at width $m=5$ the loss has a strict local minimum with positive loss, about $7.55\cdot10^{-6}$, where no two student rows are parallel.
\item Both statements hold in every dimension $d\ge3$, with the teacher rows extended by zeros. For $d\ge5$ there is also such a teacher with linearly independent rows, which differs from the one above by two entries $10^{-100}$.
\end{itemize}
\end{theorem}

The proof uses finitely many rational inequalities, which the script \texttt{sim/certify.py} checks in integer arithmetic with outward rounding (Appendix~\ref{app:counter}). The third theorem is an explicit threshold.

\begin{theorem}[loss threshold]\label{thm:gap}
Let the teacher rows be orthonormal, $1\le k\le d$, and let the student have any width. Put $\tau=0.234/\max(k,3)$. At every stationary point with positive loss, in particular at every local minimum with positive loss,
\begin{itemize}
\item the loss is larger than $0.014\,\tau^3$, and
\item for some teacher row $e_j$, every student row makes an angle larger than $\arctan\tau$ with the line $\mathbb Re_j$.
\end{itemize}
For $k\ge3$ the bound on the loss is about $1.8\cdot10^{-4}/k^3$. So a stationary point below it is an exact fit. For $k=3$ the constants are much larger:
\begin{itemize}
\item In $\mathbb R^3$ every stationary point with positive loss has loss larger than $0.0004$, and some teacher line makes an angle with tangent larger than $0.195$ with every student row.
\item The same bounds hold for local minima in every dimension $d\ge3$, since their rows lie in the span of the teacher rows by Theorem~\ref{thm:ortho}\,(ii).
\end{itemize}
\end{theorem}

The fourth theorem gives two sufficient conditions for an exact fit without restriction on the number of lines.

\begin{theorem}[two conditions]\label{thm:restricted}
Let the teacher rows be orthonormal, $k\le d$ and $m\ge k$. A local minimum is an exact fit if one of these conditions holds:
\begin{itemize}
\item After changing signs of student rows and of the coordinate axes given by the teacher, all student coordinates along these axes are non-negative.
\item For unit vectors $u_1,\dots,u_n$ along the distinct lines of the nonzero student rows, the Gram matrix differs from the identity by at most $10^{-5}$ in operator norm. Several student rows may lie on one line.
\end{itemize}
\end{theorem}

All four theorems have complete proofs in the appendices. Appendix~\ref{app:prelim} collects the common tools, Appendix~\ref{app:rank} proves Theorem~\ref{thm:ortho}\,(ii), Appendix~\ref{app:matched} proves (i), Appendix~\ref{app:extra} proves (iii) and (iv), Appendix~\ref{app:counter} proves Theorem~\ref{thm:counter}, Appendices~\ref{app:gap} and~\ref{app:gap3} prove Theorem~\ref{thm:gap}, and Appendix~\ref{app:restricted} proves Theorem~\ref{thm:restricted}. Section~\ref{sec:overview} explains the structure of the arguments, and Section~\ref{sec:experiment} reports an experiment on training.

\section{Setting and notation}\label{sec:setting}

Let $\sigma(z)=\max(z,0)$ and let $X\sim N(0,I_d)$. The teacher is $f^*(x)=\sum_{j\le k}\sigma(v_j^Tx)$ and the student is $f(x)=\ell^Tx+\sum_{i\le m}\sigma(w_i^Tx)$ with free $\ell\in\mathbb R^d$ and free rows $w_i\in\mathbb R^d$. A positive output weight can be absorbed into the length of its row, so the results hold for positive output weights and unit directions. The examples of Theorem~\ref{thm:counter} are also local minima for non-negative output weights. A linear term in the teacher changes nothing. The statements also hold for every rotation-invariant input $X$ with finite nonzero second moment, with every numerical value of the loss multiplied by $\E\|X\|^2/d$ (Lemma~\ref{lem:relu} and Remark~\ref{rem:invariant}).

Put
\[
f_V=\sum_{j=1}^k|v_j^TX|,\qquad f_W=\sum_{i=1}^m|w_i^TX|,\qquad F(W)=\tfrac12\E(f_W-f_V)^2 .
\]
By Lemma~\ref{lem:relu} the loss $\frac12\E(f-f^*)^2$ at the best $\ell$ is $F(W)/4=\frac18\E(f_W-f_V)^2$. We call $F(W)/4$ \emph{the loss} and $F(W)=0$ an \emph{exact fit}; then $f_W=f_V$ everywhere. A \emph{local minimum} is a local minimum of $F$ on the space of all raw rows $(w_1,\dots,w_m)\in\mathbb R^{md}$. It is a local minimum of the loss of the student with learned $\ell$ in all parameters, by Lemma~\ref{lem:relu}. A \emph{stationary point} is a point at which the loss is differentiable with zero gradient in all parameters. Appendix~\ref{app:gap} uses the weaker condition \eqref{f:eq1}, which holds at every local minimum. A \emph{line} of a nonzero row is the unoriented line through the origin spanned by it; the number of \emph{distinct student lines} counts these. A teacher is \emph{orthonormal} if $v_j=e_j$ for $j\le k\le d$ after an orthogonal change of coordinates.

For a row $w_i=r_iu_i$ with $r_i>0$ and $\|u_i\|=1$ we write $G_{ij}=u_i^Tu_j$. The following functions are used throughout: with $P=\pi/2$ and $\gamma=P-1$,
\begin{gather*}
s(c)=\sqrt{1-c^2},\quad\alpha(c)=\arcsin c,\quad\kappa(c)=s(c)+c\,\alpha(c),\quad\phi=\kappa-1,\\
b(c)=\frac{\alpha(c)}{c}-1\ (b(0)=0),\quad T(c)=\alpha(c)-c .
\end{gather*}
Two nonzero rows $a=ru$ and $a'=tv$ with $c=u^Tv$ satisfy $\E|a^TX||a'^TX|=rt\,\kappa(c)/P$ (Lemma~\ref{lem:kernel}). Put $\mathcal F=PF$. Symbols that occur in one appendix only are defined there and are local to it.

\section{Overview of the proofs}\label{sec:overview}

\subsection{Tools for all results}

The function $F$ is an explicit expression in the rows. By Lemma~\ref{lem:kernel}, the mixed moment of two absolute values of Gaussian linear forms at angle $\arccos c$ is a multiple of $\kappa(c)=\sqrt{1-c^2}+c\arcsin c$, and the first and second derivatives of this kernel are explicit (equation \eqref{eq:kernel-derivs}); they are continuous at every pair of nonzero rows, including parallel ones. Stationarity at a nonzero row then says that the residual correlation and its spherical gradient vanish (Lemma~\ref{lem:stationary}). Summing these conditions shows that a local minimum with positive loss has no zero row. The second variation splits into a Gauss-Newton term and a residual term $\sum_iz_i^TN_iz_i$ (equation \eqref{eq:second-variation}).

Three structural facts are used repeatedly. First, rows on a common line can be merged into one row, and a local minimum stays a local minimum (Lemma~\ref{lem:merging}). Second, the converse holds under a curvature condition: if the merged row has a residual Hessian that is positive definite on its orthogonal complement, the row can be divided into any finite number of parallel rows with prescribed positive proportions, and the result is again a local minimum (Lemma~\ref{lem:splitting}). Necessarily the residual Hessian is positive semidefinite at a repeated line (Lemma~\ref{lem:necessity}). Third, at every local minimum all rows lie in the span of the teacher rows (Proposition~\ref{prop:confinement}); the proof scales the component of the input orthogonal to the teacher span and differentiates twice.

\subsection{The counterexample}

The five teacher rows of Theorem~\ref{thm:counter} have a short fifth row, $(-2e,e,0)$. For $e=3/200$, a rational centre $W_0$ with five rows is used. Interval arithmetic with integers and outward rounding certifies, on a box of radius $10^{-45}$ around $W_0$, that the gradient of $\mathcal F$ at $W_0$ is smaller than $10^{-90}$ and that the Hessian exceeds $10^{-20}I$ throughout the box. A ball argument then gives a unique stationary point with positive definite Hessian in the box, which is a strict local minimum. Its loss is positive because an exact fit would have to reproduce the kink of the teacher across the hyperplane perpendicular to each teacher row, and no student row lies on the first teacher line. For $e=1/100$ the same first four teacher rows are used, and the certificate is for a minimum with four rows, with a residual Hessian that is positive definite on the orthogonal complement of the first row. By Lemma~\ref{lem:splitting}, dividing the first row into $m-3$ parallel rows gives a local minimum at every width $m\ge5$. Padding with zero coordinates is handled by a symmetry argument, and for $d\ge5$ two entries $10^{-100}$ make the teacher rows linearly independent. The full argument, including the data, is in Appendix~\ref{app:counter}.

\subsection{Orthonormal teachers}

For an orthonormal teacher and student rows in the teacher span, stationarity becomes a system in the lengths $r_i$ and the unit vectors $u_i$: a radial equation $\sum_jr_j\phi(G_{ij})=\delta+A_i$ and a tangential equation for the vector $Z_i$ built from the coordinates of $u_i$, where $\delta=k-\sum_ir_i$ (Lemma~\ref{lem:equations}). The functions $b$ and $\phi(t)/t^2$ have power series with non-negative coefficients in $t^2$, which gives sharp two-sided bounds on all scalar quantities (Lemma~\ref{lem:series}).

\emph{Rank (Theorem~\ref{thm:ortho}\,(ii)).} If the rows do not span the teacher space, choose a direction $z$ in the teacher space orthogonal to all rows and a linear dependence $\sum_ia_iu_i=0$. Varying row $i$ by $a_iz$ is a direction along which the Hessian is negative: the quadratic form is bounded by $-0.07\sum_ia_i^2/r_i$ (Proposition~\ref{prop:rank}).

\emph{Matched width (Theorem~\ref{thm:ortho}\,(i)).} After merging, a positive-loss minimum with at most $k$ lines has exactly $k$ independent rows, so it suffices to show that independent stationary rows with positive semidefinite Hessian are signed coordinate vectors. The proof proceeds in steps, each using the Hessian along a specific direction. (1) The Gram matrix $G$ of the unit rows has least eigenvalue larger than $0.107$; the variation by an eigenvector is combined with a finite interval check over the range of possible values of the eigenvalue. (2) Every row has an entry larger than $0.855$ in magnitude; otherwise a common rotation of all rows in the plane of a row and the coordinate axis of its largest entry has positive attraction curvature, which contradicts positive semidefiniteness of the Hessian. (3) A trace inequality and a weighted combination of the rotation inequalities with the tangential equations show that all rows are axes. The last step is a finite check over $817$ cells of squared maxima, with exact rational arithmetic (Appendix~\ref{app:matched}).

\emph{One more line and blocks (Theorem~\ref{thm:ortho}\,(iii), (iv)).} When a block of two teacher coordinates contains lines in a plane, the residual equation is an ordinary differential problem on the circle of line angles, solved with explicit Green-type test functions. For two lines the Hessian test leaves only the axes; for more lines the total length inside the plane deviates from two with the sign of $\delta$, and this is incompatible across blocks. For $k+1$ lines supported on at most two coordinates each, a graph on the coordinates reduces the possibilities to a triangle, excluded by a determinant, and a path of three coordinates with four lines, excluded by a negative rotation. For $k=3$ with sign-invariant sets of lines, the remaining case is a dense line with its four sign changes, excluded by a second-order rotation argument.

\subsection{The loss threshold}

Consider the residual $f_W-f_V$. For each teacher coordinate $e_j$ and each $0<t\le0.078$ a centred test function $Q_j(t)$ is built, with two properties: its inner product with the residual is bounded below by a constant times $t^3$ if every student line makes an angle with $e_j$ whose tangent is at least $t$, and its squared norm is at most a constant times $t^3$. Cauchy-Schwarz then gives the loss bound. If instead every teacher axis has a student line within tangent $\tau$, stationarity allows one to replace $|X_j|$ by a local term $D_j$ that lives where the nearest line separates the signs, and a convexity argument on half lines replaces $D_j$ by a small function $G_j$ with known moments. Summing over $j$, the test functions pair with the replacements in a way that forces all replacements to vanish, so the loss is zero (Appendix~\ref{app:gap}). For $k=3$ the same structure is used with sharper test functions on the sphere, and the scalar inequalities are certified by interval arithmetic (Appendix~\ref{app:gap3}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.5]
\fill[gray!20] (0,0) -- (70:1.25) -- (110:1.25) -- cycle;
\fill[gray!20] (0,0) -- (250:1.25) -- (290:1.25) -- cycle;
\draw[dashed] (70:-1.25) -- (70:1.25);
\draw[dashed] (110:-1.25) -- (110:1.25);
\draw[thick] (90:-1.3) -- (90:1.3) node[above] {teacher line $\mathbb Re_j$};
\draw (40:-1.25) -- (40:1.25);
\draw (150:-1.25) -- (150:1.25);
\node[right] at (40:1.25) {student line};
\node[left] at (150:1.25) {student line};
\node at (0.0,0.62) {\small cone};
\end{tikzpicture}
\caption{Schematic picture in one plane, with angles exaggerated. The dashed lines bound the cone of half-angle $\arctan\tau$ around the teacher line $\mathbb Re_j$. Theorem~\ref{thm:gap} says that at a stationary point with positive loss, for some $j$ no student line lies in this cone.}
\end{figure}

\subsection{The two conditions}

For Theorem~\ref{thm:restricted}, the first condition reduces to the second: non-negative coordinates and the tangential equation force distinct lines to be orthogonal. Under the second condition the Gram matrix of the unit rows is close to the identity, and the matrix form of the tangential equation is a small perturbation of a linear equation. It shows first that rows with a large coordinate lie close to the axes, then that the block of large rows is exactly the identity, and a common rotation excludes any remaining block (Appendix~\ref{app:restricted}).

\section{Experiment}\label{sec:experiment}

\paragraph{Protocol.}
Teachers with $k$ unit rows in $\mathbb R^k$, orthonormal or drawn uniformly at random (a new teacher for every start), are learned with Adam and the exact population gradient. Each run uses $10000$ steps, step size $0.01$ with linear decay over the second half, output weights $1$, student rows drawn from $N(0,I/k)$, and $\ell=0$ at the start. The Adam parameters are $\beta_1=0.9$, $\beta_2=0.999$ and $\epsilon=10^{-10}$. For a given teacher and start, the student of width $k+j$, $j\in\{0,1,2\}$, uses the first $k+j$ of $k+2$ drawn rows. A run counts as solved if the final loss is below $10^{-6}$ times the variance of the teacher output. The skip has $k$ parameters, as many as one additional neuron. The table gives the number of solved runs out of $50$.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{|l|r|ccc|cc|cc|cc|}
\hline
 & & \multicolumn{3}{c|}{no skip} & \multicolumn{2}{c|}{learned skip} & \multicolumn{2}{c|}{fitted skip} & \multicolumn{2}{c|}{frozen skip}\\
Teacher & $k$ & $m=k$ & $k+1$ & $k+2$ & $k$ & $k+1$ & $k$ & $k+1$ & $k$ & $k+1$\\
\hline
orthonormal & 8 & 44 & 50 & 50 & 50 & 50 & 0 & 0 & 12 & 13\\
orthonormal & 16 & 11 & 42 & 50 & 50 & 50 & 0 & 0 & 1 & 3\\
orthonormal & 32 & 0 & 8 & 50 & 50 & 50 & 0 & 0 & 0 & 0\\
random & 8 & 38 & 44 & 46 & 49 & 50 & 0 & 0 & 2 & 3\\
random & 16 & 8 & 34 & 36 & 49 & 50 & 0 & 0 & 0 & 0\\
random & 32 & 1 & 12 & 19 & 50 & 50 & 0 & 0 & 0 & 0\\
\hline
\end{tabular}
\caption{Solved runs out of $50$. In each group of columns the entries are for student widths $m=k$, $k+1$ (and $k+2$ without skip).}
\end{table}

\begin{itemize}
\item Learned skip at width $k$ against no skip at width $k+1$, with the same number of parameters: for $k=16$ and $32$ and both kinds of teachers the $95\,\%$ Wilson intervals of the success rates are disjoint, in favour of the skip. For $k=8$ they overlap.
\item For orthonormal teachers two additional neurons also solve all runs. For random teachers with $k=32$ they solve $19$ of $50$.
\item ``Fitted skip'' is the least-squares linear fit of the teacher, held fixed. With it a zero loss would need student rows that sum to zero, which these widths do not allow in general. ``Frozen skip'' is learned during the first $1000$ steps and then held fixed.
\end{itemize}

\paragraph{End points of training for the teachers of Theorem~\ref{thm:counter}.}
The minima of Theorem~\ref{thm:counter} are shallow, and training rarely ends in them. For the two teachers of the theorem, $200$ random starts and $100000$ steps at width $5$, one run ends at the minimum for $e=1/100$ and none at the strict minimum for $e=3/200$. Two runs for $e=1/100$ and $13$ runs for $e=3/200$ reach an exact fit. A run counts as ending at the certified minimum if, after merging its rows onto the nearest line of the centre, all angles and all entries differ from the centre by less than $10^{-3}$, and as an exact fit if the loss is below $10^{-9}$ times $\E f^{*2}$. The others are still at a small positive loss, about $1.5\cdot10^{-7}$ and $3.3\cdot10^{-7}$ times $\E f^{*2}$ in the median, where the landscape is very flat. These end points are not claimed to be local minima. The numbers for width $8$ are in the file \texttt{sim/\allowbreak trap\_training.txt} of reference~\cite{LAIF}.

\paragraph{Reproducibility.}
The scripts \texttt{sim/\allowbreak skip\_experiment.py} and \texttt{sim/\allowbreak trap\_training.py} use fixed seeds. The output file \texttt{skip\_experiment.json} holds all final losses. All of these are in reference~\cite{LAIF}. The first script compares the loss with a Monte Carlo estimate and the gradient with a finite difference in assertions.

\section{Limits and open cases}\label{sec:limits}

\begin{itemize}
\item Theorem~\ref{thm:counter} gives teachers with five neurons. It makes no statement about typical teachers or about fewer than five neurons.
\item For orthonormal teachers only the cases of Theorems~\ref{thm:ortho} and~\ref{thm:restricted} are covered. Local minima with more than $k$ distinct student lines, which need $m>k$, are covered only under the conditions of Theorem~\ref{thm:restricted} and of parts (iii) and (iv) of Theorem~\ref{thm:ortho}. Whether a local minimum with more than $k$ distinct lines exists at a width $m>k$ for an orthonormal teacher is not settled by the results above. Such a minimum would have positive loss, since an exact fit has exactly $k$ lines.
\item The experiment uses the population gradient, output weights $1$ and $k\le32$.
\item The proofs are written out in full and are not formalized in Lean. The finite calculations in Appendices~\ref{app:counter}, \ref{app:matched}, \ref{app:gap} and~\ref{app:gap3} are checked by Python programs with exact integer or rational arithmetic, not by a proof assistant.
\end{itemize}

\section*{Use of AI}

The results, the proofs and the text were developed with the help of Claude (Anthropic). The author chose the problem and is responsible for the content.

\appendix
\input{appA}
\input{appB}
\input{appC}
\input{appD}
\input{appE}
\input{appF}
\input{appG}
\input{appH}
\end{document}

%% file: appA.tex
\section{Preliminaries}\label{app:prelim}

This appendix collects the tools used by all later appendices. The notation is that of Section~\ref{sec:setting}: $X\sim N(0,I_d)$, teacher rows $v_1,\dots,v_k$, student rows $w_1,\dots,w_m$, $f_V=\sum_j|v_j^TX|$, $f_W=\sum_i|w_i^TX|$, $F(W)=\frac12\E(f_W-f_V)^2$, $P=\pi/2$, $\gamma=P-1$, $s(c)=\sqrt{1-c^2}$, $\alpha(c)=\arcsin c$, $\kappa(c)=s(c)+c\,\alpha(c)$, $\phi=\kappa-1$, $b(c)=\alpha(c)/c-1$ with $b(0)=0$, $T(c)=\alpha(c)-c=c\,b(c)$, and $\mathcal F=PF$. A local minimum is a local minimum of $F$ on the space of all raw rows $(w_1,\dots,w_m)\in\R^{md}$. A nonzero row $w_i$ is written $w_i=r_iu_i$ with $r_i>0$ and $\|u_i\|=1$.

\subsection{Reduction to absolute values}\label{sec:reduction}

\begin{lemma}\label{lem:relu}
Let $\sigma(z)=\max(z,0)$, let the teacher be $g^*(x)=\sum_{j\le k}\sigma(v_j^Tx)+a_V^Tx$ with a fixed $a_V\in\R^d$, and let the student be $g(x)=\ell^Tx+\sum_{i\le m}\sigma(w_i^Tx)$ with free $\ell\in\R^d$ and $w_i\in\R^d$. For $X\sim N(0,I_d)$,
\[
\tfrac12\E(g-g^*)^2=\tfrac14F(W)+\tfrac12\Big\|\ell-a_V+\tfrac12\Big(\sum_iw_i-\sum_jv_j\Big)\Big\|^2 .
\]
Consequently $\min_\ell\frac12\E(g-g^*)^2=F(W)/4$. A pair $(W,\ell)$ is a local minimum (stationary point) of the left side if and only if $W$ is a local minimum (stationary point) of $F$ and the second term vanishes. The linear term of the teacher changes nothing.
\end{lemma}

\begin{proof}
Since $2\sigma(z)=|z|+z$, the difference $g-g^*$ equals $\frac12(f_W-f_V)+\beta^TX$ with $\beta=\ell-a_V+\frac12(\sum_iw_i-\sum_jv_j)$. The first term is even in $X$ and the second is odd, so they are orthogonal in $L^2$. The map $(W,\ell)\mapsto(W,\beta)$ is an invertible affine map. The loss in the new coordinates is $F(W)/4+\|\beta\|^2/2$, which gives all assertions: at a local minimum $\beta=0$ by varying $\ell$ with $W$ fixed, and $W$ is a local minimum of $F$ because $(W',\ell')$ with $\beta=0$ is available for every $W'$ near $W$. The converse is the same computation. The argument for stationary points is identical.
\end{proof}

\begin{remark}\label{rem:invariant}
A positive output weight $c_i$ on a unit direction $u_i$ is absorbed into the row, $c_i\sigma(u_i^Tx)=\sigma(c_iu_i^Tx)$. The map from weights and directions to rows is continuous, so a local minimum in raw rows is a local minimum in the mass and direction parametrization. Conversely, at positive weights a local minimum in that parametrization is a local minimum in raw rows, because $(c,u)\mapsto cu$ is a homeomorphism onto the nonzero rows. For an input $X=\varrho\Theta$ whose law is rotation invariant, with $\Theta$ uniform on the sphere independent of $\varrho$ and $0<\E\|X\|^2<\infty$, the squared error is homogeneous of degree two in $X$. Averaging over $\Theta$ multiplies every loss by $\E\|X\|^2/d$ relative to the Gaussian input. Hence all statements about local minima and stationary points of Section~\ref{sec:intro} hold for such inputs.
\end{remark}

\subsection{The kernel}\label{sec:kernel}

For $a=ru$ and $a'=tv$ with $r,t>0$ and unit vectors $u,v$, put $c=u^Tv$, $s=s(c)$, $p=v-cu$, $q=u-cv$, and
\[
\mathcal K(a,a')=P\,\E|a^TX|\,|a'^TX|,\qquad \mathcal K(a,a')=0\ \text{if an argument is zero}.
\]

\begin{lemma}[kernel]\label{lem:kernel}
For nonzero arguments $\mathcal K(a,a')=rt\,\kappa(c)$. The function $\mathcal K$ is twice continuously differentiable on pairs of nonzero arguments, and
\begin{equation}\label{eq:kernel-derivs}
\mathcal K_a=t\,(s\,u+\alpha(c)\,v),\quad
\mathcal K_{aa}=\frac tr\Big[s\,(I-uu^T)+\frac{pp^T}{s}\Big],\quad
\mathcal K_{aa'}=\alpha(c)\,I+s\,uv^T+\frac{pq^T}{s}.
\end{equation}
Quotients with $s=0$ mean zero.
\end{lemma}

\begin{proof}
Only the plane spanned by $u$ and $v$ matters. With $\theta=\arccos c$ and polar coordinates in this plane, where the squared radius has mean two,
\[
\E|a^TX||a'^TX|=\frac{rt}{\pi}\int_0^{2\pi}|\cos z\cos(z-\theta)|\,dz
=\frac{2rt}{\pi}\int_{-\pi/2}^{\pi/2}|\cos z\cos(z-\theta)|\,dz .
\]
On $[-\pi/2,\pi/2]$ the product is negative up to $\theta-\pi/2$ and nonnegative afterwards. Write it as $(\cos\theta+\cos(2z-\theta))/2$. Its integral over the whole interval is $\frac\pi2\cos\theta$ and over $[-\pi/2,\theta-\pi/2]$ it is $\frac12(\theta\cos\theta-\sin\theta)$. Changing the sign on the negative part gives $\sin\theta+(\frac\pi2-\theta)\cos\theta=s+c\,\alpha(c)=\kappa(c)$, and the factor $2/\pi=1/P$ gives the formula. The collinear cases follow directly.

Let $\mathcal N$ be the open set of pairs $(a,a')$ of nonzero arguments. On $\mathcal N$ the maps
$u=a/|a|$, $v=a'/|a'|$, $c=u^Tv$, $s=s(c)$ are $C^\infty$ where $|c|<1$, and $\mathcal K=|a||a'|\kappa(c)$.

\emph{Step 1: pairs with $|c|<1$.} Here $\kappa$ is analytic with $\kappa'=\alpha$ and $\alpha'=1/s$, so $\mathcal K$
is $C^\infty$ on $\{|c|<1\}$. With $r=|a|$, $t=|a'|$ one has $\partial_au=(I-uu^T)/r$, $\partial_ac=p^T/r$,
$\partial_{a'}c=q^T/t$, $\partial_{a'}t=v^T$, $\partial_as=-(c/s)\,p^T/r$ and $\partial_{a'}s=-(c/s)\,q^T/t$. Since
$\kappa-c\alpha=s$ and $p=v-cu$,
\[
\mathcal K_a=t\,[\kappa(c)\,u+\alpha(c)\,p]=t\,(s\,u+\alpha(c)\,v)=s\,t\,u+\alpha(c)\,a'.
\]
Differentiating once more in $a$ gives $\frac tr\big[s(I-uu^T)-\frac cs\,u\,p^T+\frac1s\,v\,p^T\big]
=\frac tr\big[s(I-uu^T)+\frac1s\,pp^T\big]$, and in $a'$ gives $s\,uv^T-\frac cs\,uq^T+\alpha(c)I+\frac1s\,vq^T
=\alpha(c)I+s\,uv^T+\frac1s\,pq^T$. This is \eqref{eq:kernel-derivs}.

\emph{Step 2: an expansion of $\kappa$ at $c=1$.} Put $w=1-c\in[0,2)$. For $0<w<2$ we have
$\alpha(1-w)=P-\arccos(1-w)$ and $\arccos(1-w)=2\arcsin\sqrt{w/2}=\sqrt{2w}\,\psi(w)$, where
$\psi(w)=\sum_{l\ge0}c_l(w/2)^l$ is the power series of $\arcsin(z)/z$ in $z^2=w/2$ (the $c_l$ of
Lemma~\ref{lem:series}); it converges for $|w|<2$. The function $w\mapsto\kappa(1-w)$ is continuous on $[0,2)$ with
$\kappa(1)=P$, and its derivative for $0<w<2$ is $-\alpha(1-w)=-P+\sqrt{2w}\,\psi(w)$. Integrating from $0$,
\[
\kappa(1-w)=P-Pw+w^{3/2}\,\Psi(w),\qquad
\Psi(w)=\sqrt2\int_0^1\tau^{1/2}\psi(w\tau)\,d\tau=\sqrt2\sum_{l\ge0}\frac{c_l\,(w/2)^l}{l+3/2},
\]
and $\Psi$ is real analytic on $(-2,2)$.

\emph{Step 3: $C^2$ at collinear points with $c=1$.} Let $y=u-v$. Then $2w=|u-v|^2=|y|^2$, so
$w^{3/2}=2^{-3/2}|y|^3$ and, on $\mathcal N_+=\{c>-1\}$,
\[
\mathcal K=|a||a'|\Big[P-\tfrac P2|y|^2+2^{-3/2}\,|y|^3\,\Psi\big(\tfrac12|y|^2\big)\Big].
\]
The function $\Theta(y)=|y|^3$ is $C^2$ on $\R^d$: $\nabla\Theta=3|y|\,y$ and $\nabla^2\Theta=3|y|I+3\,yy^T/|y|$ for $y\ne0$,
both are continuous, $|\nabla\Theta(y)|=3|y|^2$ and $\|\nabla^2\Theta(y)\|\le6|y|$, so $\nabla\Theta(0)=0$ and $\nabla^2\Theta(0)=0$ exist
and are the limits. All other factors are $C^\infty$ on $\mathcal N_+$ ($y$ is a smooth function of $(a,a')$). Hence $\mathcal K$ is $C^2$
on $\mathcal N_+$, including the points with $c=1$.

\emph{Step 4: $c=-1$, and the formulas at collinear pairs.} Since $\kappa$ is even, $\mathcal K(a,-a')=\mathcal K(a,a')$. The pair
$(a,a')$ lies in $\mathcal N_-=\{c<1\}$ if and only if $(a,-a')\in\mathcal N_+$, so $\mathcal K$ is $C^2$ on $\mathcal N_-$ as well. As
$\mathcal N=\mathcal N_+\cup\mathcal N_-$, $\mathcal K$ is $C^2$ on $\mathcal N$. If $d\ge2$, the set $\{|c|<1\}$ is dense in $\mathcal N$, and the
continuous second derivatives of $\mathcal K$ agree there with \eqref{eq:kernel-derivs}. The right sides of \eqref{eq:kernel-derivs} have limits at
a collinear pair (the terms $pp^T/s$, $pq^T/s$ have norm $s\to0$, and $s\,u$, $s(I-uu^T)\to0$), namely $\mathcal K_a=t\,\alpha(c)v$,
$\mathcal K_{aa}=0$, $\mathcal K_{aa'}=\alpha(c)I=\pm PI$, which are the values given by the convention that quotients with $s=0$ mean
zero. Since a continuous function equals the limit of its values on a dense set, \eqref{eq:kernel-derivs} holds on all of $\mathcal N$.
For $d=1$ every pair is collinear and $\mathcal K=P\,|a||a'|$, for which the three formulas are immediate.
\end{proof}

\subsection{Stationarity and zero rows}\label{sec:stationarity}

Fix $W$ and put $h(a)=\E[(f_V-f_W)|a^TX|]$, a function homogeneous of degree one in $a$. By the first variation under the expectation, dominated locally by a constant times $\|X\|^2$, the raw gradient of $F$ at a nonzero row $w_i$ is $-\nabla h(w_i)$.

\begin{lemma}[stationarity]\label{lem:stationary}
If $W$ is a stationary point of $F$, in particular a local minimum, then $\nabla h(w_i)=0$ for every nonzero row $w_i$. Consequently $h(w_i)=0$ (the residual correlation vanishes) and the gradient of $h$ on the unit sphere vanishes at $u_i$. Moreover $\E[(f_V-f_W)f_W]=0$ and $\sum_jh(v_j)=2F(W)$. At a local minimum with $F(W)>0$ there is no zero row.
\end{lemma}

\begin{proof}
The first assertion is the vanishing of the gradient. Homogeneity of degree one gives $h(w_i)=w_i^T\nabla h(w_i)=0$, and the tangential part of the gradient is the spherical gradient. Summing $h(w_i)=0$ over $i$ gives $\E[(f_V-f_W)f_W]=0$. Hence $\sum_jh(v_j)=\E[(f_V-f_W)f_V]=\E[(f_V-f_W)^2]=2F$. Suppose $F>0$. Then $h(v_j)>0$ for some $j$. If a row were zero, replacing it by $\tau v_j$ would change the loss by $-\tau h(v_j)+\tau^2\|v_j\|^2/2$, which is negative for small $\tau>0$, and a local minimum is excluded.
\end{proof}

\subsection{Second variation, merging and splitting}\label{sec:splitting}

Let all rows be nonzero and put $N_i=-\nabla^2h(w_i)$. For a perturbation $Z=(z_1,\dots,z_m)$ of the rows,
\begin{equation}\label{eq:second-variation}
D^2F[Z,Z]=\E\Big(\sum_i\sgn(w_i^TX)\,z_i^TX\Big)^2+\sum_iz_i^TN_iz_i .
\end{equation}
Indeed the mixed derivative of the kernel follows by differentiating once in each argument under the expectation, where the difference quotients are bounded by products of linear absolute values, and the remaining terms are the pure derivatives of Lemma~\ref{lem:kernel}. The diagonal block of the Hessian is thus $I+N_i$. Since $h$ is homogeneous of degree one, $\nabla^2h$ is homogeneous of degree $-1$ and $N_iw_i=0$. The bilinear form belonging to \eqref{eq:second-variation} has the residual part $\sum_iz_i^TN_iz'_i$, block diagonal in the rows.

\begin{lemma}[merging]\label{lem:merging}
Let $W$ be a local minimum with nonzero rows. Orient the rows on a common line alike (changing the sign of a row does not change $F$) and replace them by one row, their sum, on that line. The resulting network, of smaller width, is a local minimum of $F$.
\end{lemma}

\begin{proof}
Let $\tilde W'$ be close to the merged network. Split each merged row $y'$ into rows $\lambda_iy'$ with the fixed positive proportions $\lambda_i=\|w_i\|/\|\tilde y\|$ of the original rows, with the original signs restored. The lifted network is close to $W$ and has the same output as $\tilde W'$. Hence $F(\tilde W')\ge F(W)=F(\tilde W)$.
\end{proof}

\begin{lemma}[necessary condition at a repeated line]\label{lem:necessity}
Let $W$ be a local minimum with nonzero rows, and let two rows lie on one line. Then the residual Hessian $N_w$ of the merged row $w$ on this line is positive semidefinite.
\end{lemma}

\begin{proof}
Orient the two rows alike, $w_1=\rho_1\bar w$ and $w_2=\rho_2\bar w$ with a unit $\bar w$, and perturb them by $z$ and $-z$. The first-order outputs cancel, so the first term of \eqref{eq:second-variation} vanishes. The residual forms are $z^TN_{w_1}z+z^TN_{w_2}z=(\rho_1^{-1}+\rho_2^{-1})z^TN_{\bar w}z$, a positive multiple of $z^TN_{\bar w}z$ by homogeneity. The second derivative of $F$ along this direction is nonnegative at a local minimum. The assertion follows since $N_w$ is a positive multiple of $N_{\bar w}$, again by homogeneity. (For two copies of one row $w/2,w/2$ this is the statement that the change of the loss under $w/2+z,\,w/2-z$ is $2z^TN_wz+o(\|z\|^2)$.)
\end{proof}

\begin{lemma}[finite splitting]\label{lem:splitting}
Let $W$ be a local minimum with all rows nonzero, let $w$ be one of its rows, and assume that $N_w$ is positive definite on $w^\perp$. Then for every finite number $n_0$ of positive proportions $a_1,\dots,a_{n_0}$ with $\sum a_j=1$, the network obtained by replacing $w$ by the $n_0$ rows $a_jw$ is a local minimum.
\end{lemma}

\begin{proof}
For a nearby configuration, write its copies as $a_jy+z_j$, where $y$ is the sum of the copies, $z_j\perp y$, $\sum_jz_j=0$, $\sum_ja_j=1$, and $a_j>0$ by continuity. Compare it with the configuration whose copies are $a_jy$, all other rows being kept. The latter is a configuration of the merged network near $W$. Its loss is at least that of $W$, since $W$ is a local minimum (by Lemma~\ref{lem:merging}, the merged network is a local minimum). The linear variation from one configuration to the other cancels because $\sum_jz_j=0$ and $\nabla h(a_jy)=\nabla h(y)$. At the configuration with copies $a_jy$ the quadratic form of the Hessian in the deviations $z_j$ is $\sum_jz_j^TN_yz_j/a_j$, by \eqref{eq:second-variation}: the first term vanishes because $\sum_jz_j=0$, and $N_{a_jy}=N_y/a_j$. The residual is computed at the nearby merged network. By continuity and compactness this form is uniformly positive on unit deviations of the stated kind, and by continuity of the full Hessian this also holds along sufficiently short comparison segments. All rows are nonzero here, so the Hessian is continuous. Taylor's formula and local minimality of the merged network give the claim.
\end{proof}

\subsection{Confinement to the span of the teacher}\label{sec:confinement}

\begin{proposition}[confinement]\label{prop:confinement}
Let $\mathcal V=\operatorname{span}(v_1,\dots,v_k)$. At every local minimum of $F$ all student rows lie in $\mathcal V$.
\end{proposition}

\begin{proof}
Zero rows lie in $\mathcal V$ and can be held fixed and omitted. Let $q=\dim\mathcal V$ and $\nu=d-q$, and assume $\nu>0$. Write $X=(x,y)$ with $x$ in $\mathcal V$ and $y$ in $\mathcal V^\perp$. Replace every student row $(\xi_i,\eta_i)$ by $(\xi_i+B^T\eta_i,(1+t)\eta_i)$, so that the student output becomes a function of $x$ and $(1+t)y+Bx$, where $B$ is a $\nu\times q$ matrix. The teacher is unchanged. Let $J(t,B)$ be the resulting loss and put $S=\|y\|^2$, $\psi=(f_W-f_V)^2/2$ at the original rows. Changing variables in the Gaussian integral, the density of the new argument in $y$ is proportional to $(1+t)^{-\nu}\exp(-\|y-Bx\|^2/(2(1+t)^2))$. Near zero the derivatives of the integrand through order two are bounded by a polynomial times a decaying Gaussian in both variables, so $J$ is twice differentiable under the integral. Differentiation at $(0,0)$ gives
\[
J_t=\E\,\psi\,(S-\nu),\qquad
J_{tt}+\sum_{ij}J_{B_{ij}B_{ij}}=\E\,\psi\big[(S-\nu)^2+\nu-3S+\|x\|^2(S-\nu)\big]=(q+1)J_t .
\]
(For the first line, the exponent $g=-\nu\log(1+t)-\|y-Bx\|^2/(2(1+t)^2)$ has $g_t=S-\nu$, $g_{tt}=\nu-3S$ at $t=0$, and $g_{B_{ij}}=y_ix_j$, $g_{B_{ij}B_{ij}}=-x_j^2$ at $B=0$.) For the last equality write $\|x\|^2=\|X\|^2-S$, so that the bracket equals $-\nu(S-\nu)+\nu-3S+\|X\|^2(S-\nu)$, and use $\E[\|X\|^2g]=(d+j)\E g$ for $g$ homogeneous of degree $j$, which follows from radial integration by parts, with $g=\psi$ and $g=\psi S$. Then the expectation equals $(d+1-\nu)\E\psi(S-\nu)=(q+1)J_t$.

At a local minimum $J_t=0$, so the left side vanishes. Each second derivative is nonnegative at a local minimum, so $J_{tt}=0$. The path $t\mapsto$ rows is linear in $t$, so $J_{tt}=D^2F[Z,Z]$ for the direction $Z$ that scales the $\mathcal V^\perp$ parts of the rows. The Hessian of $F$ is positive semidefinite, so $Z$ lies in its kernel, and the mixed form of $Z$ with the uniform row scaling $Z'=(w_i)_i$ vanishes. By \eqref{eq:second-variation} and $N_iw_i=0$ this mixed form equals $\E[f_W\,\partial_tf_W]$, half the derivative of the second moment $\E f_W^2$ of the student along the path. Writing $w_i=r_iu_i$, $G_{ij}=u_i^Tu_j$ and $q_i$ for the normal part of $w_i$, and using $\E f_W^2=P^{-1}\sum_{ij}\mathcal K(w_i,w_j)$ and \eqref{eq:kernel-derivs}, this quantity multiplied by $P$ equals
\[
\sum_{ij}\frac{r_j}{r_i}\,s(G_{ij})\,\|q_i\|^2+\sum_{ij}\alpha(G_{ij})\,q_i^Tq_j .
\]
The arcsine series has positive coefficients, and entrywise integer powers of a Gram matrix are Gram matrices of tensor powers. Hence the matrix $(\alpha(G_{ij}))$ is positive semidefinite and the second sum is nonnegative. The first sum is strictly positive if some $q_i\ne0$ and the lines are not all identical. If all rows lie on one line, orient them alike; then $s(G_{ij})=0$ and the second sum equals $P(\sum_i\|q_i\|)^2$. In either case all $q_i=0$.
\end{proof}

\subsection{Orthonormal teachers: the equations}\label{sec:ortho-eq}

From now on in this appendix let the teacher rows be orthonormal, $v_j=e_j$ for $j\le k\le d$ (the general case follows by an orthogonal change of coordinates). Then $\mathcal V=\R^k\times\{0\}$, and by Proposition~\ref{prop:confinement} the rows of a local minimum lie in $\mathcal V$, so that the coordinates $u_{il}$, $l\le k$, of a unit vector $u_i$ are all its coordinates. For the unit vectors of nonzero rows put
\[
R=\sum_ir_i,\quad \delta=k-R,\quad A_i=\sum_l\phi(u_{il}),\quad D_i=\sum_lu_{il}^2\,b(u_{il}),\quad Z_{il}=u_{il}\big(b(u_{il})-D_i\big).
\]

\begin{lemma}[series]\label{lem:series}
With $c_l=\binom{2l}{l}/(4^l(2l+1))$ one has $\alpha(t)=\sum_{l\ge0}c_lt^{2l+1}$, $b(t)=\sum_{l\ge1}c_lt^{2l}$ and $\phi(t)/t^2=\frac12+\sum_{l\ge1}c_lt^{2l}/(2l+2)$. All coefficients are nonnegative, $b(1)=\phi(1)=\gamma$, and for $0\le t\le1$
\[
t^2/6\le b(t)\le\gamma t^2,\qquad t^2/2\le\phi(t)\le\gamma t^2 .
\]
Consequently $\tfrac12\le A_i\le\gamma$ and $0\le D_i\le\gamma$, and $0.57079<\gamma<0.57080$.
\end{lemma}

\begin{proof}
Integrate the binomial series of $\alpha'=(1-t^2)^{-1/2}$ to get $\alpha$, and then integrate $\phi'=\alpha$ with $\phi(0)=0$. The series are even with nonnegative coefficients in $t^2$, and by monotone convergence they sum to $\gamma$ at $t=1$, because $b(1)=\alpha(1)-1=\gamma$ and $\phi(1)=\kappa(1)-1=\gamma$. The leading terms give the lower bounds $t^2/6$ and $t^2/2$, and monotonicity of $b(t)/t^2$ and $\phi(t)/t^2$ in $t^2$ gives the upper bounds. The bounds for $A_i$ and $D_i$ follow since $\sum_lu_{il}^2=1$.
\end{proof}

\begin{lemma}[stationarity equations]\label{lem:equations}
At a stationary point with nonzero rows in $\mathcal V$,
\begin{equation}\label{eq:radial-tangential}
\sum_jr_j\,\phi(G_{ij})=\delta+A_i,\qquad
Z_i=\sum_{j\ne i}r_j\,\alpha(G_{ij})\,(u_j-G_{ij}u_i),
\end{equation}
and, with $B_i:=\sum_jr_js(G_{ij})-\sum_ls(u_{il})$,
\begin{equation}\label{eq:Bi}
B_i=1+D_i-\sum_jr_jG_{ij}\,\alpha(G_{ij}).
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:kernel-derivs} the gradient of $\mathcal F$ with respect to $w_i$ is
\[
Pr_iu_i+\sum_{j\ne i}r_j\big(s(G_{ij})u_i+\alpha(G_{ij})u_j\big)-\sum_l\big(s(u_{il})u_i+\alpha(u_{il})e_l\big)=0 .
\]
The component along $u_i$ is $\sum_jr_j\kappa(G_{ij})=\sum_l\kappa(u_{il})=k+A_i$, because $\kappa(1)=P$ accounts for $j=i$. Subtracting $R=\sum_jr_j$ from both sides gives the first equation of \eqref{eq:radial-tangential}. The same component, split as $\kappa(c)=s(c)+c\alpha(c)$ and using $\sum_lu_{il}\alpha(u_{il})=\sum_lu_{il}^2(1+b(u_{il}))=1+D_i$, gives \eqref{eq:Bi}. The part orthogonal to $u_i$ is $\sum_{j\ne i}r_j\alpha(G_{ij})(u_j-G_{ij}u_i)-\sum_l\alpha(u_{il})(e_l-u_{il}u_i)=0$. Since $\alpha(t)=t+T(t)$, one has $\sum_l\alpha(u_{il})(e_l-u_{il}u_i)=u_i+T(u_i)-(1+D_i)u_i=Z_i$, where $T(u_i)$ acts entrywise. This is the second equation.
\end{proof}

\begin{lemma}[Hessian contraction]\label{lem:hessian}
At a stationary point with nonzero rows in $\mathcal V$, let $z\in\R^k$ be a unit vector, $t_i=u_i^Tz$, and let $H_{ij}=z^T(\nabla^2\mathcal F)_{ij}z$ be the contracted blocks. Then
\begin{equation}\label{eq:H}
\begin{aligned}
H_{ij}&=\alpha(G_{ij})+\frac{2t_it_j-G_{ij}(t_i^2+t_j^2)}{s(G_{ij})}\qquad(i\ne j),\\
r_iH_{ii}&=Pr_i+B_i(1-t_i^2)+\sum_{j\ne i}r_j\frac{(t_j-G_{ij}t_i)^2}{s(G_{ij})}-\sum_l\frac{(z_l-u_{il}t_i)^2}{s(u_{il})}.
\end{aligned}
\end{equation}
All quotients with vanishing denominator have value zero. The last sum is at least $\|z-t_iu_i\|^2=1-t_i^2$.
\end{lemma}

\begin{proof}
By \eqref{eq:kernel-derivs}, for $i\ne j$ with $c=G_{ij}$ the contraction of $\mathcal K_{aa'}$ is $\alpha(c)+s(c)t_it_j+(t_j-ct_i)(t_i-ct_j)/s(c)$, and the two terms beyond $\alpha(c)$ combine to
$s\,t_it_j+(t_j-ct_i)(t_i-ct_j)/s=(2t_it_j-c(t_i^2+t_j^2))/s$. For the diagonal block the self term of $\frac12\mathcal K(w_i,w_i)$ contributes $P\|z\|^2=P$, each other student $j$ contributes $(r_j/r_i)[s(G_{ij})(1-t_i^2)+(t_j-G_{ij}t_i)^2/s(G_{ij})]$, and each teacher row $e_l$ contributes the negative of $(1/r_i)[s(u_{il})(1-t_i^2)+(z_l-u_{il}t_i)^2/s(u_{il})]$. Multiplying by $r_i$ and using the definition of $B_i$ (the sum of the $s$ terms over $j\ne i$ equals the sum over all $j$ since $s(1)=0$) gives \eqref{eq:H}. Each denominator $s(u_{il})$ is at most one, and a vanishing denominator has a vanishing numerator, because then $u_i=\pm e_l$ and $z_l-u_{il}t_i=0$. Hence the last sum is at least $\sum_l(z_l-u_{il}t_i)^2=\|z-t_iu_i\|^2=1-t_i^2$.
\end{proof}

\begin{lemma}[total length]\label{lem:length}
At a stationary point with nonzero rows in $\mathcal V$ one has $\delta>-0.071$, more precisely $\delta\ge-k(\gamma-\frac12)/(k+\frac12)$.
\end{lemma}

\begin{proof}
Multiply the radial equations $\sum_jr_j\kappa(G_{ij})=k+A_i$ by $r_i$ and sum. With $A_i\le\gamma$ and $\kappa(c)\ge1+c^2/2$ (Lemma~\ref{lem:series}),
\[
R(k+\gamma)\ge R^2+\tfrac12\tr(M^2)\ge R^2\big(1+\tfrac1{2k}\big),\qquad M=\sum_ir_iu_iu_i^T,
\]
since $\tr M=R$ and $(\tr M)^2\le k\tr(M^2)$ for the $k\times k$ matrix $M$. Hence $R\le 2k(k+\gamma)/(2k+1)$ and $\delta=k-R\ge-k(\gamma-\frac12)/(k+\frac12)>-(\gamma-\frac12)>-0.071$.
\end{proof}

\subsection{Exact fits}\label{sec:exact}

\begin{lemma}[exact fits]\label{lem:exactfit}
Let the teacher rows be $e_1,\dots,e_k$. If $F(W)=0$, then every nonzero student row lies on a teacher line, and the rows on the line $\R e_j$ have total length one, for every $j\le k$. Conversely these two properties give $F(W)=0$.
\end{lemma}

\begin{proof}
If $F(W)=0$, then $f_W=f_V$ almost surely, hence everywhere by continuity and full support of the Gaussian. Take a point of the hyperplane $e_j^\perp$ that lies outside all other hyperplanes $e_l^\perp$ and $w_i^\perp$ for which $w_i\not\parallel e_j$; such a point exists since finitely many proper subspaces of the hyperplane have measure zero in it. Across $e_j^\perp$ the normal derivative of $f_V$ jumps by two, and that of $f_W$ jumps by twice the total length of the rows on $\R e_j$. Across a hyperplane $w_i^\perp$ with $w_i$ on no teacher line, $f_V$ is differentiable at a generic point and $f_W$ is not, which is impossible. Conversely the two properties give $f_W=f_V$.
\end{proof}

%% file: appB.tex
\section{The rank statement}\label{app:rank}

Throughout this appendix the teacher rows are $e_1,\dots,e_k$ with $k\le d$, and $\mathcal V=\operatorname{span}(e_1,\dots,e_k)$. The notation is that of Appendix~\ref{app:prelim}. The proposition below proves part (ii) of Theorem~\ref{thm:ortho}.

\begin{proposition}[rank]\label{prop:rank}
Let $m\ge k$. At every local minimum of $F$ the student rows span exactly $\mathcal V$. In particular there are at least $k$ distinct student lines. More generally, at a stationary point with all rows nonzero and in $\mathcal V$ the Hessian of $F$ has a negative direction if $\rank W<k$ and $m>\rank W$. This assertion about stationary points does not require $m\ge k$.
\end{proposition}

\begin{lemma}\label{lem:rank-numbers}
At a stationary point with nonzero rows in $\mathcal V$, for every $i$,
\[
B_i-1+\sum_jr_j\,|\alpha(G_{ij})-G_{ij}|<-0.07 .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:length}, $\delta+\frac12\ge1-\gamma$, so with $A_i\ge\frac12$ the first equation of \eqref{eq:radial-tangential} and $\phi(t)\le\gamma t^2$ give
\[
\sum_jr_jG_{ij}^2\ge\frac{\delta+A_i}{\gamma}\ge\frac{1-\gamma}{\gamma}.
\]
For $0\le x\le1$, Lemma~\ref{lem:series} gives $b(x)\le\gamma x^2$ and hence
\[
x\alpha(x)-(\alpha(x)-x)=x^2-x(1-x)\,b(x)\ge\big(1-\tfrac\gamma4\big)x^2 ,
\]
since $x(1-x)\le\frac14$. Both $G\alpha(G)$ and $|\alpha(G)-G|$ depend only on $|G|$. By \eqref{eq:Bi} and $D_i\le\gamma$,
\[
B_i-1+\sum_jr_j|\alpha(G_{ij})-G_{ij}|
=D_i-\sum_jr_j\big[|G_{ij}|\alpha(|G_{ij}|)-(\alpha(|G_{ij}|)-|G_{ij}|)\big]
\le\gamma-\big(1-\tfrac\gamma4\big)\frac{1-\gamma}{\gamma}.
\]
The right side equals $\frac34\gamma+\frac54-\frac1\gamma$, which is increasing in $\gamma$, so the upper endpoint $\gamma<0.57080$ suffices. At that value the expression is $-0.0738\ldots<-0.07$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rank}]
\emph{Zero loss.} If $F(W)=0$, then $f_W=f_V$ everywhere by continuity and full support of the Gaussian. The zero set of $f_W$ is the orthogonal complement of the span of the rows and that of $f_V$ is $\mathcal V^\perp$. Hence the spans are equal.

\emph{Stationary points.} Let all rows be nonzero and in $\mathcal V$, with $\rank W<k$ and $m>\rank W$. Choose a unit vector $z\in\mathcal V$ perpendicular to all rows, and a vector $a\ne0$ with $\sum_ia_iu_i=0$. The latter exists because $m$ unit vectors of rank $\rank W<m$ are dependent. Vary row $i$ by $a_iz$. Then all $t_i=u_i^Tz$ vanish and $a^TGa=\|\sum_ia_iu_i\|^2=0$. By \eqref{eq:H} with $t_i=0$, $H_{ij}=\alpha(G_{ij})$ for $i\ne j$, and $r_iH_{ii}\le Pr_i+B_i-1$, that is $H_{ii}\le\alpha(G_{ii})+(B_i-1)/r_i$. Hence, writing $\alpha(G)$ for the entrywise arcsine,
\[
a^THa\le a^T\alpha(G)a+\sum_i\frac{B_i-1}{r_i}a_i^2=a^T(\alpha(G)-G)a+\sum_i\frac{B_i-1}{r_i}a_i^2 .
\]
From $2|a_ia_j|\le a_i^2r_j/r_i+a_j^2r_i/r_j$ and the symmetry of $|\alpha(G_{ij})-G_{ij}|$ one gets $|a^T(\alpha(G)-G)a|\le\sum_i(a_i^2/r_i)\sum_jr_j|\alpha(G_{ij})-G_{ij}|$, the diagonal included. By Lemma~\ref{lem:rank-numbers},
\[
a^THa<-0.07\sum_i\frac{a_i^2}{r_i}<0 .
\]
The Hessian therefore has a negative direction.

\emph{Positive loss at a local minimum.} By Lemma~\ref{lem:stationary} all rows are nonzero, and by Proposition~\ref{prop:confinement} they lie in $\mathcal V$. If the rank were below $k$, then $m\ge k>\rank W$ and the previous step gives a negative direction, which is impossible at a local minimum. Thus the rows span $\mathcal V$, and there are at least $k$ distinct lines.
\end{proof}

%% file: appC.tex
\section{Matched width}\label{app:matched}

This appendix proves part (i) of Theorem~\ref{thm:ortho}. The teacher rows are $e_1,\dots,e_k$, $1\le k\le d$, $m\ge k$, and $n$ denotes the number of distinct lines of nonzero student rows. Several symbols of this appendix are local to it: $a=1+\delta/\gamma$, $\lambda$ (a least eigenvalue), $\omega_i$, $o$, $B=b(x)$, and the constants. All terminating decimals denote rational numbers.

\begin{appthm}[matched width]\label{thm:matched}
Every local minimum with $n\le k$ has zero loss. In particular this holds for $m=k$ in all dimensions. The nonzero students at such a minimum lie on the teacher lines with total length one on each.
\end{appthm}

\begin{appthm}[independent stationary rows]\label{thm:independent}
In $\R^k$, any $k$ independent stationary rows with positive semidefinite Hessian are the signed coordinate vectors in some order.
\end{appthm}

\subsection{Reductions}\label{sec:c-reductions}

\begin{proof}[Proof that Theorem~\ref{thm:independent} implies Theorem~\ref{thm:matched}]
Let $W$ be a local minimum with $n\le k$. If $F(W)=0$, Lemma~\ref{lem:exactfit} gives the last assertion. Let $F(W)>0$ for contradiction. By Lemma~\ref{lem:stationary}, Proposition~\ref{prop:confinement} and Proposition~\ref{prop:rank}, the rows are nonzero and span exactly $\mathcal V$. The merged rows, formed by adding lengths on each line, are still a local minimum by Lemma~\ref{lem:merging}. Hence $n\le k$ forces $n=k$ and independence of the merged rows. The kernel is twice continuously differentiable at nonzero rows (Lemma~\ref{lem:kernel}), so the merged rows are stationary with positive semidefinite Hessian. For $k=1$ the result follows from optimizing the total length along the single teacher line. For $k\ge2$ Theorem~\ref{thm:independent} says that the merged rows are signed coordinate vectors. The radial equation of \eqref{eq:radial-tangential} then gives $\gamma r_i=\delta+\gamma$, that is $r_i=a$ for all $i$. Hence $R=ka$ and $\delta=k-ka=-k\delta/\gamma$, so $(\gamma+k)\delta=0$ and $\delta=0$. All lengths are one, and the fit is exact by Lemma~\ref{lem:exactfit}. This contradicts $F(W)>0$.
\end{proof}

For the rest of this appendix take $k\ge2$ and the hypotheses of Theorem~\ref{thm:independent}, in the normalization $\mathcal F=PF$, with
\[
w_i=r_iu_i,\quad U=(u_i^T)_i,\quad G=UU^T,\quad R=\sum_ir_i,\quad \delta=k-R,\quad a=1+\delta/\gamma,
\]
and $A_i$, $D_i$, $Z_i$ as in Section~\ref{sec:ortho-eq}, and
\[
V_i=\|Z_i\|^2,\quad Q_i=\sum_{j\ne i}r_jG_{ij}^2,\quad O_i=\sum_{j\ne i}r_jG_{ij}\alpha(G_{ij}),\quad h_i=Pr_i+O_i,\quad d_i=\sum_{j\ne i}G_{ij}^2 .
\]
Vector functions act entrywise. By Lemma~\ref{lem:equations}, with $\phi(G_{ii})=\phi(1)=\gamma$,
\begin{equation}\label{c:eq1}
\gamma r_i=\delta+A_i-\sum_{j\ne i}r_j\phi(G_{ij}),\qquad
Z_i=\sum_{j\ne i}r_j\alpha(G_{ij})\,u_j-O_iu_i .
\end{equation}

\subsection{Scalar facts}\label{sec:c-scalar}

For $p\in[0,1]$, by Lemma~\ref{lem:series},
\[
b(\sqrt p)=\sum_{l\ge1}c_lp^l,\qquad \phi(\sqrt p)/p=\tfrac12+\sum_{l\ge1}\frac{c_lp^l}{2l+2},\qquad c_l=\binom{2l}{l}\Big/\big(4^l(2l+1)\big),
\]
with $\phi(\sqrt p)/p=\frac12$ at $p=0$. From these series: $\frac12\le A_i\le\gamma$; $T'\ge3b$ in the interior (termwise, since $T(t)=\sum_{l\ge1}c_lt^{2l+1}$); $A_i\le\frac12+D_i/4$ (since $1/(2l+2)\le\frac14$ for $l\ge1$); $2\phi(t)\le t\alpha(t)$; and $t\alpha(t)\le(P/\gamma)\phi(t)$. The last upper ratio follows by pairing indices in the cross product of the series at $p$ and at $1$, because the coefficient ratios $2l+2$ increase. Summing the first equation of \eqref{c:eq1} over $i$ gives
\[
(k+\gamma)\delta=\sum_i(\gamma-A_i)+\sum_{i\ne j}r_j\phi(G_{ij})\ge0 .
\]
Thus $a\ge1$, and from \eqref{c:eq1} one obtains $r_i\le a$, $h_i\le Pa$, $Q_i\le O_i$ and $Q_i\le2\gamma(a-r_i)$. (Indeed $\gamma r_i\le\delta+\gamma$; $Q_i\le O_i$ since $t\alpha(t)\ge t^2$; $\frac12Q_i\le\sum_{j\ne i}r_j\phi(G_{ij})\le\delta+\gamma-\gamma r_i$; and $O_i\le(P/\gamma)\sum_{j\ne i}r_j\phi(G_{ij})\le(P/\gamma)(\delta+\gamma-\gamma r_i)=P(a-r_i)$.)

For one row let $x$ be its largest absolute coordinate, $p=x^2$, $B=b(x)$, $s=s(x)$, and
\[
A_-=\phi(x)+(1-p)/2,\qquad A_+=\min\big(.5+.071\,p,\ \phi(x)+\phi(s)\big),\qquad
V_+=B^2\cdot\begin{cases}1/4,&p\le.5,\\ p(1-p),&p>.5.\end{cases}
\]
Then $A_-\le A_i\le A_+$ by the series, using $\sum_lu_{il}^4\le p$ and combining the remaining squared coordinates by superadditivity of positive integer powers. With probabilities $u_{il}^2$, the numbers $D_i$ and $V_i$ are the mean and the variance of $b(u_{il})$. Hence $pB\le D_i\le B$ and $V_i\le D_i(B-D_i)\le V_+$. We use
\begin{equation}\label{c:eq2}
V_+<.0975^2,\qquad A_-\ge.5+3.6\,V_+,\qquad A_-/\gamma-B\ge1-\gamma+23\,V_+ .
\end{equation}
Details of all scalar certificates are given in Sections~\ref{sec:c-certificate} and~\ref{sec:c-rational}. Also $t\alpha(t)-T(t)\ge\phi(t)/\gamma$ for $0\le t\le1$. The difference vanishes at both ends, its derivative starts at zero, and its second derivative is $[1/(1+t)-(1/\gamma-1)]/s(t)$, which changes sign once from positive to negative. Thus with $M_i=\sum_jr_j|T(G_{ij})|$, including the diagonal,
\begin{equation}\label{c:eq3}
h_i-D_i-M_i\ge(\delta+A_i)/\gamma-D_i\ge a-\gamma+23V_i .
\end{equation}
(The first inequality follows from $h_i-M_i=r_i+\sum_{j\ne i}r_j(|G_{ij}|\alpha(|G_{ij}|)-T(|G_{ij}|))$ and \eqref{c:eq1}. The second is \eqref{c:eq2}.)

\subsection{The least eigenvalue exceeds .107}\label{sec:c-eigen}

Let $\lambda=\lambda_{\min}(G)>0$, let $v$ be a unit eigenvector, $\omega_i=v_i^2$, and $S=\sum_i\omega_i/r_i$. If all lengths are at least $r\ge0$, then \eqref{c:eq1} and the eigenvector equation give
\begin{equation}\label{c:eq4}
V_i\ge\lambda(O_i^2+rO_i)\ge\lambda r^2d_i,\qquad (1-\lambda)^2\omega_i\le d_i(1-\omega_i).
\end{equation}
Indeed the squared coefficients in the row combination for $Z_i$ sum to at least $O_i^2+rO_i$, and the second bound is the Cauchy-Schwarz inequality.

Use the variation $v_iz$ of row $i$ with $z=U^Tv/\sqrt\lambda$, so that $t_i=u_i^Tz=\sqrt\lambda\,v_i$. By \eqref{eq:H} the contracted Hessian $H_{ij}=z^T(\nabla^2\mathcal F)_{ij}z$ satisfies, with $c=G_{ij}$ for $i\ne j$,
\begin{equation}\label{c:eq5}
\begin{split}
H_{ij}&=\alpha(c)+E_{ij},\qquad E_{ij}=[2t_it_j-c(t_i^2+t_j^2)]/s(c),\\
r_iH_{ii}&\le Pr_i-(h_i-D_i)(1-t_i^2)+\sum_{j\ne i}r_jJ_{ij},\qquad J_{ij}=(t_j-ct_i)^2/s(c).
\end{split}
\end{equation}
The inequality uses the teacher denominators $\le1$, with zero projected numerator at parallelism, and $B_i=1+D_i-h_i$ from \eqref{eq:Bi}. Subtract $G$ at cost $\lambda$ and charge $T(c)$ by $2|v_iv_j|\le\omega_ir_j/r_i+\omega_jr_i/r_j$. The diagonal $\gamma r_i$ is included in $M_i$. By \eqref{c:eq3}, before adding the $J,E$ terms the bound on $\sum_{ij}v_iv_jH_{ij}$ is
\begin{equation}\label{c:eq6}
\lambda+\sum_i\frac{\omega_i}{r_i}\Big[\gamma-a-23V_i+Pa\lambda\omega_i\Big].
\end{equation}

Here is a useful coarse estimate. On any symmetric subset of pairs with $s(c)\ge s_0$ and $Q_i\le o\,a$, the $J$ contribution is at most $\lambda aS(1+\sqrt o)^2/s_0$, by the weighted triangle inequality applied to each row. The $E$ contribution is at most $\lambda aS(2+2\sqrt o)/s_0$. Indeed the first part uses $\sum_{i\ne j}\omega_i\omega_j\le1\le aS$, and the second uses
\[
\sum_{i\ne j}|v_i|^3|cv_j|\le\sqrt S\sum_i|v_i|^3\sqrt{Q_i}\le S\max_i\sqrt{r_iQ_i}.
\]
For the full set one can subtract $\lambda\sum_i\omega_i^2/s_0$ from the $J$ bound by omitting the self term in $\sum_jr_jv_j^2$, and twice this amount from the $E$ bound.

\emph{The range $\lambda\le.026$.}
For $i\ne j$ put $\theta_{ij}=\omega_ir_j/r_i$. Then $\theta_{ij}\theta_{ji}=\omega_i\omega_j=v_i^2v_j^2$, so
$\theta_{ij}+\theta_{ji}\ge2|v_iv_j|$, and $\sum_{i\ne j}\theta_{ij}|T(G_{ij})|$ is the total charge for $T$ used to obtain \eqref{c:eq6}.
For $\{i,j\}$ unordered put, with $c=G_{ij}$,
\[
\Gamma_{ij}=\theta_{ij}J_{ij}+\theta_{ji}J_{ji}+2v_iv_j\big(T(c)+E_{ij}\big)-(\theta_{ij}+\theta_{ji})\,|T(c)| .
\]
Write $\sum_{ij}v_iv_jH_{ij}=\sum_iv_i^2H_{ii}+\sum_{i\ne j}v_iv_j\,(G_{ij}+T(G_{ij})+E_{ij})$ (from $\alpha=G+T$), where $\sum_{i\ne j}v_iv_jG_{ij}=v^TGv-\sum_iv_i^2=\lambda-1$.
By \eqref{c:eq5} and $t_i^2=\lambda\omega_i$,
\[
\sum_iv_i^2H_{ii}=\sum_i\frac{\omega_i}{r_i}\,r_iH_{ii}\le P-\sum_i\frac{\omega_i}{r_i}(h_i-D_i)+\lambda\sum_i\frac{\omega_i^2}{r_i}(h_i-D_i)+\sum_{i\ne j}\theta_{ij}J_{ij}.
\]
Now $P-1=\gamma=\sum_i(\omega_i/r_i)\,\gamma r_i$ and $M_i=\gamma r_i+\sum_{j\ne i}r_j|T(G_{ij})|$, so
\[
\sum_i\frac{\omega_i}{r_i}\gamma r_i-\sum_i\frac{\omega_i}{r_i}(h_i-D_i)
=-\sum_i\frac{\omega_i}{r_i}(h_i-D_i-M_i)-\sum_{i\ne j}\theta_{ij}|T(G_{ij})| .
\]
Collecting the terms of each unordered pair gives the exact form \eqref{c:eq6a} of the bound \eqref{c:eq6}, in which the
term $2v_iv_jT(G_{ij})$ of a pair is not yet bounded by $(\theta_{ij}+\theta_{ji})|T(G_{ij})|$:
\[
\sum_{ij}v_iv_jH_{ij}\le\lambda-\sum_i\frac{\omega_i}{r_i}\big(h_i-D_i-M_i\big)+\lambda\sum_i\frac{\omega_i^2}{r_i}(h_i-D_i)+\sum_{\{i,j\}}\Gamma_{ij}.
\tag{\ref{c:eq6}a}\label{c:eq6a}
\]
By \eqref{c:eq3}, $h_i-D_i-M_i\ge a-\gamma\ge.429\,a$ (as $a\ge1$ and $\gamma<.571$), and $\sum_i\omega_i/r_i=S\ge1/a$ because $r_i\le a$;
also $h_i\le Pa$, $\omega_i\le1$ and $P<1.571$. Hence the first three terms of \eqref{c:eq6a} are at most $aS\,[-.429+(1+1.571)\lambda]$ (use $\lambda\le\lambda aS$).
It remains to bound $\sum_{\{i,j\}}\Gamma_{ij}$ by $aS\cdot\lambda\,(3+(3+4\sqrt{1.142}+1.142)/.866)$. Split the pairs by $|G_{ij}|$.

\emph{Pairs with $|G_{ij}|<.5$.} Here $2v_iv_jT\le(\theta_{ij}+\theta_{ji})|T|$, so $\Gamma_{ij}\le\theta_{ij}J_{ij}+\theta_{ji}J_{ji}+2|v_iv_jE_{ij}|$. Since
$Q_i\le2\gamma(a-r_i)\le1.142\,a$ and $s(c)\ge.866$, the coarse estimate above (with $o=1.142$, $s_0=.866$) bounds the sum of these terms over all such
pairs by $\lambda aS\,(3+4\sqrt{1.142}+1.142)/.866$.

\emph{Pairs with $|G_{ij}|\ge.5$.} Put $m_c=\min(.026,1-|c|)$. Then $t_i^2+t_j^2=\lambda(\omega_i+\omega_j)\le\lambda\le m_c$: the first inequality holds because
$\sum\omega_i=1$, and $\lambda\le1-|c|$ because $1-|c|$ is the smaller eigenvalue of the principal submatrix $\begin{pmatrix}1&c\\c&1\end{pmatrix}$ of $G$.

\emph{Claim.} Let $c\in[.5,1)$, $T=T(c)$, $s=s(c)$, $m_c=\min(.026,1-c)$, and let $t_i,t_j$ be real with $t_i^2+t_j^2\le m_c$. Put
$J=(t_j-ct_i)^2/s$ and $E=[2t_it_j-c(t_i^2+t_j^2)]/s$. Then
\begin{equation}\label{c:eq7}
J+\big(|T+E|-2|t_it_j|\big)_+\le T+t_j^2 .
\end{equation}
For $c\le-.5$ the same holds for the pair $(-c,\,t_i,\,-t_j)$ with $T=T(|c|)$; indeed $u_j\mapsto-u_j$ changes the signs of $c$, $t_j$ and $E$ and of $T(c)$ and leaves
$J$, $|T+E|$, $|t_it_j|$, $|T|$ and $t_j^2$ unchanged. So \eqref{c:eq7} holds for both orders $(i,j)$ and $(j,i)$ of every pair with $|G_{ij}|\ge.5$, with $|T(G_{ij})|$ for $T$ on the right.

\emph{Proof of the claim.} There are three cases.
(a) $|T+E|\le2|t_it_j|$. Then the left side is $J$, and we need $J-t_j^2\le T$. The form $J-t_j^2=[c^2t_i^2-2ct_it_j+(1-s)t_j^2]/s$ is at most
$[(c^2+c)t_i^2+(1+c-s)t_j^2]/s$ (use $2|t_it_j|\le t_i^2+t_j^2$), and $c^2+c\ge1+c-s$ because $s\ge s^2=1-c^2$. So $J-t_j^2\le m_c(c^2+c)/s$.
(b) $T+E\ge0$ and $T+E>2|t_it_j|$. Then we need $J+E-2|t_it_j|\le t_j^2$. Now $J+E=[(c^2-c)t_i^2+(1-c)t_j^2+2(1-c)t_it_j]/s$ and
$(1-c)/s=\sqrt{(1-c)/(1+c)}\le1$, $c^2-c\le0$, so $J+E\le t_j^2+2|t_it_j|$.
(c) $T+E<0$ and $-T-E>2|t_it_j|$. Then we need $J-E-t_j^2-2|t_it_j|\le2T$. Now $J-E=(1+c)[t_j^2+ct_i^2-2t_it_j]/s$, so
$J-E-t_j^2-2|t_it_j|\le\frac{c^2+c}s\,t_i^2+\frac{1+c-s}s\,t_j^2+2\,\frac{1+c-s}s\,|t_it_j|\le m_c\Big[\frac{c^2+c}s+\frac{1+c-s}s\Big]=m_c\Big[\frac{(1+c)^2}s-1\Big],$
using that the largest eigenvalue of a $2\times2$ form with nonnegative entries is at most the larger diagonal entry plus the off-diagonal entry, and $(c^2+c)\ge(1+c-s)$ as in (a).
Cases (a) and (c) reduce the claim to the two inequalities
\begin{equation}\label{c:eq7a}
m_c\,\frac{c^2+c}{s(c)}\le T(c),\qquad m_c\Big[\frac{(1+c)^2}{s(c)}-1\Big]\le2\,T(c),\qquad .5\le c<1 .
\end{equation}
These are the two numbers bounded by \texttt{spectrum}: $T$ is increasing ($T'=1/s-1\ge0$), the factors $(c^2+c)/s$ and $(1+c)^2/s$ are increasing, and $m_c\le\min(.026,1-x)$ on a cell $[x,y]$,
so on the cells $[i/10^4,(i+1)/10^4]$, $5000\le i<10^4$, it suffices to compare the lower bound of $T$ at the left end with the upper bounds of the increasing factors at the right end times $\min(.026,1-x)$. On the last cell $m_c\le1-c$ gives the bounds
$\sqrt{1-c}\,c\sqrt{1+c}\le2\sqrt{1-c}$ and $\sqrt{1-c}\,(1+c)^{3/2}\le4\sqrt{1-c}$, at most $.04$, against $T>.55$.

\emph{The charge.} Let $|G_{ij}|\ge.5$ and put $x=|T+E_{ij}|$, $y=2|t_it_j|$, $\beta=2|v_iv_j|\le\theta_{ij}+\theta_{ji}$. Multiply \eqref{c:eq7} for $(i,j)$ by $\theta_{ij}$, for $(j,i)$ by $\theta_{ji}$, and add:
\[
\theta_{ij}J_{ij}+\theta_{ji}J_{ji}\le(\theta_{ij}+\theta_{ji})|T|+\theta_{ij}t_j^2+\theta_{ji}t_i^2-(\theta_{ij}+\theta_{ji})(x-y)_+ .
\]
Since $2v_iv_j(T+E)\le\beta x$,
\[
\Gamma_{ij}\le\theta_{ij}t_j^2+\theta_{ji}t_i^2+\beta x-(\theta_{ij}+\theta_{ji})(x-y)_+ .
\]
If $x\le y$ the last two terms are at most $\beta x\le\beta y$. If $x>y$ they are at most $\beta x-\beta(x-y)=\beta y$. Thus
\[
\Gamma_{ij}\le\theta_{ij}t_j^2+\theta_{ji}t_i^2+\beta y=\theta_{ij}t_j^2+\theta_{ji}t_i^2+4\lambda\,\omega_i\omega_j .
\]
Now $\sum_{i\ne j}\theta_{ij}t_j^2=\lambda\sum_i\frac{\omega_i}{r_i}\sum_{j\ne i}r_j\omega_j\le\lambda\,a\,S$ because $r_j\le a$ and $\sum_j\omega_j=1$, and
$\sum_{\{i,j\}}4\lambda\omega_i\omega_j\le2\lambda(\sum_i\omega_i)^2=2\lambda\le2\lambda aS$ because $aS\ge1$. Hence the pairs with $|G_{ij}|\ge.5$ contribute at most $3\lambda aS$ in total.

\emph{Conclusion.} Adding the three parts,
\[
\begin{aligned}
\sum_{ij}v_iv_jH_{ij}&\le aS\Big[-.429+\lambda\Big(1+1.571+3+\frac{3+4\sqrt{1.142}+1.142}{.866}\Big)\Big]\\
&\le aS\,[-.429+.026\cdot15.29]<-.031\,aS<0,
\end{aligned}
\]
contradicting positive semidefiniteness of the Hessian. Hence $\lambda>.026$.

\emph{The range $.026\le\lambda\le.107$.} The loop in \texttt{spectrum} uses intervals $[l,h]$ of width $.0001$ for $\lambda$. Start with $r=0$. Twelve times, set $o=(\sqrt{r^2+4(.0975)^2/l}-r)/2$ with the square root rounded up. Then $O_i\le o$ by \eqref{c:eq4}. Minimize $3.6\,l\,w(w+r)-w/2$ on $[0,o]$ by clipping the vertex $1/(14.4\,l)-r/2$. Add $.5$ to this minimum, divide by $.571$, round down to six places for positive candidates, and increase $r$ if this improves it. Indeed $\gamma r_i\ge\delta+.5+3.6V_i-O_i/2$, so the bound actually gives $r_i\ge a-1+r$. The check gives $r>.59$ throughout. Thus the three subtractions in the full coarse bound pay the $Pa$ correction in \eqref{c:eq6}, since $3r_i>Pa$. Up to $.05$ take $s_0=\sqrt{1-o/r}$ rounded down, valid by $rc^2\le Q_i$. The check gives
\[
h\big(1+(3+4\sqrt o+o)/s_0\big)<.429 .
\]
On $[.05,.107]$ we have $r>.75$ and $|c|<.52$, so take $s_0=.85$. Keep the leading $t_j^2$ in $J$ and $2t_it_j$ in $E$ without a denominator. They cost at most $3\lambda aS-3\lambda\sum_i\omega_i^2$. The remaining cost is at most
\[
\frac{\lambda a}{s_0}\sum_i\frac{\omega_i}{r_i}\Big[4d_i+4\sqrt{d_i\omega_i}\Big].
\]
Indeed $1/s(c)-1\le c^2/s_0$. In $J$ the two squared terms cost at most $2d_i$ and the cross term $2\sqrt{d_i\omega_i}$, using $\sum_{j\ne i}|cv_j|\le\sqrt{d_i}$. In $E$ the excess from the first numerator costs $2d_i$, and the other terms, ordered by symmetry, cost $2\sqrt{d_i\omega_i}$, using $r_i\le a$. By \eqref{c:eq4} and $r_i\ge.75a$ the sum is paid by $23V_i$ rowwise, since $(4+4/.893)/.85<23(.75)^2$. The resulting upper bound divided by $aS$ is $-.429+4(.107)<0$. This proves the claimed cutoff, $\lambda>.107$ at every admissible configuration.

\subsection{Bounds used in both rotation arguments}\label{sec:c-bounds}

Reusing the last iteration at $l=.107$ for every $\lambda>.107$ gives
\begin{equation}\label{c:eq8}
r_i\ge a-.15\ge.85a,\quad 1\le a\le1.15,\quad O_i\le.096,\quad O_i\le V_i/.09,\quad .107\,O_i(.85+O_i)\le V_i .
\end{equation}
For the upper bound on $a$ average the first bound and use $R\le k$.

In fact $|G_{ij}|<.24$ off the diagonal. For $c=G_{ij}$ with $i\ne j$, first $|c|\le\sqrt{.096/.85}<.337$, so $b(c)<.021$. Taking the dot product of the second equation of \eqref{c:eq1} with $u_j$ gives
\[
(r_j-O_i)|c|\le\sqrt{V_i}+1.021\sqrt{(Q_i-r_jc^2)(Q_j-r_ic^2)} .
\]
At $|c|\ge.24$ the right side is at most $.0975+1.021(.096-.85(.24)^2)$, below $.754(.24)$. Henceforth $b(c)\le.18c^2<.011$ and the same inequality yields
\begin{equation}\label{c:eq9}
|c|\le2.06\sqrt{V_i}/(.85-O_i),
\end{equation}
using $1+1.021\sqrt{.096/.09}<2.06$. Put $f_i=r_i+O_i$. By \eqref{c:eq1},
\begin{equation}\label{c:eq10}
a-1+A_i/\gamma\le f_i\le a-1+A_i/\gamma+.14\,O_i .
\end{equation}
Indeed $\phi(c)/(c\alpha(c))$ is between $.5/1.011$ and $.5$ when $c\ne0$.

For any coordinate $e$ put $y_j=u_j\cdot e$ and $Y_*=\sum_jr_jy_j^2$. The second equation of \eqref{c:eq1} in this coordinate, multiplied by $r_jy_j$ and summed, gives
\[
Y_*^2\le\Big\|\sum_jr_jy_ju_j\Big\|^2\le\sum_jr_jy_j^2\big[f_j-D_j+b(y_j)+.0042\big].
\]
The error uses $\sum_{h\ne j}r_h|T(G_{jh})|\le.18(.24)Q_j<.0042$ and $2|y_jy_h|\le y_j^2+y_h^2$. Hence
\begin{equation}\label{c:eq11}
Y_*\le a+.04,\qquad Y_*\le a\ \text{ if all }|y_j|\le.6 .
\end{equation}
For the first use \eqref{c:eq10} and the scalar bound $(A_+-\gamma)/\gamma+(1-p)B+.14(.096)+.0042<.04$. For the second use $A_j\le.5+D_j/4$ and $b(.6)<.073$.

Fix row $i$, sign its largest entry positive and write $u=u_i$, $x=u\cdot e$, $p=x^2$, $s=s(x)$, $B=b(x)$, $c_j=u_j\cdot u$. Suppose $s>0$. A common rotation taking $u$ toward $(e-xu)/s$ leaves the student interactions unchanged. At stationarity the second derivative of the attraction $\sum_jr_j\sum_l\phi(u_{jl})$ must be nonpositive by the Hessian hypothesis. We obtain
\begin{equation}\label{c:eq12}
r_i\big[s^3(1-s)+(3p-1)(D_i-pB)\big]\le(1-5p/3)_+\sum_{j\ne i}r_jy_j^2\,b(y_j)+C_i,\qquad C_i=\sum_{j\ne i}r_jc_jT(u_j)\cdot u .
\end{equation}
Here are details. Subtract the constant quadratic part so that each component contributes $T'\dot u_{jl}^2+T\ddot u_{jl}$ per unit length. An axis row has $Z_j=0$, so independence in \eqref{c:eq1} makes it orthogonal to every other row, and it is fixed by this rotation. Row $i$ gives at least $s(1-s)+3p(D_i-pB)/s^2-D_i$. For another row the velocity is $(c_je-y_ju)/s$ and the acceleration is $-[(c_j-xy_j)u+(y_j-xc_j)e]/s^2$. Stationarity under all rotations makes $\sum_jr_ju_jT(u_j)^T$ symmetric. Thus
\[
\sum_{j\ne i}r_jy_jT(u_j)\cdot u=r_ix(B-D_i)+\sum_{j\ne i}r_jc_jT(y_j).
\]
Keeping only the first-coordinate velocity term of the other rows in coordinates with $e=e_1$, using $T'\ge3b$ and multiplying by $s^2$, gives the polynomial $3(c_j-2xy_j/3)^2+(5p/3-1)y_j^2$ multiplying $b(y_j)$. The symmetry term adds $r_ip(B-D_i)$, giving \eqref{c:eq12}.

The following local bound is used for summing the rotations:
\begin{equation}\label{c:eq13}
C_i\le V_i+\sum_{j\ne i}r_jc_j^2\big[D_j+f_i-f_j+.034\big].
\end{equation}
Put $W_i=\sum_{j\ne i}r_jc_ju_j$. Replacing $c_j$ by $\alpha(c_j)$ gives $Z_i+O_iu$, of norm at most $.137$ by \eqref{c:eq8}, \eqref{c:eq2} and orthogonality. The difference has norm at most $.18(.24)Q_i$. Thus $\|W_i\|^2\le V_i+O_i^2+.013Q_i$. Expand $T(u_j)$ by \eqref{c:eq1}. The terms with both indices different from $i$ give $\|W_i\|^2-\sum_{j\ne i}r_j^2c_j^2$ up to $.0042Q_i$ by the same symmetric error estimate as in \eqref{c:eq11}. The term from index $i$ gives $r_iO_i$, and the remaining diagonal terms give $\sum r_jc_j^2(D_j-O_j)$. Replacing $(r_i+O_i)O_i$ by $f_iQ_i$ costs at most $(1.15+.096)(.18)(.24)^2Q_i$. These errors sum to at most $.034Q_i$.

\subsection{Every row has an entry larger than .855 in magnitude}\label{sec:c-large}

Call a row large if its maximal absolute entry exceeds $.855$. No two large rows can use the same maximizing column, since their absolute inner product would exceed $2(.855)^2-1>.24$. Suppose there are other rows. Take $x$ maximal among all their entries in absolute value, in row $i$ and column $e$, as in \eqref{c:eq12}.

\emph{The case $x\le.6$.} We prove $\max_j|y_j|=x$. Row $i$ satisfies
\[
\sqrt{V_i}\le B/2\le.0605\,x,\qquad O_i<.015,\qquad |c_j|\le2.47\sqrt{V_i}\ (j\ne i),\qquad f_i\le a-.074 .
\]
Indeed $b(.6)<.0726$, $b(x)/x$ increases, and \eqref{c:eq8} to \eqref{c:eq10} apply with $A_i\le.5+.071(.36)$.

The selected column cannot be the maximizing column of a large row $j$. Otherwise
\[
|T(u_j)\cdot u|\ge x\big[.855(.199)-.2(.519)^3\big]>.142\,x,
\]
since $b(.855)>.199$, the other entries of $u_j$ have squared sum below $.519^2$, and $b(t)\le.2t^2$ there. But subtracting the two dot products from \eqref{c:eq1} gives
\[
T(u_j)\cdot u=Z_i\cdot u_j+\big[D_j+f_i-f_j+(r_i-r_j)b(c_j)\big]c_j+\sum_{h\ne i,j}r_hG_{ih}G_{jh}\big[b(G_{jh})-b(G_{ih})\big].
\]
The bracket has magnitude below $.50$ since $a-\gamma\le f_j-D_j\le a+.014$ by \eqref{c:eq2}, \eqref{c:eq10}, $f_i\ge a-.15$ and $|r_i-r_j|\le.15$. The last sum costs at most $.011\sqrt{Q_iQ_j}<.012\sqrt{V_i}$ when $V_i>0$, and vanishes otherwise. This gives at most $(1.012+.50(2.47))(.0605)x<.142\,x$, a contradiction.

Now if $t=\max|y_j|>x$, the attaining row $j$ is large and $t<.519$. Denote its maximizing column by $e'$, with entries $z_h$. By \eqref{c:eq11},
\[
\sum_{h\ne j}r_hz_h^2\le a+.04-(a-.15)(.855)^2<.46,\qquad Y_*\le a .
\]
All $|z_h|$ for $h\ne j$ are at most $.519$ by distinctness and $x<t$. Symmetry of $\sum_hr_hu_hT(u_h)^T$ gives
\[
.85(.855)(.199-.052)\,t\le\sum_{h\ne j}r_h|z_hy_h|\,|b(z_h)-b(y_h)| .
\]
Here $b(.519)<.052$. When $|z_h|\ge|y_h|$ use $.2(.519)\,t\,z_h^2$. Otherwise, with $q=|z_h/y_h|$, use $q(.2-q^2/6)\le.085$ (maximize the cubic), giving $.085\,t^2y_h^2$. The total is at most $[.2(.519)(.46)+.085(.519)(1.15)]t$, a contradiction.

\emph{The case $x>.6$.} For $p<.6$, \eqref{c:eq9} gives $|y_j|\le.86$ for $j\ne i$. Indeed $|y_j|\le x|c_j|+s\sqrt{1-c_j^2}$, which is increasing in $|c_j|\le.24<x$. This bound is checked in Section~\ref{sec:c-rational}. For $p\ge.6$ the coefficient of the column sum in \eqref{c:eq12} is zero.

In the entire range $x\le.855$, $A_i\le\gamma-.06\gamma$ by the scalar check. Hence $f_i\le a-.06+.14(.096)$, and \eqref{c:eq13} with $f_j-D_j\ge a-\gamma$ gives $C_i\le V_i+.56\,Q_i$. Define
\[
o=\min\Big(V_+/.09,\ \big(\sqrt{.85^2+4V_+/.107}-.85\big)/2\Big),\qquad
m_*=\begin{cases}B,&x\le.6,\\ .205,&x>.6.\end{cases}
\]
We have $Q_i\le o$ and $b(.86)<.205$. For $0<x\le.855$ the scalar check gives
\begin{equation}\label{c:eq14}
.85\big[s^3(1-s)-(1-3p)_+B(1-p)\big]>V_++.56\,o+(1-5p/3)_+\,m_*\,(1.04-.85p).
\end{equation}
This contradicts \eqref{c:eq12} after division by $a$, using $D_i-pB\le(1-p)B$, $r_i\ge.85a$ and \eqref{c:eq11}. Thus all rows are large.

\subsection{Comparing all rows to the axes}\label{sec:c-axes}

Permute the columns and change the signs of rows so that $u_{ii}=x_i>.855$. Write $p_i=x_i^2$, $B_i=b(x_i)$, $s_i=s(x_i)$ and $\eta_i=2(1-x_i)$, the squared distance $\|u_i-e_i\|^2$. Put
\[
\Sigma=\operatorname{diag}(\sqrt{r_i}),\quad \mathsf V=\Sigma U,\quad \mathsf L=\mathsf V-\Sigma,\quad \mathsf K=\mathsf L\mathsf L^T,\quad \mathsf N=\mathsf V\mathsf V^T-\Sigma^2 .
\]
The following trace inequality holds for an arbitrary real square matrix $\mathsf V$ and diagonal $\Sigma$ as above:
\begin{equation}\label{c:eq15}
\langle\mathsf N\mathsf V,\mathsf L\rangle_F\ge.21\|\mathsf N\|_F^2-\tr(\Sigma^2\mathsf K)/3.16 .
\end{equation}
Indeed $\mathsf V\mathsf L^T+\mathsf L\mathsf V^T=\mathsf N+\mathsf K$, so the left side is $(\|\mathsf N\|_F^2+\tr\mathsf N\mathsf K)/2$. In an orthonormal eigenbasis of $\mathsf K$ take a unit eigenvector $v$ and write $h=v^T\mathsf Kv$, $r=v^T\Sigma^2v$, $n=v^T\mathsf Nv$. Drop the off-diagonal squares of $\mathsf N$ in $.29\|\mathsf N\|_F^2$. For $n\ge0$ the contribution $.29n^2+nh/2$ is nonnegative. For $n<0$ write $n=-r(1-t^2)$ with $0\le t<1$. Then $h\le r(1+t)^2$ by the triangle inequality, and $h>0$. Thus
\[
-n/2-.29n^2/h\le r\big[(1-t^2)/2-.29(1-t)^2\big]\le r/3.16
\]
by completing the square. Summing proves \eqref{c:eq15}. Diagonalizing $\mathsf K$ retains $\tr(\Sigma^2\mathsf K)=\sum_ir_i^2\eta_i$.

We tighten two constants. In the proof before \eqref{c:eq9} already $.754(.21)>.0975+1.021(.096-.85(.21)^2)$, so $|c|<.21$. Accordingly \eqref{c:eq13} holds with $.025$ replacing $.034$. In fact the combined coefficient of the three errors there is at most
\[
.18(.21)\big[2(.137)+.18(.21)(.096)\big]+.18(.21)(.096)+(1.15+.096)(.18)(.21)^2<.025 .
\]
Dot the second equation of \eqref{c:eq1} with $e_i-u_i$, multiply by $r_i$ and sum. Its left side gives $\sum_ir_ix_i(B_i-D_i)$. The right side gives
\[
-\langle\mathsf N\mathsf V,\mathsf L\rangle_F+\sum_ir_iO_i(1-x_i)+\sum_{i\ne j}r_ir_jT(c)(u_{ji}-c),\qquad c=G_{ij}.
\]
The middle term here is nonnegative. In the last sum symmetrize to replace $u_{ji}-c$ by $-[c+(u_i-e_i)\cdot(u_j-e_j)]/2$. Thus the error per ordered pair before the length factors is at most
\[
.09\,c^2|c|\big(\sqrt{\eta_i\eta_j}-|c|\big)_+\le.0225\,c^2\eta_i\eta_j .
\]
Since $\eta_j<.29$ and $O_i\le1.011\,Q_i$, \eqref{c:eq15} gives
\begin{equation}\label{c:eq16}
\sum_ir_i\Big\{x_i(B_i-D_i)-r_i\eta_i/3.16+\big[.21-1.025(1-x_i)\big]Q_i\Big\}\le0 .
\end{equation}

For each row choose a nonnegative weight $w_i$ as specified in Section~\ref{sec:c-certificate}. Add to \eqref{c:eq16} the inequalities \eqref{c:eq12} with \eqref{c:eq13} tightened, moved to the left and multiplied by $r_iw_i$. Axis rows have $Q_i=O_i=V_i=0$ and use weight zero. With
\[
J_i=x_i(B_i-D_i)-r_i\eta_i/3.16+w_i\Big\{r_i\big[s_i^3(1-s_i)+(3p_i-1)(D_i-p_iB_i)\big]-V_i\Big\},
\]
we arrive at
\begin{equation}\label{c:eq17}
\sum_ir_i\Big\{J_i+\big[.21-1.025(1-x_i)\big]Q_i\Big\}\le\sum_{i\ne j}r_ir_jG_{ij}^2\,w_i\big(D_j+.025+f_i-f_j\big).
\end{equation}

\subsection{Certificate for the weighted inequality}\label{sec:c-certificate}

Here are the real inequalities behind the loop \texttt{dual}. In a cell of squared maxima $[p,q]$ use $x=\sqrt p$, $X=\sqrt q$, $H=\sqrt{1-p}$, $s=\sqrt{1-q}$, with outward rounding. Let $b_-,b_+$ bound the $b$ value of the row maximum below and above, let $b_t$ bound $b(H)$ above, and set
\begin{gather*}
v=qb_+^2(1+X)/2,\qquad D^+=q\,b_++(1-p)b_t,\qquad
l=\big(\phi(\sqrt p)+(1-p)/2\big)/.571,\\
u=\big(\phi(\sqrt q)+\phi(\sqrt{1-p})\big)/(P_0-1),\qquad u^+=u+.14(.096),
\end{gather*}
where $P_0=1.57079632679$. Then $V_i\le v\,\eta_i$, $D_i\le D^+$, $l\le f_i-a+1\le u^+$, and $r_i\le a-1+u-.86\,Q_i$ by \eqref{c:eq10}. Choose the weight at the exact left endpoint $x_0=\sqrt p$ by
\[
w=\max\Big(0,\ \min\big(1.085,\ \max(.58-6(x_0-.93),\ 1.16-12(x_0-.855)),\ .37-22(x_0-.97)\big)\Big).
\]
All cells with irrational left root use zero, so the code can use the lower bracket $x$ throughout.

For a non-axis row put $\tau=(D_i-p_iB_i)/(1-p_i)\in[0,b_t]$. Define
\[
\varsigma=w\,\big[s(1-H)+(3p-1)\tau\big](1+x)/2-1/3.16,\qquad
B_*=x(1+x)(b_--\tau)/2-w\,v+\varsigma\,(a-1+u).
\]
Here $b_->b_t$. The code verifies $\varsigma<0$ and $B_*>0$ at the endpoints of both $\tau$ and $a\in[1,1.15]$, which is enough by separate affinity. Dividing $J_i$ by $\eta_i$ and using the upper bound on $r_i$ in the negative coefficient gives
\[
J_i\ge\eta_i\big[B_*-.86\,\varsigma\,Q_i\big].
\]
In particular $J_i>0$. To convert the first term to a multiple of $Q_i$, \eqref{c:eq8} gives $.107\,Q_i(a-.15+Q_i)\le v\,\eta_i$. Let $o_i$ be the nonnegative root of $.107\,o_i(a-.15+o_i)=v\eta_i$. Monotonicity gives $Q_i\le o_i$, hence $Q_i/\eta_i\le o_i/\eta_i=v/[.107(a-.15+o_i)]$. For a lower bound on $o_i$ we must use the \emph{smaller} squared distance. Accordingly the certificate uses
\[
o_-=\Big(\sqrt{1+4v\cdot2(1-X)/.107}-1\Big)/2\le o_i .
\]
Hence $J_i+[.21-1.025(1-x_i)]Q_i\ge b_i^*\,Q_i$, where $b_i^*$ is the minimum over the four endpoint choices of
\[
.21-1.025(1-x)+B_*\cdot.107(a-.15+o_-)/v-.86\,\varsigma\cdot2(1-X).
\]
For fixed $\tau$ the product is concave in $a$ since $\varsigma<0$, and for fixed $a$ it is affine in $\tau$. This justifies taking the corners. The bound also holds trivially for an axis in the last cell.

For every pair of cells with $w_i\ge w_j$, the certificate checks
\begin{equation}\label{c:eq18}
b_i^*+b_j^*>w_i\big(D_j^++.025\big)+w_j\big(D_i^++.025\big)+(w_i-w_j)\big(u_i^+-l_j\big).
\end{equation}
Multiply by $r_ir_jG_{ij}^2$ and sum over unordered pairs. This contradicts \eqref{c:eq17} if any correlation is nonzero. If all vanish, any non-axis row still gives $J_i>0$, again impossible. Thus all rows are axes. Now \eqref{c:eq1} gives $r_i=a$ for all $i$, and as in the proof of Theorem~\ref{thm:matched} above this forces $\delta=0$, so that all lengths are one. This completes the proof of Theorem~\ref{thm:independent}.

\subsection{Rational verification details}\label{sec:c-rational}

The checker \texttt{sim/certify\_matched.py} uses only integers and fractions, and must be run with assertions enabled. Machin's identity $P=8\arctan(1/5)-2\arctan(1/239)$ follows by the tangent addition law with the indicated angles in the principal range before doubling. Twenty terms and the next-term bound give $P_0<P<P_1=1.57079632680$ (function \texttt{machin}). In units of $10^{-14}$ a root is bounded by the integer square root of the floored scaled radicand (scale $10^{28}$) and its successor. For $p\le.5$ use Horner evaluation of $1+b(\sqrt p)$ through degree $50$ with floors for the coefficients and products. All accumulated rounding costs at most four units by geometric summation, and the tail is at most $.571\cdot2^{-51}$, covered together by six units. For $p>.5$ use $\alpha(\sqrt p)=P-\alpha(\sqrt{1-p})$. The endpoint zero is handled directly. The resulting bounds on $\phi$ and $b$ follow by monotone operations on positive quantities. These rules also suffice for all fixed interior evaluations (function \texttt{fixed}). The functions $b(t)/t^2$ and $b(t)/t$ are increasing for positive $t$ by the series.

For \eqref{c:eq7a} the cells in the correlation have width $.0001$ from $.5$ to $1$ (function \texttt{spectrum}, $5000\le i<10000$). Use the left endpoint for the cap and the lower bound on $T$, and the right endpoint for the other increasing factors. On the final cell bound the two products by $2\sqrt{1-c}$ and $4\sqrt{1-c}$. The spectral iteration (cells $260\le i<1071$ of width $.0001$ in $\lambda$, that is $\lambda\in[.026,.107]$) uses the upper root throughout, so enlarging the interval for the minimum is safe. The checks are $h(1+(3+4\sqrt o+o)/s_0)<.429$ for $i<500$, $r>.75$ and $o/r<.52^2$ for $500\le i<1071$, and $r>.85$, $o<.096$ at $i=1070$.

For \eqref{c:eq2}, \eqref{c:eq11} and \eqref{c:eq14} the scalar loop (function \texttt{scalar}) covers $.1\le p\le.9996$ in steps of $.0001$. On $[p,q]$ evaluate $A_-$ at the left endpoint (its derivative in $p$ is $B/2$), bound $A_+$ by using $q$ in the increasing terms and $p$ in the complement, and use the upper $B$ at $q$ with the nonincreasing variance factor at $p$. In the column check $10^{-6}$ covers the replacement of $\gamma$ by $P_0-1$ in the denominator of a possibly negative term, since $P_1-P_0=10^{-11}$. For \eqref{c:eq14} take the lower endpoint of the sine interval for $s^3$ and the upper for the subtracted $s$, and bound each other factor separately. The bound from \eqref{c:eq9} is capped at $.24$ before bounding $|y_j|$ using the increasing function of $|c_j|$ above. The boundary $p=.36$ is included on the side using $B$, and the cell crossing $.855^2$ is tested in full.

For $p\le.1$, $B\le.177p$ by the series at $.1$, $A_-\ge.5+p^2/24$ and $A_+\le.5071$. These give \eqref{c:eq2}, the column bound and $A_+<.94\gamma$. The left side of \eqref{c:eq14} divided by $p>0$ is at least $.85(.9)(.486-.177)$ since $s/(1+s)>.486$. The right side divided by $p$ is at most $(1+.56/.09)(.177)^2(.1)/4+1.04(.177)$. For $s\le.02$ use $V_+\le.327s^2$, $A_-\ge\gamma-P(1-x)\ge\gamma-.79s^2$, and $\gamma-B=(\alpha(s)-P(1-x))/x\ge.98s$. These imply \eqref{c:eq2}, and $A_+\le\gamma$ by superadditivity gives the column bound.

For \eqref{c:eq18} the mesh (function \texttt{dual}) uses
\[
x=.855,\ .8552,\ \dots,\ .99,\qquad\text{followed by}\qquad p=1-s^2\ \text{ for }s=.141,\ .140,\ \dots,\ 0 .
\]
The $817$ cells are closed. After computing lower bounds on the budgets, the checker rounds these and $l$ down and $D^+,u^+$ up at scale $10^7$. It verifies that the weights are exact at that scale. The smallest checked integer gap is $55470400000$ at scale $10^{14}$. Neither the grid nor the conclusion uses a dimension bound.

%% file: appD.tex
\section{One extra line and blocks}\label{app:extra}

This appendix proves parts (iii) and (iv) of Theorem~\ref{thm:ortho}. The teacher rows are $e_1,\dots,e_k$, $1\le k\le d$, $m\ge k$. Coordinates are taken along the teacher rows. The number of distinct nonzero unoriented student lines is $n$. Local minimality is meant in the full parameter space. Symbols local to this appendix (they are redefined here and not used elsewhere): $\varkappa,\Lambda$ (planar functions), $\mathcal H,\mathcal D,f_l,g_l,\Omega_l,C_0$ (planar lemma), $\Gamma,\Upsilon,\varsigma,\rho_1,\rho_2$ (two pairs).

\begin{appthm}[one extra line]\label{thm:oneextra}
For every $k$ there is no local minimum with $n=k+1$ in which each student line has at most two nonzero teacher coordinates. The pair of coordinates may vary from row to row.
\end{appthm}

\begin{appthm}[disjoint blocks]\label{thm:blocks}
Let $m\ge k$. If the teacher coordinates split into blocks of size one or two and each student line lies in the span of one block, then every local minimum is an exact fit.
\end{appthm}

\begin{corollary}[three dimensions]\label{cor:threedim}
For $k=3$ there is no local minimum with $n=4$ whose lines lie on the union of the three coordinate planes, and none with $n=4$ whose set of lines is invariant under all changes of coordinate signs.
\end{corollary}

\subsection{Analytic reductions}\label{sec:d-reductions}

By Lemma~\ref{lem:stationary}, Proposition~\ref{prop:confinement}, Lemma~\ref{lem:merging} and Proposition~\ref{prop:rank}, a positive-loss minimum with $m\ge k$ reduces to distinct positive-length rows spanning exactly the teacher space. If every line lies in a coordinate block or is perpendicular to it, the rows contained in the block span it, as one sees by projecting the full spanning set. The merged rows are stationary with positive semidefinite Hessian there. An exact fit uses only teacher lines (Lemma~\ref{lem:exactfit}). We work with the merged rows $w_i=r_iu_i$ and $G_{ij}=u_i^Tu_j$. By Lemma~\ref{lem:equations}, and the equation $Z_i$ read in a coordinate $l$ with $u_{il}=0$ (for which $Z_{il}=0$ and $G_{ij}u_{il}=0$),
\begin{equation}\label{d:eq1}
\sum_jr_j\phi(G_{ij})=\delta+A_i,\qquad
\sum_jr_j\,\alpha(G_{ij})\,u_{jl}=0\quad\text{if }u_{il}=0 .
\end{equation}
By Lemma~\ref{lem:series} and Lemma~\ref{lem:length}, $\frac12\le A_i\le\gamma$, $t^2/2\le\phi(t)\le\gamma t^2$, and $\delta>-.071$.

An \emph{isolated coordinate block} is a set of coordinates such that every line is contained in the span of the block or perpendicular to it. Within a block only the radial equations feel the other blocks, through $\delta$. For an isolated single coordinate the length must be $1+\delta/\gamma$.

\subsection{Planar blocks with arbitrary background}\label{sec:d-planar}

We give details because a constant contribution from the other coordinates changes the planar residual equation. Let an isolated block of two coordinates contain $N$ lines of total length $R_2$, spanning its plane.

\subsubsection{Two lines}

We first show that for $N=2$, among stationary configurations as in Section~\ref{sec:d-reductions}, positive semidefiniteness of the Hessian leaves only the axes. Write
\[
\varkappa(t)=\sin t+(P-t)\cos t\quad(0\le t\le\pi),
\]
extended with period $\pi$. The teacher attraction of a unit line at angle $t$ from the first axis, on $[0,P]$, is $\varkappa(t)+\varkappa(P-t)$, with derivative $-\Lambda(t)$, where
\[
\Lambda(t)=(P-t)\sin t-t\cos t .
\]
On $[0,P/2]$, $\Lambda$ is concave, strictly positive inside and zero at both ends. In fact $\Lambda''=(t-2)\cos t+(t+2-P)\sin t\le0$, strictly inside. Its endpoint tangents give $\Lambda(t)\le\gamma t$ and $\Lambda(t)\le.31(P/2-t)$.

For acute line separation $d_0<P$, orient the shorter arc from the first line to the second in increasing angle. The attraction derivatives must be positive then negative, of magnitudes $r_2(P-d_0)\sin d_0$ and $r_1(P-d_0)\sin d_0$, by differentiating the mutual interaction. Thus the lines straddle a common teacher axis at distances $x,y\in(0,P/2)$ with $x+y=d_0$. This follows from the sign intervals of the derivative, repeated with period $P$. Consequently
\[
R_2(P-d_0)\sin d_0=\Lambda(x)+\Lambda(y)\le\min\big(\gamma d_0,\ .31(P-d_0)\big).
\]
But $R_2\ge.429/\gamma>.75$ by \eqref{d:eq1}. The second bound forces $d_0<.43$, and the first now gives $R_2<.52$ using $\sin d_0\ge d_0(1-d_0^2/6)$, a contradiction. At right-angle separation the two attraction derivatives vanish, giving either the axes or the diagonals. At the diagonals a common planar rotation strictly increases the attraction to second order by $-\Lambda'(P/2)>0$, contradicting the Hessian test.

\subsubsection{More than two lines}

\begin{lemma}[planar lemma]\label{lem:planar}
If $N>2$ and the rows are stationary, then $\delta\ne0$ and $R_2-2$ has the same strict sign as $\delta$.
\end{lemma}

Set $C_0=\delta+R_2-2$, the teacher length minus the student length, both outside the plane. On the circle of length $\pi$ let
\[
\mathcal H(t)=\varkappa(t)+\varkappa(t-P)-\sum_ir_i\varkappa(t-t_i)+C_0,
\]
where the sum is planar. Stationarity gives $\mathcal H=\mathcal H'=0$ at the student knots $t_i$. The function is $C^2$. With $\mathcal D=(\partial_t^2+1)^2$, each open student gap satisfies
\begin{equation}\label{d:eq2}
\mathcal D\mathcal H=C_0+4\sum_{\text{interior teachers}}\delta_t,\qquad
\int_0^\pi\mathcal H=4\delta-(4-\pi)C_0 .
\end{equation}
Here $\delta_t$ denotes a point mass. These follow from the jump $4$ of $\varkappa'''$, the homogeneous equation between knots, and $\int_0^\pi\varkappa=4$. Teacher knots on gap boundaries do not enter the open-gap formula.

On a gap of length $l=2m<\pi$ use the tests
\[
f_l(t)=\frac{l(l-t)\sin t-t\sin l\,\sin(l-t)}{l^2-\sin^2l},\qquad
g_l(t)=1-\frac{(1+m\cot m)\cos z+z\sin z}{\cos m+m/\sin m},\quad z=t-m .
\]
Direct differentiation gives $\mathcal Df_l=0$, $f_l(0)=f_l(l)=f_l'(l)=0$, $f_l'(0)=1$, and $\mathcal Dg_l=1$ with $g_l=g_l'=0$ at both ends. Integration by parts, using the clamping of $\mathcal H$, yields
\begin{equation}\label{d:eq3}
\mathcal H''(0)=C_0\Omega_l+4\sum f_l(t),\quad
\mathcal H''(l)=C_0\Omega_l+4\sum f_l(l-t),\quad
\int_{\rm gap}\mathcal H=C_0\int_0^lg_l+4\sum g_l(t),
\end{equation}
with local coordinates and sums over interior teachers. Here
\[
\Omega_l=\int_0^lf_l=g_l''(0)=\frac{m-\sin m\cos m}{m+\sin m\cos m}.
\]
We need the following bounds.
\begin{itemize}
\item $\Omega_l$ strictly increases and $0<\Omega_l\le l/\pi$. Indeed $\sin l/l$ strictly decreases and is at least $(\pi-l)/(\pi+l)$. For $l\le1$ use $1-l^2/6$, for $1\le l\le P$ use $2/\pi$, and for $P\le l<\pi$ use $\sin l\ge2(\pi-l)/\pi$.
\item $f_l$ is positive inside and $f_l(t)>f_l(l-t)$ for $0<t<m$. Positivity follows by writing the numerator as $t(l-t)\,[\,l\,\mathrm{sinc}(t)-\sin l\,\mathrm{sinc}(l-t)\,]$ with $\mathrm{sinc}(t)=\sin t/t$. The difference has the sign of $(l-t)\sin t-t\sin(l-t)$.
\item $0<g_l(t)\le g_l(m)\le1-2/\pi$ inside. The maximum follows by differentiating in $z$ and using the strict decrease of $z\cot z$. For the bound use
\[
g_l(m)=\frac{(1-\cos m)(m-\sin m)}{m+\sin m\cos m}\le1-\sin m/m .
\]
\item For $0<t\le m$,
\begin{equation}\label{d:eq4}
g_l(t)\le.73\,f_l(t).
\end{equation}
In fact $g_l/f_l$ is strictly increasing. If it took the same value $a_0$ at two interior points, $g_l-a_0f_l$ would have at least five zeros counting the endpoints with multiplicity (double at the right). Applying $\partial_t^2+1$ twice gives at least one zero by Rolle's theorem, contradicting $\mathcal D(g_l-a_0f_l)=1$. For this zero count use $D^2y+y=((g^2(y/g)')')/g$ with $g=\cos(t-m)>0$ on the closed interval. The ratio tends to zero at the left endpoint, so injectivity implies increase. At the centre its value is $2\tan(m/2)(1-\sin m/m)\le2(1-2/\pi)<.73$.
\end{itemize}

There is at least one empty gap, meaning one with no interior teacher. Both teachers cannot be interior to the same gap. Otherwise all students lie strictly in a single quadrant between teachers. At the leftmost student the derivative of the student interaction with respect to its angle is strictly positive, and at the rightmost strictly negative, since the total spread is less than $P$. The attraction cannot have those two derivative signs in that order within one quadrant. Thus each occupied gap has just one teacher.

If $C_0=0$, \eqref{d:eq3} and continuity of $\mathcal H''$ prohibit neighbouring occupied and empty gaps. All gaps must be empty, and then $\mathcal H$ vanishes by the clamped homogeneous equation (integrate against $\mathcal H$ to get $\int(\mathcal H''+\mathcal H)^2=0$ on each gap). This contradicts the knot jumps since $N>2$.

For $C_0\ne0$, every occupied gap has an adjacent empty gap \emph{at an endpoint within half its length of the teacher}. This is immediate unless the two occupied gaps are adjacent. In that case the remaining empty gaps form one chain, so their endpoint second derivatives are all equal by \eqref{d:eq3} and continuity. Let $x,y$ be the teacher distances from the common endpoint in the two occupied gaps. The difference between the common second derivative and the exterior value has the same sign in both gaps. By the comparison of $f_l$ with its reflection, $x,y$ must therefore both be below their respective half lengths, both equal, or both above. Since $x+y=P$ and the two lengths sum to less than $\pi$, both are above. This proves the assertion.

Orient each occupied gap from such an empty neighbour of length $c_0$, and denote its teacher coordinate by $t$. Then
\[
4f_l(t)=C_0(\Omega_{c_0}-\Omega_l),\qquad t\le l/2 .
\]
If $C_0<0$, \eqref{d:eq3} and \eqref{d:eq4} give
\[
\pi C_0<\int\mathcal H\le.73\,|C_0|\sum_{\rm occupied}\Omega_l\le.73\,|C_0|<(4-\pi)|C_0| .
\]
The strict lower bound follows from $g_l<1$. If $C_0>0$ the same formulas give
\[
0<\int\mathcal H\le C_0(\pi-2)+.73\,C_0\sum_{\rm occupied}\Omega_{c_0}\le C_0(\pi-2+1.46)<\pi C_0,
\]
allowing a repeated neighbour. By \eqref{d:eq2} these say $C_0<\delta<0$ or $0<\delta<C_0$, respectively. Since $R_2-2=C_0-\delta$, the lemma follows. \hfill$\square$

\begin{proof}[Proof of Theorem~\ref{thm:blocks}]
By Section~\ref{sec:d-reductions} it suffices to treat a positive-loss minimum, reduced to merged rows. Split any two-axis block consisting of just the teacher axes into singletons. By the two-line result all remaining planar blocks have more than two lines. If any exists, then $\delta\ne0$ by Lemma~\ref{lem:planar}, and every block's length minus its dimension has the strict sign of $\delta$ (for a singleton block this difference is $\delta/\gamma$). This is impossible since these differences sum to $R-k=-\delta$. With only singletons the length equations force $\delta=0$ and unit lengths, so the fit is exact. This contradicts positive loss and proves Theorem~\ref{thm:blocks}.
\end{proof}

\subsection{The support graph for one extra line}\label{sec:d-graph}

Assume every row is supported on at most two coordinates. Form a simple graph on the teacher coordinates, joining two vertices if some line uses exactly those coordinates. Record its multiplicity as the number of such distinct lines. Axis rows count separately. Each connected component is an isolated block. By spanning, a component with $v$ vertices contains at least $v$ lines, hence at most $v+1$ when $n=k+1$.

If $ab$ has multiplicity one, $a$ and $b$ have the same closed neighbourhood. Indeed, for any other neighbour $c$ of $a$, test a row on $ac$ in coordinate $b$ in \eqref{d:eq1}. The single $ab$ term is nonzero and the only possible cancellation is from $bc$. Interchange $a,b$ for the converse.

Partition a component into classes of equal closed neighbourhoods. Each class is a clique, and adjacent classes are joined completely with multiplicity at least two on each cross edge. If there are $h\ge2$ classes of sizes $s_i$, the cross edges alone give at least $2(v-1)$ lines. To see this take a spanning tree of the classes and sum $s_is_j\ge1+(s_i-1)+(s_j-1)$ over its edges, obtaining at least $h-1+\sum_i(s_i-1)=v-1$ before doubling. Hence $v\le3$, and if $v=3$ there are no internal edges or axes and the component is a path with two lines on each edge.

With just one class the graph is complete, so $\binom v2\le v+1$ forces $v\le3$. We exclude a triangle as follows.
\begin{itemize}
\item With three lines, one per edge, the missing-coordinate equation for each row forces the other two contributions to have opposite signs. In particular the product of the three within-row coordinate sign products is negative. Sign coordinates and rows to write the lines cyclically as $\xi_ie_i-\zeta_ie_{i+1}$ with $\xi_i,\zeta_i>0$ (indices modulo three). This sign choice is consistent since the three required relative coordinate signs multiply to one. The missing-coordinate equations read
\[
r_{i-1}\xi_{i-1}\,\alpha(\zeta_{i-1}\xi_i)=r_{i+1}\zeta_{i+1}\,\alpha(\zeta_i\xi_{i+1}).
\]
Multiplying gives $\prod\xi_i=\prod\zeta_i$, so the determinant $\xi_1\xi_2\xi_3-\zeta_1\zeta_2\zeta_3$ vanishes, contradicting spanning.
\item A fourth line on an axis is impossible by testing that axis in a neighbouring coordinate, which sees just one nonzero term. If the fourth line duplicates the support $ab$, each of the two $ab$ lines must balance the single $ac$ and $bc$ terms in coordinate $c$. The cancellation fixes the relative sign of its $a,b$ entries. The magnitude equation is $\mu\,\alpha(\nu x)=\mu'\,\alpha(\nu'\sqrt{1-x^2})$ for $x=|u_a|$ and fixed positive constants $\mu,\nu,\mu',\nu'$ from the other two lines. Strict monotonicity permits only one $x$. This contradicts distinctness.
\end{itemize}
Thus the only component still to consider beyond Theorem~\ref{thm:blocks} is a path on three vertices carrying exactly four lines.

\subsection{Two pairs in overlapping planes}\label{sec:d-pairs}

Call the central coordinate $e_0$ and the leaves $e_1,e_2$. Orient rows to have positive central coordinate. For any row on edge~2 with central magnitude $x$, the missing-coordinate equation in coordinate~1 is
\[
\mu_1\,\alpha(\xi_1x)=\mu_2\,\alpha(\xi_2x),
\]
where $\xi_1,\xi_2$ are the central magnitudes on edge~1 and $\mu_1,\mu_2$ are the corresponding lengths times absolute leaf magnitudes. The two leaf signs must oppose. If $\xi_1\ne\xi_2$ the ratio is strictly monotone in $x>0$. Indeed the logarithmic derivative with respect to $\log x$ of $\alpha(\xi x)$ equals $\tan\theta/\theta$ with $\theta=\alpha(\xi x)$, strictly increasing in $\theta$. Hence either $\xi_1=\xi_2$ or the two central magnitudes on edge~2 agree.

In the latter case the missing-coordinate equation on edge~1 forces equal lengths on edge~2. The next step shows that \emph{both} edges have equal magnitudes within each pair.

\subsubsection{Reflection of a two-line group}

Suppose edge~2 is the equal pair and edge~1 is arbitrary. Let its two directions be at angles $x,-y$ from $e_0$, $0<x,y<P$, with lengths $\rho_1,\rho_2$. Put $\xi=\cos x$ and $\xi'=\cos y$. Let $z\in(0,1)$ be the common central magnitude of edge~2. Testing its missing coordinate gives
\begin{equation}\label{d:eq5}
\rho_1\sin x\,\alpha(\xi z)=\rho_2\sin y\,\alpha(\xi'z).
\end{equation}
In addition stationarity under common rotation in the $e_0,e_1$ plane gives
\begin{equation}\label{d:eq6}
\rho_1\Lambda(x)=\rho_2\Lambda(y).
\end{equation}
Indeed the rows on edge~2 have zero attraction derivative under this rotation, and the student interactions are unchanged. Here $\Lambda$ is the function of Section~\ref{sec:d-planar}, extended by its formula to $(0,P)$.

For fixed $0<z<1$ the quotient
\[
\frac{\Lambda(x)}{\sin x\,\alpha(z\cos x)}
=\frac{\alpha(\cos x)/\cos x-\alpha(\sin x)/\sin x}{\alpha(z\cos x)/\cos x}
\]
is strictly decreasing on $(0,P)$. To prove it put $\xi=\cos x$ and $\vartheta(\xi)=\alpha(\xi)/\xi$. The first term $\vartheta(\xi)/(z\vartheta(z\xi))$ increases strictly with $\xi$ by the logarithmic derivative argument above. The subtracted term $\vartheta(\sqrt{1-\xi^2})/(z\vartheta(z\xi))$ decreases strictly with $\xi$. Equations \eqref{d:eq5} and \eqref{d:eq6} thus give $x=y$ and $\rho_1=\rho_2$. Interchanging the edges if necessary proves that both pairs are reflections with equal lengths. No reflection was assumed.

\subsubsection{Bounding the larger central coordinate}

Write the two pairs as
\[
\sqrt p\,e_0\pm\sqrt{1-p}\,e_1,\qquad\sqrt q\,e_0\pm\sqrt{1-q}\,e_2,\qquad1>p\ge q>0,
\]
with respective lengths $\rho_1,\rho_2$ per row. Define
\[
\Gamma(p)=\phi(\sqrt p)+\phi(\sqrt{1-p}),\qquad
\Upsilon(p)=\gamma+\phi(2p-1),\qquad
\varsigma=2\phi(\sqrt{pq}).
\]
Radial stationarity and differentiation in $p$ give
\begin{equation}\label{d:eq7}
\Upsilon(p)\rho_1+\varsigma\rho_2=\delta+\Gamma(p),\qquad
\varsigma\rho_1+\Upsilon(q)\rho_2=\delta+\Gamma(q),
\end{equation}
\begin{equation}\label{d:eq8}
b(\sqrt p)-b(\sqrt{1-p})=2\rho_1\alpha(2p-1)+2\rho_2\,q\,[1+b(\sqrt{pq})].
\end{equation}
For \eqref{d:eq8} the pair correlation is $2p-1$, all four cross correlations are $\sqrt{pq}$, and the attraction derivative per unit length is half the left side.

We use the elementary estimate
\begin{equation}\label{d:eq9}
|b(\sqrt p)-b(\sqrt{1-p})|\le(\gamma/P)\,|\alpha(2p-1)|<.364\,|\alpha(2p-1)|,
\end{equation}
where the last comparison is read as equality at $p=1/2$. Indeed set $\sqrt p=\sin\theta$ and $\varphi(\theta)=\theta/\sin\theta$. The difference is $\varphi(\theta)-\varphi(P-\theta)$ and $\alpha(2p-1)=2\theta-P$. The centred secant slope of $\varphi$ is maximal at the full interval because $\varphi'$ is convex. For completeness, $\varphi$ has nonnegative even Taylor coefficients on $[0,P]$. Iterating $\varphi(x)=\varphi(x/2)\sec(x/2)$ gives a product of secants, whose nonnegative coefficients follow from $(\tan)'=1+\tan^2$ and $(\sec)'=\sec\tan$. The products converge coefficientwise to the Taylor series by the same identity and $\varphi(x/2^j)\to1$ near zero. The radius is at least $\pi$ by the zeros of sine. Convexity of $\varphi'$ makes the average of its two values at symmetric endpoints increase with the half width, and hence also its interval mean. This gives \eqref{d:eq9}.

If $p=1/2$, \eqref{d:eq8} is impossible. For $p>1/2$, divide \eqref{d:eq8} by $\alpha(2p-1)$. The right side is at least $2\rho_1+2\rho_2q/P$. By \eqref{d:eq7}, $2\gamma(\rho_1+\rho_2q)\ge.429$, so this is at least $.429/(P\gamma)>.47$, contradicting \eqref{d:eq9}.

Now $q\le p<1/2$, so $\Upsilon(q)\ge\Upsilon(p)\ge\gamma$ and $\varsigma/\Upsilon(q)\le2pq\le.5$. With $\mathsf h=1.166$ we have $(\delta+\Gamma(q))/(\delta+\Gamma(p))\le\mathsf h$ by \eqref{d:eq1} and $\delta>-.071$. From \eqref{d:eq7},
\[
\rho_2/\rho_1\le\frac{\mathsf h-\varsigma/\Upsilon(q)}{1-\mathsf h\varsigma/\Upsilon(q)}<1.60 .
\]
If $p\le.2$, the ratio bound improves to $1.21$ since $\varsigma/\Upsilon(q)\le.08$. Then $\varsigma<.046$ and $\rho_1\ge.429/(1.142+.046\cdot1.21)>.358$. But \eqref{d:eq8} and \eqref{d:eq9} imply
\[
\Big(1-\frac{.364}{2\rho_1}\Big)\alpha(1-2p)\le(\rho_2/\rho_1)\,q\,[1+b(\sqrt{pq})].
\]
The left side exceeds $.643(1-.364/.716)>.31$ while the right side is below $1.21(.2)(1.01)<.245$. Here $\alpha(.6)>.643$ and $\alpha(.2)/.2<1.01$ follow from the positive arcsine series, using through degree $13$ for the lower bound and bounding the tail after degree $3$ by $.2^5/(1-.2^2)$ for the upper bound. Thus $.2<p<.5$.

\subsubsection{A negative rotation}

Rotate all rows in the $e_0,e_1$ plane. The attraction second derivative divided by two is
\[
\rho_1\,\mathsf g(p)-\rho_2\,q\,b(\sqrt q),\qquad
\mathsf g(p)=\sqrt p+\sqrt{1-p}-\sqrt p\,\alpha(\sqrt p)-\sqrt{1-p}\,\alpha(\sqrt{1-p}).
\]
Indeed the first pair turns within the plane, while for each member of the second pair the central coordinate contributes $-\sqrt q\,\alpha(\sqrt q)$ and the initially zero coordinate contributes $q$. All other components are fixed. With $\sqrt p=\sin\theta$, $\mathsf g=-\Lambda'(\theta)$ and it is increasing up to $p=.5$ by the concavity already proved. Thus
\[
\mathsf g(p)\ge\mathsf g(.2)=\frac{3-2P+\arctan(1/2)}{\sqrt5}>.14,\qquad
q\,b(\sqrt q)\le\tfrac12(P/\sqrt2-1)<.056 .
\]
The first strict bound follows even with $\arctan(1/2)\ge1/2-1/24$ and $P<1.571$. Since $1.60(.056)<.14$, the attraction has strictly positive second derivative. The student interactions are constant under this common rotation, so the Hessian of $\mathcal F$ has a negative direction at stationarity. This excludes the path. By Section~\ref{sec:d-graph} this completes the proof of Theorem~\ref{thm:oneextra}.

\subsection{The dense sign orbit in dimension three}\label{sec:d-orbit}

\begin{proof}[Proof of Corollary~\ref{cor:threedim}]
If every line lies on the union of the coordinate planes, each line has at most two nonzero coordinates, and Theorem~\ref{thm:oneextra} with $k=3$ applies. Now let $\mathcal L$ be a set of four distinct lines of $\R^3$ that is invariant under the group $\mathcal G=\{\pm1\}^3$ of sign changes of the coordinates.
For a line $\R u$ let $I=\{l:u_l\ne0\}$ be its support. An element $\varepsilon\in\mathcal G$ maps $\R u$ to itself exactly if $\varepsilon u=\pm u$, that is, if $\varepsilon_l=\sigma$
for all $l\in I$ with one common $\sigma\in\{\pm1\}$ and $\varepsilon_l$ is arbitrary for $l\notin I$. The stabilizer has $2\cdot2^{3-|I|}$ elements, so the orbit of $\R u$ has
$8/2^{4-|I|}=2^{|I|-1}$ elements: one for $|I|=1$, two for $|I|=2$, four for $|I|=3$. All lines of an orbit have the same support. As $\mathcal L$ is a union of orbits and has four elements,
either it contains an orbit with $|I|=3$, and then $\mathcal L$ is this orbit, or all its lines have at most two nonzero coordinates. In the second case $n=4=k+1$ and
Theorem~\ref{thm:oneextra} applies. In the first case $\mathcal L=\{\R(\varepsilon_1x_1,\varepsilon_2x_2,\varepsilon_3x_3):\varepsilon\in\mathcal G\}$ with $x_1,x_2,x_3>0$; the eight sign vectors
give four lines because $\varepsilon$ and $-\varepsilon$ give the same line. This is the dense orbit treated next.

Their lengths agree, since the radial system with kernel $\kappa$ is invertible and invariant under the transitive group. Invertibility follows from linear independence of the absolute linear forms by derivative jumps on their distinct hyperplanes. Let $p_1,p_2,p_3>0$ be their common squared coordinates and $r$ the length. The three off-diagonal correlations in a row have magnitudes $|2p_j-1|$. Varying the common squared coordinates with sum fixed, the student interaction term of $\mathcal F$ is $2r^2[P+\sum_j\kappa(2p_j-1)]$ and the attraction is $4r\sum_j\kappa(\sqrt{p_j})$. Thus
\[
b(\sqrt{p_i})-b(\sqrt{p_j})=2r\,[\alpha(2p_i-1)-\alpha(2p_j-1)].
\]
The slope of $b(\sqrt p)$ as a function of $\alpha(2p-1)$ is at most $1/2$. In the $\theta$ variable of \eqref{d:eq9} this follows from $\varphi'=(\sin\theta-\theta\cos\theta)/\sin^2\theta\le1$ using $\theta\ge\sin\theta$ and $1-\cos\theta\le\sin\theta$. The radial equation gives $4Pr\ge3+1/2$, so all $p_i$ coincide. At $p_i=1/3$ any coordinate-plane rotation increases the attraction to second order. Each row contributes per unit length $2p_i[1/\sqrt{1-p_i}-1-b(\sqrt{p_i})]>0$ by strict increase of the derivative of arcsine. The Hessian of $\mathcal F$ thus has a negative direction, and this proves the corollary.
\end{proof}

%% file: appE.tex
\section{The counterexample in dimension three}\label{app:counter}

This appendix proves Theorem~\ref{thm:counter}. All bounds refer to $\mathcal F=PF$. The teacher has the five rows of $V_e$ (Theorem~\ref{thm:counter}); in dimension five, append two zero columns to $V_e$ and set the entries $(4,4)$ and $(5,5)$ to $10^{-100}$. The first three rows of $V_e$ have determinant $1$ and span $\R^3\times\{0\}$, and the last two rows have the block $10^{-100}I_2$ in coordinates $4,5$, so the extended teacher is linearly independent. Either version can be embedded by zero padding in any higher dimension. Local minima are local minima of $F$ in the raw rows (Lemma~\ref{lem:relu}), with $F=\frac12\E(f_W-f_V)^2$ and $f_V=\sum_{j\le5}|v_j^TX|$.

\subsection{The certificate}\label{sec:e-certificate}

The rational centres are given in two files. The file \texttt{sim/split\_center.txt} has four rows of exact terminating decimals and belongs to $e=1/100$:
\begin{center}
\scriptsize
\setlength{\tabcolsep}{2pt}
\begin{tabular}{@{}lll@{}}
$0.0000192694544548544445385545533$ & $-0.00000110809895752920898373105349$ & $0.999597775369416330253904062$\\
$1.01008906778384418458054417$ & $-1.00701046288750611539077684$ & $1.00307492359252088555718865$\\
$-1.00395812004413373701633635$ & $2.00325956658923193280234738$ & $3.00299682592764041763296125$\\
$2.0065456685128241987883418$ & $0.999605951274125596790649972$ & $-0.000552653734475305097809351049$
\end{tabular}
\end{center}
The file \texttt{sim/center.txt} has five rows and belongs to $e=3/200$. Its entries have about $110$ digits each and are not reproduced here. Both files are in the folder \texttt{sim} of~\cite{LAIF}. Each file gives a matrix $W_0$, one row per line. Pad with zeros to the indicated dimension.

The following finite inequalities are checked by the script \texttt{certify.py} in each of $d=3,4,5,6$ (dimensions $3$ and $4$ with the three-dimensional teacher, dimensions $5$ and $6$ with the independent teacher). In each case put $\mathcal B=\{W:\|W-W_0\|_{\max}\le r\}$, using the entrywise maximum norm.

\begin{center}
\begin{tabular}{llcccc}
\hline
Centre & $e$ & rows & $r$ & $\|\nabla\mathcal F(W_0)\|_{\max}<$ & $\nabla^2\mathcal F$ on $\mathcal B$ exceeds\\
\hline
\texttt{center.txt} & $3/200$ & $5$ & $10^{-45}$ & $10^{-90}$ & $10^{-20}I$\\
\texttt{split\_center.txt} & $1/100$ & $4$ & $10^{-17}$ & $10^{-23}$ & $10^{-2}I$\\
\hline
\end{tabular}
\end{center}

In both cases every row stays nonzero and every sine for distinct student indices or a student-teacher pair exceeds $10^{-8}$ throughout the box. In the first case the $5\times5$ matrix
\[
\mathsf B_{ij}=\arcsin\Big(\frac{w_i^Tv_j}{\|w_i\|\|v_j\|}\Big)
\]
has nonzero determinant throughout. In the second case $(w_1)_3>0$ and the principal submatrix of $PN_1$ obtained by deleting coordinate $3$ exceeds $10^{-5}I$ throughout.

The reproducible arithmetic details of the certificate are these. They also give a way to verify the inequalities with other software.
\begin{enumerate}
\item The checker uses arbitrary-size integers with common denominator $D=10^{155}$. The function \texttt{iv} converts rational inputs by floor and ceiling. The interval class \texttt{I} adds endpoints, negates in reverse order, and uses the extrema of all four products, rounding out after division by $D$. Division multiplies by the outward reciprocal of a strictly positive interval, and the square root uses the integer square root of the numerator times $D$ with one extra unit on top. Thus every operation encloses its real value. All positivity conditions on denominators are asserted.
\item The function \texttt{atan} replaces its argument four times by $x/(1+\sqrt{1+x^2})$, halving the principal angle each time. It checks $|x|\le1/10$ at the end and evaluates $x\sum_{j=0}^{69}(-x^2)^j/(2j+1)$ by Horner's rule. The alternating remainder is bounded by $10^{-141}/141<10^{-140}$, the allowance added before multiplying by $16$. Use $P=2\arctan(1)$ and $\arcsin c=\arctan(c/s)$ for $s>0$.
\item The function \texttt{evaluate} uses \eqref{eq:kernel-derivs} with $s=\|v-cu\|$, testing the sine lower bounds. For row $i$ initialize the gradient with $Pw_i$ and its Hessian diagonal with $PI$ for the self term. Add $\mathcal K_a,\mathcal K_{aa}$ for each other student and subtract them for each teacher. Off-diagonal student blocks are $\mathcal K_{aa'}$. The pure-derivative sum before adding $PI$ is $PN_i$. The determinant check uses the signed sum over all $120$ permutations, counting inversions.
\item The function \texttt{check\_pd} subtracts the table floor from the diagonal and eliminates in natural order. At pivot $i$ check that its lower endpoint is positive and update each trailing entry by $B_{jk}\leftarrow B_{jk}-B_{ji}B_{ik}/B_{ii}$. For any fixed real input in the box each resulting interval contains the corresponding exact Schur complement entry, by induction. Positive pivots imply positive definiteness by completing squares. No interval eigenvalue routine or floating-point rounding mode is assumed.
\end{enumerate}
These instructions, the two centre files and the integer program \texttt{certify.py} specify all loops and comparisons in the computer-assisted part of the proof. The program is run with assertions enabled and standard Python only.

\subsection{From the inequalities to actual minima}\label{sec:e-minima}

The closed Euclidean ball of radius $r$ is contained in $\mathcal B$. If $\mu$ is the Hessian floor and $g$ the gradient entry bound, then on its boundary
\[
\mathcal F(W)-\mathcal F(W_0)\ge-\sqrt{md}\;g\,r+\mu r^2/2>0
\]
in both rows of the table, since $\sqrt{md}<6$ in the checks. The compact ball therefore has an interior minimizer, which is stationary with positive definite Hessian. Strict convexity on the box implies uniqueness there. In the four-row case $N_1$ kills $w_1$ and is positive definite on the coordinate plane $z_3=0$. Every vector decomposes uniquely into a multiple of $w_1$ and a vector in that plane, because $(w_1)_3>0$. Thus $N_1$ is positive definite on $w_1^\perp$, as required in Lemma~\ref{lem:splitting}.

The minima have positive loss. Otherwise $f_W=f_V$ everywhere by continuity and full Gaussian support. The hyperplane perpendicular to the first teacher row contains a point outside the finitely many other teacher and student hyperplanes, since no other teacher line coincides with that line, no student row is parallel to it because every student-teacher sine exceeds $10^{-8}$ in the box, and finitely many proper subspaces have measure zero in the hyperplane. At that point the teacher has a kink across the hyperplane while the student is locally linear, a contradiction. Dividing a row into parallel rows does not change $f_W$, so the split networks have the same loss. At the two centres the loss $F/4$ is $3.366\cdot10^{-6}$ for $e=1/100$ and $7.552\cdot10^{-6}$ for $e=3/200$, by evaluation of the kernel formula.

For the independent teacher at width five, \eqref{eq:kernel-derivs} and stationarity express each row of $\mathsf BV_e$ as a linear combination of student rows (using the extended $V_e$). Since $\mathsf B$ is invertible, these student rows must be independent. No two student rows are parallel in the strict case, since every sine between distinct student rows exceeds $10^{-8}$.

\subsection{Splitting and padding}\label{sec:e-splitting}

For $e=1/100$ the four-row minimum is strict with $N_1$ positive definite on $w_1^\perp$. Lemma~\ref{lem:splitting} applies to the first row with any positive proportions $a_1,\dots,a_{m-3}$, $\sum_ja_j=1$. The resulting network with $m-3$ parallel rows on the first line and the other three rows is a local minimum of width $m$, for every $m\ge5$. The minima so obtained are flat under redistribution of mass on that line.

To justify arbitrary padding, start in dimension $d_0=3$ or $5$. The stationary solution with one zero column appended is stationary in dimension $d_0+1$ by reflection symmetry and unchanged loss on the original subspace. It lies in the padded box, so the additional check in dimension $4$ or $6$ proves positive curvature there, including the asserted residual curvature in the splitting case. In any further dimension, sign flips of the new coordinates kill all Hessian cross terms involving one occurrence of such a coordinate, and permutations identify their diagonal blocks with the one just checked. This applies also to the residual Hessian by \eqref{eq:kernel-derivs}. Thus all conclusions persist under arbitrary padding. This proves Theorem~\ref{thm:counter}. \hfill$\square$

%% file: appF.tex
\section{The loss threshold for every \texorpdfstring{$k$}{k}}\label{app:gap}

This appendix proves Theorem~\ref{thm:gap}. Let $1\le k\le d$, let $m$ be any finite nonnegative integer and $X\sim N(0,I_d)$. By orthogonal invariance take the orthonormal teacher rows to be $e_1,\dots,e_k$. For $W$ with rows $w_i^T$ put
\[
f_V=\sum_{j=1}^k|X_j|,\qquad f_W=\sum_{i=1}^m|w_i^TX|,\qquad f=f_W-f_V,\qquad F(W)=\tfrac12\E f^2 .
\]
In this appendix $f$ denotes the residual $f_W-f_V$, and several symbols are local: $c,\delta_0,q,T,L,b_0,\lambda$ (constants), $H,K,J_{n,a},I_n,V_n$ (the test), $\Pi$ (projections), $D_j,G_j,g_j,Q_j$, and $\mu_j=\sum_ir_i(u_i^Te_j)^2$. A \emph{stationary point} is a point of differentiability with zero gradient in all row coordinates. We prove the result under the weaker condition
\begin{equation}\label{f:eq1}
\E\big[f(X)\,\sgn(w_i^TX)\,X\big]=0\qquad\text{for every $i$ with }w_i\ne0 .
\end{equation}
Call these rows \emph{active}. Zero rows impose no condition in \eqref{f:eq1} and determine no line. Use the smaller angle between lines, with $\tan(\pi/2)=+\infty$ and $\min\varnothing=+\infty$. Put
\[
t_j=\min_{i:w_i\ne0}\tan\angle(\R e_j,\R w_i),\qquad\tau_k=\frac{.234}{\max(k,3)}.
\]

\begin{appthm}\label{thm:gap-abs}
If \eqref{f:eq1} holds and $F(W)>0$, then $\max_{j\le k}t_j>\tau_k$ and $F(W)>.056\,\tau_k^3$. This holds in particular at stationary points and local minima. At positive loss neither can have a zero row.
\end{appthm}

\subsection{Consequences}

For $k=3$ the bounds are $.078$ and $.000026574912$. For every $k$, any stationary point with $F\le.056\,\tau_k^3$ is exact. For the student $\sum_i\sigma(w_i^TX)+a^TX$ and teacher $\sum_{j\le k}\sigma(X_j)+a_V^TX$ with $a$ free and $a_V$ fixed, Lemma~\ref{lem:relu} shows that the residual is $f/2+\beta_a^TX$ with $\beta_a=a-a_V+\frac12(\sum_iw_i-\sum_{j\le k}e_j)$, and the half mean squared loss is $F/4+\|\beta_a\|^2/2$. Optimizing the linear term gives exactly $F/4$. The change from $(W,a)$ to $(W,\beta_a)$ is invertible and affine. Thus at joint stationary points and local minima $\beta_a=0$, and the same angular conclusion holds at positive loss, with the loss bound $.014\,\tau_k^3=.056\,\tau_k^3/4$. This proves Theorem~\ref{thm:gap} for every $k$ (the case $k=3$ with the larger constants is Appendix~\ref{app:gap3}).

\subsection{Notation}

Write $w_i=r_iu_i$ on active rows, with $r_i>0$ and $\|u_i\|=1$. Either orientation gives the same absolute value and preserves \eqref{f:eq1}. We use $i$ for students and $j,l$ for teachers. For random variables use $\langle g,h\rangle=\E[gh]$ and $\|g\|^2=\langle g,g\rangle$. Write $z_+=\max(z,0)$. All finite decimals are rational. Put
\[
c=\sqrt{2/\pi},\quad\delta_0=1-c^2,\quad q=.234,\quad T=.078,\quad L=3.4,\quad b_0=.4,\quad\lambda=1.1 .
\]
Thus $\tau_k\le T$. For a standard normal $Z$, the sign is uniform and independent of $x=|Z|$, which has density $ce^{-x^2/2}$ on $[0,\infty)$. Write $\E_x$ for integration with this density. Integration of $xe^{-x^2/2}$ gives $\E x=c$. Integration by parts gives $\E x^n=(n-1)\E x^{n-2}$ for $n\ge2$. The moments of orders $2,3,4,5,6,8$ are $1,2c,3,8c,15,105$.

\subsection{Stationarity and the residual}

The derivative in an active row is the left side of \eqref{f:eq1}. Indeed $w_i^TX$ is almost surely nonzero, and the difference quotient of the absolute value in a unit direction is bounded by $\|X\|$. Locally the residual is bounded by a constant times $\|X\|$, giving dominated convergence and continuity of the active partial gradients. This proves \eqref{f:eq1} also at minima. Taking scalar products with $w_i$ and summing gives
\begin{equation}\label{f:eq2}
\langle f,f_W\rangle=0,\qquad\sum_{j\le k}\langle f,|X_j|\rangle=-\|f\|^2 .
\end{equation}
At positive loss some summand is negative. Moving a zero row to $se_j$ for that $j$ changes $F$ by $|s|\langle f,|X_j|\rangle+s^2/2$, excluding both differentiability and local minimality. At zero loss the bound on output increments by $\sum_i\|\Delta w_i\|\|X\|$ gives differentiability with zero gradient even with zero rows.

We first construct a test detecting $t_j\ge t$ for $0<t\le T$. We then suppose every $t_j\le\tau_k$ and use \eqref{f:eq1} to bound the residual by functions associated with the nearest lines. The tests will force all these functions to vanish.

\subsection{A centred test in one coordinate}

Set $p=2/(3L)$ and define on $[0,L]$
\[
H(y)=(1-y/2)_+^2-p,\qquad K(y)=\int_0^yH(v)\,dv .
\]
Extend both by zero outside this interval. For nonnegative integers $n,a$, substitution of $y=2v$ followed by $a$ integrations by parts gives
\[
J_{n,a}=\int_0^2y^n(1-y/2)^a\,dy=\frac{2^{n+1}n!\,a!}{(n+a+1)!}.
\]
Hence, with integrals over $[0,L]$,
\[
I_n=\int y^nH=J_{n,2}-\frac{pL^{n+1}}{n+1},\qquad
V_n=\int y^nH^2=J_{n,4}-2pJ_{n,2}+\frac{p^2L^{n+1}}{n+1}.
\]
We have $I_0=0$, and $H$ changes sign once from positive to negative. Thus $K\ge0$, $K(0)=K(L)=0$, $\int K=-I_1=.8$ and $\int yK=-I_2/2$.

Let $U(y)=\E|Z+y|$. Differentiation under the expectation gives $U'(y)=\E\sgn(Z+y)=c\int_0^ye^{-v^2/2}dv$. Put
\[
A_0=\int H(y)\,(U(y)-y)\,dy,\qquad B_0=\int K\,U'=.8-A_0,\qquad\beta_t=\sqrt{1+t^2}\,B_0 .
\]
The identity for $B_0$ follows by parts. For $0<t\le T$ define, with $x=|X_j|$,
\begin{equation}\label{f:eq3}
Q_j(t)=t\,e^{x^2/2}H(x/t)+\beta_t\,t^3(X_j^2-1).
\end{equation}
Both terms are centred, the first by cancellation of the density and $I_0=0$. Tests on distinct coordinates are therefore orthogonal. We use
\begin{equation}\label{f:eq4}
.19823<A_0<.19825,\qquad.6<\beta_t<.605,\qquad c(.8-\beta_t)>.15669 .
\end{equation}
The scalar inequalities at the end give the bounds, including the more precise upper estimate on $\beta_t$ used in the last one.

\subsection{What the test detects}

For $0<t\le T$ and $t\le t_j$ we claim
\begin{equation}\label{f:eq5}
\langle f,Q_j(t)\rangle>.15669\,t^3,\qquad\|Q_j(t)\|^2<.217\,t^3 .
\end{equation}
The norm bound holds for every $0<t\le T$ regardless of $t_j$.

For a unit direction $u$ put $a=|u^Te_j|$. If $a>0$ for a student, then $\vartheta=\sqrt{1-a^2}/a\ge t$. Given $|X_j|=x$, the mean of $|u^TX|$ is $a\vartheta\,U(x/\vartheta)$ by independence and symmetry. Its derivative is $a\,U'(x/\vartheta)$. For $a=0$ the derivative is zero. For $0\le x\le Lt$,
\begin{equation}\label{f:eq6}
\sqrt{1+\vartheta^2}\;U'(x/\vartheta)\le\sqrt{1+t^2}\;U'(x/t).
\end{equation}
For $x>0$ the logarithmic derivative of the left side in $\vartheta$, multiplied by $\vartheta$, is $\vartheta^2/(1+\vartheta^2)-vU''(v)/U'(v)$ with $v=x/\vartheta$. It suffices that $vU''(v)/U'(v)\ge x^2/(v^2+x^2)$ for $0<v\le L$. Put $z=(LT)^2$. Up to $v=3$, $U'(v)\le cv$ and $(1+v^2/z)e^{-v^2/2}\ge1$ by concavity of $\log(1+w/z)-w/2$ in $w=v^2$ and its endpoint values. From $3$ to $L$, $U'(v)\le1$ and $cve^{-v^2/2}\ge cLe^{-L^2/2}>z/9$. This proves \eqref{f:eq6}, which is also immediate at zero.

Put $\mu_j=\sum_ir_i(u_i^Te_j)^2$ over active rows. Since $1/a=\sqrt{1+\vartheta^2}$, \eqref{f:eq6} bounds the conditional student derivative by $\mu_j\sqrt{1+t^2}\,U'(x/t)$. The conditional teacher derivative is one. Thus for $g(x)=\E[f\mid|X_j|=x]$, pairing with the first term of \eqref{f:eq3} gives
\[
ct^2\int H(y)\,g(ty)\,dy=-ct^3\int K(y)\,g'(ty)\,dy\ \ge\ ct^3(.8-\beta_t\mu_j).
\]
For any unit $u$, conditioning on $Z=u^TX$ gives $\E[X_j^2-1\mid Z]=a^2(Z^2-1)$ by orthogonal decomposition. Consequently $\langle|u^TX|,X_j^2-1\rangle=ca^2$ by the third and first absolute moments. The second term of \eqref{f:eq3} contributes $ct^3\beta_t(\mu_j-1)$. The sum gives the first bound of \eqref{f:eq5}.

The first term of \eqref{f:eq3} paired with $X_j^2-1$ gives $ct^4I_2<0$. Since $\E(X_j^2-1)^2=2$, dropping the mixed term gives
\[
t^{-3}\|Q_j(t)\|^2\le c\int e^{t^2y^2/2}H^2\,dy+2\beta_t^2t^3\le c\,(V_0+.52\,T^2V_2)+2(.605)^2T^3<.217 .
\]
Here $e^{w/2}\le1+.52\,w$ for $0\le w\le z$ by convexity and the endpoint bound. The Cauchy-Schwarz inequality now gives
\begin{equation}\label{f:eq7}
F>\frac{(.15669)^2}{2(.217)}\,t^3>.056\,t^3\qquad(0<t\le\min(t_j,T)).
\end{equation}

\subsection{Convexity on half lines}

Assume henceforth $t_j\le\tau_k$ for every $j$. For $t=t_j>0$ orient a nearest row along $e_j+tv_j$ with $v_j$ a unit vector orthogonal to $e_j$. Write $Y=v_j^TX$, independent of $X_j$ and standard normal. For $x=|X_j|$ put
\[
D_j=x-X_j\sgn(X_j+tY).
\]
This is $D=2x\mathbf 1_{\{x<h\}}$, $h=t|Y|$, when the sign of $X_j$ opposes that of $Y$, and zero on the other sign, up to null sets. For $t_j=0$ set $D_j=G_j=Q_j=0$, using $Q_j=Q_j(t_j)$ otherwise. Testing the chosen row in direction $e_j$ in \eqref{f:eq1}, also for an exact line, gives $\langle f,|X_j|\rangle=\langle f,D_j\rangle$. Thus
\begin{equation}\label{f:eq8}
\|f\|^2+\sum_j\langle f,D_j\rangle=0 .
\end{equation}
Fix the other coordinates and the sign of $X_j$. Then $f$ is convex in $x\ge0$, since the teacher is affine and the student a sum of absolute values of affine functions. On the opposing sign we construct $G_j$ as follows. For $h>b_0$ take $G_j=D$. For $0<h\le b_0$ let $\Pi$ be the orthogonal projection in the half-normal law onto $1,x$, and put
\[
B_h=2(\lambda h^2-x)_+,\qquad A_h=\Pi(D+B_h),\qquad G_j=A_h-B_h .
\]
Use zero on the other sign or at $h=0$. In all cases the moments against $1,x$ on each half line are preserved.

Denote the moments of $D$ by $m_h,n_h$ and those of $D+B_h$ by $m',n'$. Direct integration gives, for every $h\ge0$,
\begin{equation}\label{f:eq9}
\begin{aligned}
m_h&=2c(1-e^{-h^2/2}),&\quad ch^2(1-h^2/4)&\le m_h\le ch^2,\\
n_h&=2c\int_0^hx^2e^{-x^2/2}\,dx,&\quad(2c/3)h^3(1-.3h^2)&\le n_h\le(2c/3)h^3 .
\end{aligned}
\end{equation}
The bounds integrate $1-x^2/2\le e^{-x^2/2}\le1$. Inverting the Gram matrix with diagonal $1,1$ and off-diagonal $c$ gives
\[
A_h(x)=\frac{m'-cn'+(n'-cm')x}{\delta_0}.
\]
For $0<h\le b_0$, $m'-m_h\le c\lambda^2h^4$ by the area of the triangle. Also $n'/m'\le2h/3$. Indeed multiplying a measure by a decreasing density can only lower its mean, since the covariance of the identity and a decreasing function is nonpositive by averaging the product of their differences on two independent copies. The means for $2x$ on $[0,h]$ and for $B_h$ before this weighting are $2h/3$ and $\lambda h^2/3$, respectively, by integration. This argument also gives $n_h/m_h\le2h/3$.

Thus $A_h$ decreases strictly and $\delta_0A_h(h)\ge m'(1-2ch/3-ch)>0$. Moreover $\lambda^2h\le(2c/3)(1-.3h^2)$ implies $m'-m_h\le cn_h$, so $A_h(0)\le ch^2/\delta_0<2\lambda h^2$. Since $\lambda h^2<h$, $D+B_h\ge2\lambda h^2$ on $[0,h)$ and vanishes on $[h,\infty)$. Hence $D-G_j$ has signs $+,-,+$ with breaks at $h$ and at the root of $A_h$ beyond $h$. Subtract from $f$ its secant through these two arguments. Convexity makes the difference nonpositive between them and nonnegative outside. The secant pairs to zero with $D-G_j$ by the two moments. Therefore $\langle f,D_j\rangle\ge\langle f,G_j\rangle$ after averaging. With $G=\sum_jG_j$, \eqref{f:eq8} yields
\begin{equation}\label{f:eq10}
\|f\|^2+\langle f,G\rangle\le0,\qquad\|2f+G\|\le\|G\| .
\end{equation}

\subsection{Size and second moment of one replacement}

For $t=t_j>0$ put $g_j=G_j/t^2$. We prove
\begin{equation}\label{f:eq11}
\|g_j\|^2\le2.629-4.5\,t,\qquad-.84\le\langle g_j,X_j^2-1\rangle\le0 .
\end{equation}
Consider first the opposing sign with $0<h\le b_0$. The decomposition $G_j=\Pi D-(I-\Pi)B_h$ is orthogonal. Thus
\begin{equation}\label{f:eq12}
\begin{aligned}
\E_xG_j^2&\le\frac{m_h^2-2c\,m_hn_h+n_h^2}{\delta_0}+c(2\lambda)^3h^6/6\\
&\le\frac{c^2h^4}{\delta_0}\Big(1-4ch/3+4h^2/9\Big)+c(2\lambda)^3h^6/6 .
\end{aligned}
\end{equation}
The first line uses the inverse Gram matrix and $c\int_0^{\lambda h^2}4(\lambda h^2-x)^2dx$. For the second, Taylor's formula gives $m_h/(ch^2)\le1-h^2/4+h^4/24\le1-.24h^2$. By \eqref{f:eq9}, $n_h/m_h\ge(2h/3)(1-.3h^2)$. Dividing $m_h^2-2cm_hn_h$ by $c^2h^4$ therefore gives at most
\[
(1-.24h^2)^2(1-4ch/3+.4ch^3)\le1-4ch/3 .
\]
Indeed $1-4ch/3>0$, and the reduction in this term from the squared factor is at least
\[
h^2(.24)(2-.24b_0^2)(1-4cb_0/3)>.4\,cb_0h^2\ge.4\,ch^3 .
\]
The bound for $n_h^2$ follows directly from \eqref{f:eq9}.

The last line of \eqref{f:eq12} is nonnegative for all $h$, since its quadratic is $(2h/3-c)^2+\delta_0$. Average it over all $Y$ with sign probability $1/2$ and divide by $t^4$. Using the fourth through sixth moments gives
\[
\frac{3c^2}{2\delta_0}-\frac{16c^4}{3\delta_0}\,t+\frac{15}{2}\Big(\frac{4c^2}{9\delta_0}+\frac{c(2\lambda)^3}{6}\Big)t^2\le2.629-5.94\,t+16.47\,t^2 .
\]
For $h>b_0$ add the full bound $\E_xD^2\le4ch^3/3$. With $a_*=b_0/t$, integration of $y^3e^{-y^2/2}$ gives $\E[|Y|^3\mathbf 1_{\{|Y|>a_*\}}]=c(a_*^2+2)e^{-a_*^2/2}$. The additional cost after averaging and division is at most
\[
\frac{2c^2}{3t}(a_*^2+2)e^{-a_*^2/2}=t\,R(a_*),\qquad R(a)=\frac{2c^2}{3b_0^2}\,a^2(a^2+2)e^{-a^2/2}.
\]
For $a_*\ge b_0/T$, the logarithmic derivative is $2/a+2a/(a^2+2)-a<4/a-a<0$, and $R(b_0/T)<.011$. This proves the norm bound in \eqref{f:eq11}.

For $0<h\le b_0$ the moment against $X_j^2-1$ on the opposing sign is $c(n'-cm')/\delta_0+\E_x[B_h(1-x^2)]$. Indeed $\E_x[x(x^2-1)]=c$. The triangle ends before $1$, so its displayed contribution lies in $[0,c\lambda^2h^4]$. The whole moment is at least $-c^3h^2(1+\lambda^2b_0^2)/\delta_0$ by the upper bound on $m'$. Divided by $ch^2$ it is at most
\[
\frac{c(2b_0/3-c)(1-b_0^2/4)}{\delta_0}+\lambda^2b_0^2<-.9 ,
\]
using $n'/m'\le2b_0/3<c$ and the lower bound on $m_h$. For $h>b_0$ the moment lies between $-ch^2$ and $ch^4/2$ by separately integrating $-D$ and $x^2D$ with density bounded by $c$. After sign averaging and division by $t^2$, the lower bound is $-\max\{c^3(1+\lambda^2b_0^2)/(2\delta_0),\,c/2\}>-.84$, since $\E Y^2=1$. For the upper bound use $\E[Y^2\mathbf 1_{\{|Y|>a_*\}}]\le3/a_*^2<.12$ by the fourth moment. The result is at most $(c/2)[-.9(1-.12)+3T^2/2]<0$. This proves \eqref{f:eq11}.

\subsection{Two different teacher coordinates}

For distinct $j,l$ with $t_j,t_l>0$ we prove
\begin{equation}\label{f:eq13}
\langle g_j,g_l\rangle\le1.51 .
\end{equation}
Let $\Pi_j$ project onto functions affine in the signed $X_j$ with coefficients depending on the remaining coordinates. It takes the conditional moments against $1,X_j$ as coefficients, since these are orthonormal in that coordinate. The projections $\Pi_j,\Pi_l$ commute by integration in independent variables. Write $g_j'=\Pi_jg_j$ and $g_j''=g_j-g_j'$. With $t=t_j$, $Y=v_j^TX$ and $h=t|Y|$, preservation of both half-line moments gives
\[
g_j'=M(Y)+X_jN(Y),\qquad M=\frac{m_h}{2t^2},\qquad N=-\frac{\sgn(Y)\,n_h}{2t^2}.
\]
Here the factor $1/2$ is the sign probability. Put $M^0=cY^2/2$. By \eqref{f:eq9},
\[
0\le M^0-M\le ct^2Y^4/8,\qquad|N|\le ct|Y|^3/3 .
\]
Orthogonality of $M(Y)$ and $X_jN(Y)$ and the Gaussian moments imply
\begin{equation}\label{f:eq14}
\begin{aligned}
\|g_j'\|^2&\le3c^2/4+15c^2T^2/9<.486,\\
\|g_j'-M^0\|^2&\le105c^2T^4/64+15c^2T^2/9<(.086)^2,\\
\|g_j'\|^2&\ge(c^2/4)(3-7.5\,t^2)\ge.1591\,(3-7.5\,t^2),\qquad\|g_j''\|<1.48 .
\end{aligned}
\end{equation}
For the lower bound use $M^2\ge(M^0)^2-2M^0(M^0-M)$, then subtract from \eqref{f:eq11} for $g_j''$.

Two orthogonal functions in the kernel of $\Pi_j$ are
\[
\Upsilon_1=c^2-c|X_j|,\qquad\Upsilon_2=\sgn(X_j)(1-c|X_j|)\,Y .
\]
Indeed parity gives orthogonality and the remaining vanishing moments are $\E\Upsilon_1=0$ and $\E_x[x(1-cx)]=0$. Their squared norms are $c^2\delta_0$ and $\delta_0$, by expansion. Both belong to the range of $\Pi_l$, since $Y$ is linear in the other coordinates. Their inner products with $g_j''$ equal those with $g_j$. Again using the two preserved moments,
\[
\begin{aligned}
\langle g_j,\Upsilon_1\rangle&=\E[c^2m_h-cn_h]/(2t^2)\ge(c^3/2)(1-4t/3-.75t^2),\\
-\langle g_j,\Upsilon_2\rangle&=\E[|Y|(m_h-cn_h)]/(2t^2)\ge c^2(1-t-t^2).
\end{aligned}
\]
In the first line \eqref{f:eq9} gives $(c^3/2)(1-3t^2/4)-(c^2t/3)(2c)$. In the second it gives $(c/2)(2c-8ct^2/4)-(c^2t/3)\,3$. Both lower bounds are positive. Subtracting the squared projections onto $\Upsilon_1,\Upsilon_2$ from the bound for $\|g_j''\|^2$ yields
\[
\begin{aligned}
\|(I-\Pi_l)g_j''\|^2&\le2.629-4.5\,t-.1591(3-7.5\,t^2)\\
&\quad-.2788(1-4t/3-.75t^2)^2-1.115(1-t-t^2)^2<.76 .
\end{aligned}
\]
Here the exact projection coefficients in the lower bounds are $c^4/(4\delta_0)$ and $c^4/\delta_0$. For the final inequality use $(1-u)^2\ge1-2u$ and $t^2\le Tt$.

By commutation and self-adjointness,
\[
\langle g_j'',g_l''\rangle=\langle(I-\Pi_l)g_j'',(I-\Pi_j)g_l''\rangle\le.76 .
\]
Writing $Y=sX_l+Y'$ where $s=v_j^Te_l$ and $Y'$ uses neither coordinate $j$ nor $l$, we have $(I-\Pi_l)M^0=(c/2)s^2(X_l^2-1)$. Hence $\langle M^0,g_l''\rangle=(c/2)s^2\langle X_l^2-1,g_l\rangle\le0$ by \eqref{f:eq11}. Each mixed product $\langle g_j',g_l''\rangle$ is therefore at most $.086(1.48)$ by \eqref{f:eq14}. The contribution from $\langle g_j',g_l'\rangle$ is at most $.486$ by Cauchy-Schwarz. Thus the sum is at most $.486+.76+2(.086)(1.48)<1.51$, proving \eqref{f:eq13}.

\subsection{Summing the replacements}

Let $S_3=\sum_jt_j^3$. By \eqref{f:eq11}, \eqref{f:eq13} and $2t_j^2t_l^2\le t_j^4+t_l^4$,
\begin{equation}\label{f:eq15}
\|G\|^2\le\sum_j\big[2.629-4.5\,t_j+1.51(k-1)\big]t_j^4\le.414\,S_3 .
\end{equation}
Indeed the bracket times $t_j$ increases up to $\tau_k$, since $2.629-9T>0$. For $k\le3$ its endpoint value is largest at $3$. For $k\ge3$ that value is
\[
1.51\,q+(2.629-1.51)(q/k)-4.5(q/k)^2 .
\]
It increases in $q/k$ up to $T$ since $2.629-1.51>9T$. Thus $k=3$ suffices throughout.

\subsection{Pairing the replacements with the tests}

We claim, for positive $t_j,t_l$,
\begin{equation}\label{f:eq16}
\langle g_j,Q_l\rangle\ge0\quad(j\ne l),\qquad\langle g_j,Q_j\rangle\ge-1.7\,t_j^3 .
\end{equation}
For $j\ne l$ only $M(Y)$ contributes, by integrating in $X_j$. Put $t=t_j$, $s=v_j^Te_l$, $D_0=1+t^2(1-s^2)$. Conditionally on $X_l=x$, $Y$ has the law of $sx+\sqrt{1-s^2}\,Z$. Completing the square in the combined exponent $-(Z^2+t^2Y^2)/2$ gives
\[
Z^2+t^2Y^2=D_0\Big(Z+\frac{t^2sx\sqrt{1-s^2}}{D_0}\Big)^2+\frac{t^2s^2x^2}{D_0}.
\]
Thus the conditional mean of $M$ is even and equals
\[
m(x)=\frac{c}{t^2}\Big(1-D_0^{-1/2}e^{-t^2s^2x^2/(2D_0)}\Big).
\]
For $x\ge0$ its derivative is at most $cs^2x$, since the remaining multiplier is $D_0^{-3/2}$ times the exponential. With $u_l=t_l$, integration by parts as in the section ``What the test detects'' bounds the pairing with the first term of $Q_l$ below by $-c^2s^2u_l^4|I_2|/2$. For the second term, condition instead on $Y$. The conditional mean of $X_l^2-1$ is $s^2(Y^2-1)$. Scaling the Gaussian integral gives $\E[e^{-t^2Y^2/2}Y^n]=(1+t^2)^{-(n+1)/2}$ for $n=0,2$. Hence
\[
\langle M,X_l^2-1\rangle=cs^2(1+t^2)^{-3/2}.
\]
The correction covers the possible negative pairing since $cT|I_2|/2<.6/(1+T^2)^{3/2}$.

On the diagonal the correction costs at most $.605(.84)\,t^3$ by \eqref{f:eq11}. For the first term the density exponential cancels. On the opposing sign with $h\le b_0$ the affine part is decreasing, so it pairs nonnegatively by $K\ge0$. Since $H\le1-p$ and $\int_0^\infty B_h\,dx=\lambda^2h^4$, the triangle costs at most
\[
\frac{ct}{2t^2}(1-p)\lambda^2\,\E h^4=c(1-p)\lambda^2(3/2)\,t^3 .
\]
For $h>b_0$ use $|H|\le1$ and $\int_0^h2x\,dx=h^2$. With $a_*=b_0/t$ the cost is at most
\[
\frac{ct}{2}\E\big[Y^2\mathbf 1_{\{|Y|>a_*\}}\big]\le\frac{c^2t}{2a_*}(a_*^2+2)e^{-a_*^2/2}=t^3\,\frac{3R(a_*)}{4a_*}<.002\,t^3 ,
\]
using the third tail moment from the section on size and second moment. Adding the three costs proves \eqref{f:eq16}.

\subsection{Conclusion}

Let $Q=\sum_jQ_j$. By centring and independence $\|Q\|^2\le.217\,S_3$. From \eqref{f:eq5} and \eqref{f:eq16}, $\langle f,Q\rangle\ge.15669\,S_3$ and $\langle G,Q\rangle\ge-1.7\sum_jt_j^5$. Thus \eqref{f:eq10} and \eqref{f:eq15} give
\[
\big[2(.15669)-1.7\,T^2\big]S_3\le\langle2f+G,Q\rangle\le\sqrt{.414(.217)}\;S_3 .
\]
The left coefficient is strictly larger. Hence $S_3=0$, so $G=0$ and \eqref{f:eq10} gives $F=0$. This proves the angular conclusion by contraposition. At positive loss choose $j$ with $t_j>\tau_k$ and apply \eqref{f:eq7} at $t=\tau_k$. This proves the loss bound. The argument includes dimension one since a transverse unit vector is used only for a finite strictly positive tangent. This proves Theorem~\ref{thm:gap-abs}.

\subsection{Scalar inequalities}\label{sec:f-scalar}

The script \texttt{sim/certify\_gap.py} verifies the following rational inequalities S1 to S8 with exact rational arithmetic (\texttt{fractions.Fraction}) and integers. The script rejects floating-point literals and the division operator, and must be run with assertions enabled. Use the lower endpoints for positive factors in lower bounds and the upper endpoints in upper bounds. Reverse these choices for reciprocals and negated factors.

\medskip\noindent\textbf{S1. Gaussian constant.} We have $q=3T$, $0<T<b_0<1$, $L>3$, $.056\,T^3=.000026574912$ and $.056/4=.014$. Use
\[
c_-=.79788<c<c_+=.79789,\qquad\delta_-=1-c_+^2<\delta_0<1-c_-^2=\delta_+ .
\]
Indeed $\pi/4=\arctan(1/2)+\arctan(1/3)$ by the addition formula, since the sum is in $(0,\pi/2)$ and has tangent one. For each argument $x$ use $D(x)=\sum_{j=0}^{23}(-1)^jx^{2j+1}/(2j+1)$ and $D(x)+x^{49}/49$ as lower and upper bounds, by integrating the geometric expansion of $1/(1+x^2)$. Four times the respective sums give $\pi_-,\pi_+$ with $c_-^2\pi_+<2<c_+^2\pi_-$. For exponentials below, let $E(x)=\sum_{j=0}^{48}x^j/j!$. For $0<x<50$,
\[
E(x)<e^x<E(x)+\frac{x^{49}}{49!\,(1-x/50)}
\]
by bounding successive ratios in the tail by $x/50$.

\medskip\noindent\textbf{S2. Test integrals.} We have $0<p<1-p<1$, $I_0=0$, $I_1=-.8$, $I_2<0$, $V_0=2/5-4/(9L)$ and $0<V_2<.476$. Put
\[
D_A=\sum_{j=0}^{39}\frac{(-1)^jI_{2j+2}}{2^jj!\,(2j+1)(2j+2)},\qquad\epsilon=\frac{c_+L^{83}}{2^{40}\,40!\,81\cdot82}.
\]
Taylor's formula for $e^{-v^2/2}$ through degree $39$ in $v^2/2$ bounds the error by $v^{80}/(2^{40}40!)$. Integrate twice from zero using $U(0)=c$, $U'(0)=0$, then against $H$. Since $|H|\le1$ and $I_0=0$, $|A_0-.8-cD_A|\le\epsilon$. With $\beta_*=1.00304(.8-.19823)$ the rational inequalities are
\[
\begin{gathered}
D_A<0,\qquad.19823<.8+c_+D_A-\epsilon,\qquad.8+c_-D_A+\epsilon<.19825,\\
1+T^2<(1.00304)^2,\qquad.6<.8-.19825<\beta_*<.605,\qquad c_-(.8-\beta_*)>.15669 .
\end{gathered}
\]

\medskip\noindent\textbf{S3. Derivative and norm.} For $z=(LT)^2$,
\[
\begin{gathered}
e^{9/2}<1+9/z,\qquad(z/9)\,e^{L^2/2}<c_-L,\qquad e^{z/2}<1+.52\,z,\\
c_+\big(V_0+.52\,T^2(.476)\big)+2(.605)^2T^3<.217,\qquad(.15669)^2>2(.217)(.056).
\end{gathered}
\]

\medskip\noindent\textbf{S4. Projection on a half line.} Put $u=2/3$. Then
\[
\begin{gathered}
\lambda b_0<1,\quad ub_0<c_-,\quad(1+u)c_+b_0<1,\quad c_+<2\lambda\delta_-,\\
\lambda^2b_0<uc_-(1-.3\,b_0^2),\qquad1/4-b_0^2/24>.24,\\
1-.24\,b_0^2>0,\quad1-2uc_+b_0>0,\quad.24(2-.24\,b_0^2)(1-2uc_+b_0)>.4\,c_+b_0 .
\end{gathered}
\]

\medskip\noindent\textbf{S5. Size and moment.} Put $C_1=2.629$, $D_1=4.5$, $a_*=b_0/T$. Then
\[
\begin{gathered}
\frac{3c_+^2}{2\delta_-}<C_1,\qquad\frac{16c_-^4}{3\delta_+}>5.94,\qquad\frac{15}{2}\Big(\frac{4c_+^2}{9\delta_-}+\frac{c_+(2\lambda)^3}{6}\Big)<16.47,\\
a_*>5,\quad\frac{2c_+^2(a_*^2+2)}{3T^2\,E(a_*^2/2)}<.011,\quad5.94-16.47\,T-.011>D_1,\\
\frac{c_-(ub_0-c_-)(1-b_0^2/4)}{\delta_+}+\lambda^2b_0^2<-.9,\quad\max\Big(\frac{c_+^3(1+\lambda^2b_0^2)}{2\delta_-},\frac{c_+}{2}\Big)<.84,\\
3(T/b_0)^2<.12,\qquad3T^2/2<.9(1-.12).
\end{gathered}
\]

\medskip\noindent\textbf{S6. Two projections.} Write $\mu=.1591$, $v=.2788$, $w=1.115$, $N_*=15c_+^2T^2/9$. Then
\[
\begin{gathered}
c_-^2/4>\mu,\qquad c_-^4/(4\delta_+)>v,\qquad c_-^4/\delta_+>w,\\
3c_+^2/4+N_*<.486,\quad105c_+^2T^4/64+N_*<(.086)^2,\quad C_1-\mu(3-7.5\,T^2)<(1.48)^2,\\
7.5\,T^2<3,\qquad4T/3+.75\,T^2<1,\qquad T+T^2<1,\\
C_1-3\mu-v-w<.76,\qquad-D_1+7.5\,\mu T+2v(4/3+.75\,T)+2w(1+T)<0,\\
.486+.76+2(.086)(1.48)<1.51 .
\end{gathered}
\]

\medskip\noindent\textbf{S7. Sum.} We have
\[
C_1>C_1-1.51>2D_1T,\qquad[C_1+2(1.51)-D_1T]\,T<.414 .
\]

\medskip\noindent\textbf{S8. Pairings and conclusion.} We have
\[
\begin{gathered}
T|I_2|(1+T^2)(1.00304)/2<.6,\qquad3(.011)/(4a_*)<.002,\\
.605(.84)+c_+(1-p)\lambda^2(3/2)+.002<1.7,\\
2(.15669)-1.7\,T^2>0,\qquad[2(.15669)-1.7\,T^2]^2>.414(.217).
\end{gathered}
\]

%% file: appG.tex
\section{The loss threshold in dimension three}\label{app:gap3}

This appendix proves the constants stated for $k=3$ in Theorem~\ref{thm:gap}. Let $X$ have the standard Gaussian distribution in $\R^3$, with coordinate vectors $e_1,e_2,e_3$. Write $K_w=|w\cdot X|$. For a finite list of rows $w_i\in\R^3$ put
\[
f_V=\sum_{j=1}^3K_{e_j},\qquad f_W=\sum_iK_{w_i},\qquad\mathsf r=f_W-f_V,\qquad F=\tfrac12\E\,\mathsf r^2 .
\]
We use the Gaussian $L^2$ inner product and norm for random variables. Angles are between lines, so they lie in $[0,\pi/2]$. Define $t_j=\min_{i:w_i\ne0}\tan\angle(e_j,w_i)$, with value $+\infty$ for a perpendicular line or an empty minimum. The symbols $\varsigma,L,h,\Xi,T,A,B,H,\mathsf c,\mathsf q,\mathsf e,\mathsf d,\Pi,\mathsf D$ are local to this appendix.

\begin{appthm}\label{thm:gap3-abs}
Suppose the first derivative of $F$ vanishes in every nonzero row. If $F>0$, then
\[
F>0.0016,\qquad\max_jt_j>0.195 .
\]
If at least one coordinate axis occurs among the rows, the maximum exceeds $0.24375$. If two occur, it exceeds $0.27$.
\end{appthm}

The hypothesis includes every local minimum, even when some rows vanish. The proof uses a function for each axis whose inner product with $K_u$ is nonnegative outside a prescribed cap. Its inner product with the teacher is negative. We estimate the cost of using three such functions together.

\subsection{Stationarity and two lower bounds}

For $w\ne0$ the derivative of $K_w$ along $a$ is $(a\cdot X)\sgn(w\cdot X)$ in $L^2$. Indeed the difference quotients converge almost surely and are bounded by $|a\cdot X|$. Hence for every unit representative $u$ of a nonzero row,
\[
\langle\mathsf r,(a\cdot X)\sgn(u\cdot X)\rangle=0\qquad(a\in\R^3).
\]
Taking the radial derivatives and adding with the row lengths as weights gives $J:=\langle\mathsf r,f_W\rangle=0$.

Put $T=0.27$. When all $t_j\le T$, choose a nearest row line for each axis, represented by $e_j+t_jv_j$ with $v_j$ a perpendicular unit vector. Set
\[
E_j=|X_j|-X_j\sgn(X_j+t_jv_j\cdot X),\qquad E=\sum_jE_j .
\]
Then $\langle\mathsf r,f_V-E\rangle=0$, so $J=\|\mathsf r\|^2+\langle\mathsf r,E\rangle$.

For each axis we construct $Q_j(t)$, for any $0\le t\le T$, with
\[
\langle Q_j(t),K_u\rangle\ge0\quad\text{if }\tan\angle(e_j,u)\ge t,\qquad\langle Q_j(t),f_V\rangle=-\mathsf c(t)\,t^3 .
\]
For slopes $\tau_j\le\min(t_j,T)$ in this range, write $Q=\sum_jQ_j(\tau_j)$ and $g_0=\sum_j\mathsf c(\tau_j)\tau_j^3$. Then $\langle\mathsf r,Q\rangle\ge g_0$ by nonnegativity on every row. We use
\begin{equation}\label{g:eq1}
\begin{aligned}
J&\ge g_0-\tfrac14\|Q-E\|^2,\\
2F&\ge2a\,g_0-a^2\|Q\|^2\qquad(a\ge0).
\end{aligned}
\end{equation}
For the first inequality expand $\|\mathsf r+(E-Q)/2\|^2$ and use the identity for $J$. We use this bound with all $\tau_j=t_j\le T$. The second follows from $\|\mathsf r-aQ\|^2\ge0$ and needs only the cap restrictions. In particular we may use just one cap by taking the other slopes zero.

\subsection{A function for one cap}

Fix an axis $e_j$ and write $x=X_j$, $U=|x|$, $\rho=|X-xe_j|$, $z=U/\rho$, using Euclidean length for vectors. Put
\[
\varsigma=2/\pi,\qquad L=13/10,\qquad h=3L/\pi,\qquad\Xi=2|X|/3 .
\]
The Gaussian direction is uniform on the sphere and independent of the radius, whose mean square is $3$. A signed coordinate on the unit sphere is uniform on $[-1,1]$, by the area of spherical strips. Thus $\langle\Xi,K_u\rangle=1$ for unit $u$ and $\|\Xi\|^2=4/3$. Since $U/|X|=z/\sqrt{1+z^2}$, we have
\[
\E[\rho^2g(z,\phi)]=3\int_0^\infty\operatorname{avg}_\phi g(z,\phi)\,(1+z^2)^{-5/2}dz,
\]
where $\phi$ is the uniform azimuth and any dependence on the sign of $x$ is averaged first.

For $0\le t\le T$ set
\[
\begin{aligned}
s_t&=\sqrt{1+t^2},&p_t&=1-\arctan(t)/t,\\
A&=\frac{h\,(s_t-13t/12)}{1+\varsigma tp_t-\varsigma s_t},&B&=h+\varsigma A,\\
H&=L\rho\,(t-z)_+(1+z^2)^{5/2},&Q_j(t)&=H+t^2(AU-B\Xi).
\end{aligned}
\]
Here $a_+=\max(a,0)$, and $p_0=0$. At $t=0$ we have $Q_j(0)=0$ and a zero gap gives $E_j=0$. The scalar verification in Section~\ref{sec:g-verify} gives
\begin{equation}\label{g:eq2}
2.67<A<3.43,\qquad B>2.94 .
\end{equation}

Let $t>0$, let $u$ be unit and write $b_u=\sqrt{1-(u\cdot e_j)^2}$. The cap condition is $b_u\ge t/s_t$. We have
\[
\langle U,K_u\rangle=\varsigma\big(b_u+\sqrt{1-b_u^2}\arccos b_u\big).
\]
Indeed, with $\theta=\arcsin b_u$, polar integration in the plane of the two lines gives $2/\pi$ times the integral of $|\cos v\cos(v-\theta)|$ over $[-\pi/2,\pi/2]$. Splitting at $\theta-\pi/2$ gives $\sin\theta+(\pi/2-\theta)\cos\theta$ for this integral.

On $0\le z\le t$, put $w=z\sqrt{1-b_u^2}/b_u\le1$. Splitting the azimuthal integral at the zeros gives
\[
m(w)=\operatorname{avg}_\phi|\cos\phi+w|=\varsigma\big(\sqrt{1-w^2}+w\arcsin w\big)\ge\varsigma\,(1+w^2/2).
\]
This follows from $m'(0)=0$ and $m''(w)=\varsigma/\sqrt{1-w^2}\ge\varsigma$ in the interior. The factor in $H$ cancels the density, giving
\[
\langle H,K_u\rangle=3Lb_u\int_0^t(t-z)\,m(w)\,dz .
\]
Integrating the two terms in the lower bound yields
\[
t^{-2}\langle Q_j(t),K_u\rangle\ge\Pi(b_u)=h\Big(b_u+\frac{t^2}{12}(1/b_u-b_u)\Big)+A\varsigma\big(b_u+\sqrt{1-b_u^2}\arccos b_u\big)-B .
\]
The first term at $b_u=t/s_t$ is $13ht/(12s_t)$ and the coefficient of $A$ there is $(1+\varsigma tp_t)/s_t$. Thus the choices of $A,B$ give $\Pi(t/s_t)=\Pi(1)=0$. At $b_u=1$ the bound is exact.

To check the whole interval, put $\mathsf D(b)=b\arccos b/\sqrt{1-b^2}$. Then
\[
\Pi'(b)=h\big[1-t^2(1+b^{-2})/12\big]-A\varsigma\,\mathsf D(b).
\]
On $[t/s_t,0.3]$ this is at least $h[1-(1+2T^2)/12]-3.43\cdot0.3>0$, since $\arccos b/\sqrt{1-b^2}\le\pi/2$ by concavity of sine. Also
\[
\mathsf D'(b)=\frac{\int_b^12\sqrt{1-v^2}\,dv}{(1-b^2)^{3/2}}\ge\frac23,
\]
by inserting a factor $v$ in the numerator. Thus on $[0.3,1)$, $\Pi''(b)\le hT^2/(6\cdot0.3^3)-2A\varsigma/3<0$. Concavity gives $\Pi\ge0$ up to $1$.

Finally $\langle H,U\rangle=3L\int_0^t(t-z)z\,dz=Lt^3/2$. The other two teacher terms vanish against $Q_j(t)$ by equality at the equator. Therefore
\begin{equation}\label{g:eq3}
\mathsf c(t)=\frac{B-A}{t}-\frac L2=\frac{13h/12-A\,(t/(1+s_t)-\varsigma p_t)}{s_t}-\frac L2 .
\end{equation}
The second expression follows from $s_tB=13ht/12+A(1+\varsigma tp_t)$ and gives the limit at zero.

\subsection{Norms for one axis}

Write $Z=t^2$ and suppress the argument $t$. When $E_j$ is used, its slope is $t$. Define
\[
\begin{aligned}
\mathsf q&=L^2(1+Z/4+2Z^2/35)+t\big[(A-B)^2+B^2/3+AtL-2BL(1+2Z/25)\big],\\
\mathsf e&=\frac8\pi\Big(\frac13-\frac{2Z}5+\frac{3Z^2}7\Big),\\
\mathsf d&=\mathsf q+(1-AZ)\,\mathsf e-\frac{12L}\pi\Big(\frac\pi8-\frac29\Big)+2tB\Big(\frac12-\frac{3Z}8+\frac{5Z^2}{16}\Big).
\end{aligned}
\]
We will use
\begin{equation}\label{g:eq4}
\|Q_j\|^2\le\mathsf q\,t^3,\qquad\|Q_j-E_j\|^2\le\mathsf d\,t^3 .
\end{equation}
For $t>0$ the integration rule gives
\[
\begin{aligned}
\|H\|^2&=3L^2\int_0^t(t-z)^2(1+z^2)^{5/2}dz\le L^2t^3(1+Z/4+2Z^2/35),\\
\langle H,\Xi\rangle&=2L\int_0^t(t-z)\sqrt{1+z^2}\,dz\ge Lt^2(1+2Z/25).
\end{aligned}
\]
Indeed on $[0,T^2]$ we have $(1+y)^{5/2}\le1+5y/2+2y^2$ by the second derivative bound and $\sqrt{1+y}\ge1+0.48y$ by squaring. Expanding $\|Q_j\|^2$ now gives the first estimate, since $\|AU-B\Xi\|^2=(A-B)^2+B^2/3$.

On the set where the two signs disagree $E_j=2U$, and elsewhere $E_j=0$. In the plane of $e_j,v_j$ the disagreement consists of two sectors of angle $\arctan t$. Measuring angle from the line $x=0$ and using mean squared planar radius $2$ gives
\[
\|E_j\|^2=\frac8\pi\int_0^{\arctan t}\sin^2\theta\,d\theta=\frac{8t^3}\pi\int_0^1\frac{y^2}{(1+Zy^2)^2}dy\le\mathsf e\,t^3 .
\]
We have $2\langle U,E_j\rangle=\|E_j\|^2$. For fixed $z\le t$ disagreement has azimuthal fraction $\arccos(z/t)/\pi$, and for $z>t$ it is impossible. Hence
\[
\begin{aligned}
\langle H,E_j\rangle&=\frac{6Lt^3}\pi\int_0^1(1-y)\,y\arccos y\,dy=\frac{6Lt^3}\pi\Big(\frac\pi8-\frac29\Big),\\
\langle\Xi,E_j\rangle&=\frac{4t^2}\pi\int_0^1\frac{y\arccos y}{(1+Zy^2)^2}dy\le t^2\Big(\frac12-\frac{3Z}8+\frac{5Z^2}{16}\Big).
\end{aligned}
\]
Here we used $(1+w)^{-2}\le1-2w+3w^2$ for $w\ge0$ in both upper bounds, and integration by parts gives $\int_0^1y^n\arccos y\,dy=(n+1)^{-1}\int_0^{\pi/2}\sin^{n+1}\theta\,d\theta$. The second square equals $\|Q_j\|^2+(1-AZ)\|E_j\|^2-2\langle H,E_j\rangle+2t^2B\langle\Xi,E_j\rangle$. Since $1-AZ>0$, this proves \eqref{g:eq4}, including the trivial case $t=0$.

Section~\ref{sec:g-verify} verifies the following bounds on the entire interval $0\le t\le T$:
\begin{equation}\label{g:eq5}
4\mathsf c-\mathsf d>0.78-2.4\,t,\qquad0.9\,\mathsf c-0.45^2\,\mathsf q>0.166 .
\end{equation}

\subsection{Terms involving two axes}

For distinct $i,j$ and arbitrary slopes $t_i,t_j$ in $[0,T]$, we claim
\begin{equation}\label{g:eq6}
\langle Q_i,Q_j\rangle\le0.24\,t_i^2t_j^2,\qquad\langle E_i,E_j\rangle\le0.56\,t_i^2t_j^2,\qquad\langle Q_i,E_j\rangle\ge0 .
\end{equation}
We may assume both slopes are positive.

\subsubsection{The two functions \texorpdfstring{$Q_i,Q_j$}{Qi, Qj}}

On the unit sphere the two signed coordinates $x,y$ along the axes have the density
\[
\frac1{2\pi\sqrt{1-x^2-y^2}}
\]
on the unit disc, by adding the area elements of the two hemispheres. There
\[
H_i=L\big(t_i\sqrt{1-x^2}-|x|\big)_+(1-x^2)^{-5/2}\le L\,(t_i-|x|)_+(1-x^2)^{-5/2}.
\]
The corresponding bound for $H_j$ restricts the product to the rectangle $|x|\le t_i$, $|y|\le t_j$. On it,
\[
(1-x^2-y^2)^{-1/2}\le(1+0.6x^2)(1+0.6y^2),\qquad(1+0.6x^2)(1-x^2)^{-5/2}\le1+4x^2 .
\]
Indeed $(1-w)^{-1/2}\le1+0.6w$ up to $2T^2$, and $(1+0.6w)(1-w)^{-5/2}\le1+4w$ up to $T^2$. Both left sides are convex, so the endpoint comparisons suffice. Using $\int_{-t}^t(t-|x|)(1+4x^2)\,dx=t^2(1+2t^2/3)$ and restoring the mean squared radius gives
\[
\frac{\langle H_i,H_j\rangle}{t_i^2t_j^2}\le\frac{3L^2}{2\pi}(1+2T^2/3)^2 .
\]
We have $\langle H_i,U_j\rangle=ht_i^2$, $\langle H_i,\Xi\rangle\ge Lt_i^2$ and $\langle U_i,U_j\rangle=\varsigma$. Thus the remaining terms in $\langle Q_i,Q_j\rangle/(t_i^2t_j^2)$ are at most
\[
h(A_i+A_j)-L(B_i+B_j)+\varsigma A_iA_j-A_iB_j-A_jB_i+4B_iB_j/3 .
\]
Substituting $\varsigma A_i=B_i-h$ and its counterpart gives the total bound
\[
\frac{\pi h^2}6(1+2T^2/3)^2+(4/3-\pi/2)B_iB_j+\tfrac L2(B_i+B_j)-\pi h^2/2 .
\]
It decreases in each variable for $B_i,B_j\ge2.94$, and at $B_i=B_j=2.94$ it is less than $0.24$.

\subsubsection{The two disagreements}

Let $x=X_i/X_\ell$ and $y=X_j/X_\ell$, where $\ell$ is the remaining index. The density for integration with weight $X_\ell^2$ is $\frac3{2\pi}(1+x^2+y^2)^{-5/2}$. Indeed the substitution $(X_i,X_j,X_\ell)=(rx,ry,r)$ has Jacobian $r^2$, and the fourth moment of a standard Gaussian is $3$. On the common disagreement set,
\[
|x|\le t_i\,|a_1+b_1y|\le t_i\sqrt{1+y^2},\qquad|y|\le t_j\,|c_1+d_1x|\le t_j\sqrt{1+x^2},
\]
where $a_1^2+b_1^2=c_1^2+d_1^2=1$. Bounding the larger absolute ratio first gives $\max(|x|,|y|)\le T\mathsf D_0$ with $\mathsf D_0=(1-T^2)^{-1/2}$, and then $|x|\le t_i\mathsf D_0$, $|y|\le t_j\mathsf D_0$.

If $|a_1|>|b_1|T\mathsf D_0$, the sign of $a_1+b_1y$ is fixed. Disagreement forces $x$ to have the opposite sign, up to null sets. The integral of $2|x|$ over the resulting half interval is $t_i^2\mathsf D_0^2$. Otherwise $|x|\le2t_iT\mathsf D_0$, and both signs together give an integral at most $8t_i^2T^2\mathsf D_0^2\le t_i^2\mathsf D_0^2$. In either case this enclosing interval is independent of $y$. The identical argument for $y$ gives a rectangle containing the common set. Integrating $4|xy|$ there with the density bounded by $3/(2\pi)$ proves the second estimate, since $3\mathsf D_0^4/(2\pi)<0.56$.

\subsubsection{The mixed term}

Use $t,A,B$ for axis $i$. For unit $u$ put $y=(u\cdot e_i)^2$ and $b_u=\sqrt{1-y}$. By symmetry $\mathsf f(y)=t^{-2}\langle Q_i,K_u\rangle$ depends only on $y$. In the range $0\le y\le T^2/(1+T^2)$ we have
\[
\mathsf f(y)=\frac{3L}{t^2}\int_0^t(t-z)\,b_u\,m(w)\,dz+A\varsigma\big(b_u+\sqrt y\arcsin\sqrt y\big)-B,\qquad w=z\sqrt y/b_u .
\]
Here $w\le T^2<1$. The integrand is smooth in $y$ up to zero since $m$ is even and analytic near zero. Using $m(w)-wm'(w)=\varsigma\sqrt{1-w^2}$, differentiation gives
\[
(2y\partial_y-1)\big[b_u\,m(w)\big]=-\varsigma\sqrt{1-w^2}/b_u,\qquad(2y\partial_y-1)\big[b_u+\sqrt y\arcsin\sqrt y\big]=-b_u .
\]
It follows that
\[
2y\mathsf f'(y)-\mathsf f(y)\ge B-A\varsigma b_u-h/b_u=(1-b_u)(A\varsigma-h/b_u)\ge0
\]
by \eqref{g:eq2} and $2.67\varsigma>h\sqrt{1+T^2}$.

At $v=e_j+t_jv_j$ we have $y=(v\cdot e_i)^2/|v|^2$ in this range. The derivative of $t^2|v|\mathsf f(y)$ along $e_j$ is $t^2(\mathsf f(y)-2y\mathsf f'(y))/|v|$, since $v\cdot e_j=1$ and $i\ne j$. This is $\langle Q_i,X_j\sgn(v\cdot X)\rangle$. Subtracting it from $\langle Q_i,K_{e_j}\rangle=0$ proves the last part of \eqref{g:eq6}.

\subsection{Combining the bounds}

If some $t_j\ge T$, use only that cap at slope $T$ in the second part of \eqref{g:eq1}. With $a=0.45$, \eqref{g:eq4} and \eqref{g:eq5} give $2F>0.166\,T^3>0.0032$. The angle conclusion is immediate. This covers infinite gaps, including the empty student.

We now treat all $t_j\le T$, including equality for the stronger conclusions about axes. Write $S_m=\sum_jt_j^m$ and $\mathsf b=(S_3/3)^{1/3}$. If $S_3=0$, then $E=0$ and $0=J=\|\mathsf r\|^2$. Suppose $S_3>0$. By \eqref{g:eq1}, \eqref{g:eq4} and \eqref{g:eq6},
\[
4\sum_j\mathsf c(t_j)t_j^3\le\|Q-E\|^2\le\sum_j\mathsf d(t_j)t_j^3+0.8\sum_{i\ne j}t_i^2t_j^2 .
\]
Both mixed terms have negative signs in each ordered pair. By \eqref{g:eq5} at least one summand gives a strict inequality, so
\[
0.78\,S_3<2.4\,S_4+0.8\sum_{i\ne j}t_i^2t_j^2=0.8\,(2S_4+S_2^2).
\]
For $n$ positive entries,
\[
2S_4+S_2^2\le(n+2)(S_3/n)^{1/3}S_3\le5\,\mathsf bS_3 .
\]
Indeed, maximize the left side at fixed $S_3>0$ over $n$ nonnegative entries. A maximum exists by compactness. On the face of its positive entries, Lagrange multipliers make $2t_i+S_2/t_i$ constant. Distinct positive entries $a_1,d_1$ would give $2a_1d_1=S_2\ge a_1^2+d_1^2$, an impossibility. For $m_0$ equal positive entries the ratio to $S_3^{4/3}$ is $(m_0+2)/m_0^{1/3}$, increasing for $m_0=1,2,3$.

Consequently $\max_jt_j\ge\mathsf b>0.78/4=0.195$. With two positive entries the maximum exceeds $0.78/(0.8\cdot4)=0.24375$. A single positive entry would exceed $0.325$, impossible in this range. This proves the stronger angle conclusions as well.

Finally Cauchy's inequality gives $S_4\ge S_2^2/3$, and the power mean inequality gives $S_2\le3\mathsf b^2$. Hence
\[
\sum_{i\ne j}t_i^2t_j^2=S_2^2-S_4\le2S_2^2/3\le2\mathsf bS_3 .
\]
Apply the second part of \eqref{g:eq1} with all three caps and $a=0.45$. By \eqref{g:eq4}, \eqref{g:eq5} and \eqref{g:eq6},
\[
2F>0.166\,S_3-0.45^2\cdot0.24\sum_{i\ne j}t_i^2t_j^2\ge3\mathsf b^3\big(0.166-2\cdot0.45^2\cdot0.24\,\mathsf b\big)>0.0032 .
\]
The polynomial increases on $[0.195,0.27]$ and its value at the left endpoint is $0.00327098312775$. This proves Theorem~\ref{thm:gap3-abs}. By Lemma~\ref{lem:relu}, for the ReLU student with a learned linear term the loss at the best linear term is $F/4$. Thus every positive-loss stationary student in $\R^3$ has loss greater than $0.0004$ and satisfies the same angle bounds. For local minima in $\R^d$ with $d\ge3$ the rows lie in $\operatorname{span}(e_1,e_2,e_3)$ by Proposition~\ref{prop:confinement}, so the same bounds hold. \hfill$\square$

\subsection{Exact scalar verification}\label{sec:g-verify}

All terminating decimals denote rationals. The script \texttt{sim/certify\_gap\_3.py} verifies \eqref{g:eq2} and \eqref{g:eq5} by interval arithmetic on the closed intervals $[i/10000,(i+1)/10000]$, $0\le i<2700$. It also checks the fixed numerical comparisons used above. It is run with standard Python~3 and assertions enabled.

Endpoints are integers in units of $1/M$, $M=10^{15}$. Addition and negation are exact. Products use all four endpoint products, rounding the minimum down and the maximum up after division by $M$. Reciprocals use $M^2$ divided by the endpoints in reverse order, with a check that the lower endpoint is positive. For a square root the program multiplies the endpoints by $M$ and takes integer square roots, adding one unit at the upper end. Every strict comparison separates the two closed intervals.

For $z=t^2$, the alternating series gives
\[
\frac{\arctan t}{t}\in\sum_{j=0}^8\frac{(-z)^j}{2j+1}+\Big[-\frac{z^9}{19},0\Big],
\]
including the limit at zero. The program evaluates the polynomial by Horner's rule and then adds the remainder interval. For $\pi$ it uses $16\arctan(1/5)-4\arctan(1/239)$. Indeed the tangent of $4\arctan(1/5)$ is $120/119$, and subtracting $\arctan(1/239)$ gives an angle in the first quadrant with tangent $1$. Each arctangent is enclosed between its first twelve and first thirteen alternating terms.

The fixed comparisons checked by the script are the following, with $Z=T^2$, $B=2.94$ and $f=1+2Z/3$:
\[
\begin{gathered}
h\big(1-(1+2Z)/12\big)>3.43\cdot0.3,\qquad hZ/(6\cdot0.3^3)<\tfrac23\cdot2.67\,\varsigma,\qquad2.67\,\varsigma>h\sqrt{1+Z},\\
(1+\tfrac65Z)^2(1-2Z)>1,\qquad(1+4Z)^2(1-Z)^5>(1+\tfrac35Z)^2,\qquad(\tfrac43-\tfrac\pi2)B+\tfrac L2<0,\\
\tfrac{\pi h^2f^2}{6}+(\tfrac43-\tfrac\pi2)B^2+LB-\tfrac{\pi h^2}2<0.24,\qquad\frac{3}{2\pi(1-Z)^2}<0.56,\\
0.166\,T^3/2>0.0016,\qquad\Big(0.166-\tfrac{81}{400}(0.24)\,2\,(0.195)\Big)\,3\,(0.195)^3/2>0.0016,\\
\tfrac{15}8\sqrt{1+Z}<2,\qquad0.48\cdot2+0.48^2Z<1,\qquad3.43\,Z<1,\qquad8Z<1,\\
3(0.166)-4\cdot2\cdot\tfrac{81}{400}(0.24)\,T>0,\qquad(n+2)^3(n+1)<(n+3)^3n\quad(n=1,2).
\end{gathered}
\]

%% file: appH.tex
\section{Two sufficient conditions for orthonormal teachers}\label{app:restricted}

This appendix proves Theorem~\ref{thm:restricted}. The teacher rows are $e_1,\dots,e_k$ with $k\le d$, and $m\ge k$. Symbols local to this appendix: $\eta$, $\rho_i$, $\mathbf R$, $\Lambda$, $\mathbf Z$, $\lambda$, $\mathcal P$, $\mathcal M$, the blocks $U_{ab}$, $x$, the number $s=\sqrt{1-x^2}$ (from its definition on), $b_*$, $e$, $u$, $v$, $h_0$, $j_F$, $\mathsf J$, $\mathbf M$, $\mathcal Q$, $\mathsf c$.

\begin{appthm}\label{thm:restricted-abs}
For $v_j=e_j$, every local minimum satisfying either of the following two conditions has zero loss.
\begin{enumerate}
\item After independent changes of the signs of the student rows and of the teacher coordinates, the student coordinates along the teacher axes are all nonnegative.
\item Discard zero rows and take one unit representative per distinct unoriented student line. With these rows in the matrix $U$, $\|UU^T-I\|_{\op}\le10^{-5}$.
\end{enumerate}
\end{appthm}

There is no bound on multiplicities. In particular the second condition allows arbitrary sign patterns and does not require the lines to be close to the teacher axes.

\subsection{Setting}

Assume positive loss for contradiction. Merge lines (Lemma~\ref{lem:merging}), denote their number by $n$ and their lengths by $r_i$, and use confinement (Proposition~\ref{prop:confinement}) to work in $\R^k$. By Lemma~\ref{lem:stationary} all rows are nonzero. For $k=1$ all lines coincide with the teacher and radial stationarity gives an exact fit. Hence take $k\ge2$.

Put $G=UU^T$, $C=G-I$, and let $A_i,D_i,\delta$ be as in Section~\ref{sec:ortho-eq}. Here $T(t)=tb(t)$ is applied entrywise, $Z_i=T(u_i)-D_iu_i$, and $\arcsin=\alpha$. By Lemma~\ref{lem:equations} (the off-diagonal entries of $C$ are those of $G$), the radial and tangential equations are
\begin{equation}\label{h:eq1}
\gamma r_i=\delta+A_i-\sum_{j\ne i}r_j\,\phi(C_{ij}),\qquad
Z_i=\sum_{j\ne i}r_j\,\alpha(C_{ij})\,(u_j-C_{ij}u_i).
\end{equation}
Rows in vector formulas may be transposed as needed. The series of $b$ and of $\phi(t)/t^2$ have nonnegative coefficients in $t^2$, the latter since $\phi'=\alpha$. Thus $1/2\le A_i\le\gamma$, $0\le D_i\le\gamma$ and $t^2/6\le b(t)\le\gamma t^2$ (Lemma~\ref{lem:series}).

\subsection{The first condition}

Sign the coordinates and rows as in the hypothesis. If $u_{il}=0$, the second equation of \eqref{h:eq1} in coordinate $l$ implies that every row with positive inner product with $u_i$ also vanishes there. Thus intersecting supports coincide. In any common support class choose a smallest positive entry $u_{il}$. The left-hand coordinate of the tangential equation is nonpositive by monotonicity of $b$ (it equals $u_{il}(b(u_{il})-D_i)$ and $D_i$ is a weighted mean of the $b(u_{il'})$). Each other row in the class contributes strictly positively to the right, since $0<C_{ij}<1$ and $u_{jl}\ge u_{il}$. Thus the distinct lines are orthogonal. This reduces to the second condition.

\subsection{The second condition}

Set $\eta=10^{-5}$ and suppose $\|C\|\le\eta$. Unsubscripted matrix norms are operator norms, and $\|\cdot\|_F$ is the Frobenius norm. In particular $n\le k$. Summing the first equation of \eqref{h:eq1} gives
\[
(\gamma+n)\delta=\gamma k-\sum_iA_i+\sum_{i\ne j}r_j\phi(C_{ij})\ge0 ,\qquad\text{since }A_i\le\gamma\text{ and }n\le k.
\]
Set $a=1+\delta/\gamma$, $\rho_i=r_i/a$ and $\mathbf R=\operatorname{diag}(\rho_i)$. Then
\begin{equation}\label{h:eq2}
.87\le(\delta+A_i)/(\gamma+\delta)-\eta^2\le\rho_i\le(\delta+A_i)/(\gamma+\delta)\le1 .
\end{equation}
Indeed use the upper bound first, then $\phi(t)\le\gamma t^2$ and $\sum_jC_{ij}^2\le\eta^2$. Write $\lambda=1/a\in(0,1]$. The matrix equation is
\begin{equation}\label{h:eq3}
\lambda\mathbf Z=\Lambda U,\qquad\Lambda=\alpha(C)\mathbf R-\operatorname{diag}\Big(\sum_j\rho_jC_{ij}\alpha(C_{ij})\Big),
\end{equation}
where $\mathbf Z$ has the rows $Z_i$.

In fact $\lambda\ge.88$. If $n=k$, the summed equation gives $\delta\le\gamma-1/2+\gamma\eta^2$ since $\sum_ir_i\le k$. If $n<k$, some line was repeated, that is, carries at least two original rows. At such a line the merged row $w_i$ has a positive semidefinite residual Hessian $N_i$ (Lemma~\ref{lem:necessity}), and so does its restriction to $\mathcal V$. By \eqref{eq:kernel-derivs}, with $\tr[s(I-uu^T)+pp^T/s]=ks$, the trace of $PN_i$ over $\mathcal V$, multiplied by $r_i/k$, equals
\begin{equation}\label{h:eq4}
\sum_jr_j\,s(G_{ij})-\sum_ls(u_{il})=1+D_i-Pr_i-\sum_{j\ne i}r_jC_{ij}\alpha(C_{ij}).
\end{equation}
The equality with the right side is \eqref{eq:Bi}. Semidefiniteness forces $r_i\le1$ (since $D_i\le\gamma=P-1$). By \eqref{h:eq2}, $r_i\ge(\delta+1/2)/\gamma-a\eta^2$, hence $\delta\le(\gamma-1/2+\gamma\eta^2)/(1-\eta^2)$, giving the asserted $.88$ in both cases.

Some elementary estimates used below are
\begin{equation}\label{h:eq5}
\|U\|\le1.001,\qquad\|\Lambda-C\mathbf R\|\le3\eta^2,\qquad\|\Lambda\|\le1.001\,\eta,\qquad\|\mathbf Z\|\le1.2\,\eta .
\end{equation}
Indeed $|\alpha(t)-t|\le|t|^3$ and the row and column sums of $|C_{ij}|^3$ are at most $\eta^3$. The diagonal correction is bounded by $2\eta^2$. We use $\|M\|\le\sqrt{\|M\|_1\|M\|_\infty}$, by weighted Cauchy-Schwarz, with the maximum column and row sums. On any off-diagonal rectangular block $I,J$ with disjoint indices, $\|(\Lambda-C\mathbf R)_{IJ}\|_F\le\eta^2\|C_{IJ}\|_F$ because $|\alpha(t)-t|\le|t|^3\le\eta^2|t|$ for $|t|\le\eta$ and $\mathbf R\le I$.

\subsubsection{Separating rows near axes}

Call a row \emph{large} if its largest absolute coordinate $x$ is at least $.73$. Put $s=\sqrt{1-x^2}$. The norm of $Z_i$ is the weighted standard deviation of $b(u_{il})$ with weights $u_{il}^2$. Comparing the largest coordinate with the rest gives
\[
\|Z_i\|\ge xs\,(b(x)-b(s))\ge xs\,(x^2-s^2)/6 .
\]
Here the other coordinates have magnitude at most $s$, and we used the first nonconstant coefficient of $b$. Thus $s\le151\eta$ by \eqref{h:eq5}, then $x>.999$, and reusing the inequality gives $s\le8\eta$. The large coordinates are in distinct columns since column squared norms are at most $1+\eta$. Permute and sign so that the large rows come first with positive diagonal, partitioning
\[
U=\begin{pmatrix}U_{11}&U_{12}\\U_{21}&U_{22}\end{pmatrix},\qquad C_{\mathcal P\mathcal M}=U_{11}U_{21}^T+U_{12}U_{22}^T .
\]
Here $U_{11}$ is square and $C_{\mathcal P\mathcal M}$ is the cross block of $C$. Use the index sets $\mathcal P$ and $\mathcal M$ for the large and the remaining rows, and write $\mathbf D_{\mathcal P},\mathbf D_{\mathcal M}$ for the diagonal matrices of the $D_i$.

On large rows $.56\le D_i\le\gamma$. Indeed $D_i\ge x\alpha(x)-x^2$ and $\alpha(x)=P-\alpha(s)\ge P-2s$. Also
\begin{equation}\label{h:eq6}
\big\|[\,U_{11}-I,\ U_{12}\,]\big\|\le5\eta .
\end{equation}
To see this, retain just the entries outside the large diagonal in $\mathbf Z_{\mathcal P}$. Its norm is at most $2.4\eta$ by \eqref{h:eq5} and diagonal deletion. The corresponding part of $T(U_{\mathcal P})$ has norm at most $100\eta^2$, since its absolute row sums are at most $(8\eta)^3$ and column sums at most $8\eta(1+\eta)$. Divide the difference rowwise by $D_i$ and add back the diagonal error $1-x\le64\eta^2$.

We show $C_{\mathcal P\mathcal M}=U_{12}=U_{21}=0$. Empty blocks require no argument, except that if all rows are large, $U_{12}=0$ follows directly from the first inequality below. Write $h_0=\|C_{\mathcal P\mathcal M}\|_F$. The top right part of \eqref{h:eq3} gives
\[
\big\|\lambda\mathbf D_{\mathcal P}U_{12}+C_{\mathcal P\mathcal M}\mathbf R_{\mathcal M}U_{22}\big\|_F\le(64\eta^2+1.001\eta)\|U_{12}\|_F+2\eta^2h_0 .
\]
Indeed the omitted terms are $\lambda T(U_{12})$, $\Lambda_{\mathcal P\mathcal P}U_{12}$, and the cross-block error from \eqref{h:eq5}. Thus $\|U_{12}\|_F\le2.1\,h_0$. From $C_{\mathcal P\mathcal M}^T=U_{21}U_{11}^T+U_{22}U_{12}^T$ and \eqref{h:eq6}, $\|U_{21}\|_F\le3.2\,h_0$ and $\|U_{21}\|\le7\eta$. Substituting for $U_{12}$ gives
\begin{equation}\label{h:eq7}
\big\|U_{21}-C_{\mathcal P\mathcal M}^T-\mathbf R_{\mathcal M}C_{\mathcal P\mathcal M}^T(\lambda\mathbf D_{\mathcal P})^{-1}\big\|_F\le40\,\eta\,h_0 .
\end{equation}
In detail, replacing $U_{21}U_{11}^T$ by $U_{21}$ costs at most $16\eta h_0$, replacing $U_{12}$ by $-(\lambda\mathbf D_{\mathcal P})^{-1}C_{\mathcal P\mathcal M}\mathbf R_{\mathcal M}U_{22}$ inside $U_{22}U_{12}^T$ costs at most $5\eta h_0$, and replacing $U_{22}U_{22}^T$ by $I$ costs at most $3\eta h_0$ since $\|U_{22}U_{22}^T-I\|\le\eta+49\eta^2$.

The lower left part of \eqref{h:eq3} gives
\[
\big\|\lambda\mathbf D_{\mathcal M}U_{21}+C_{\mathcal P\mathcal M}^T\mathbf R_{\mathcal P}\big\|_F\le12\,\eta\,h_0 .
\]
Indeed $T(U_{21})$ costs at most $49\eta^2\|U_{21}\|_F$, $\Lambda_{\mathcal M\mathcal M}U_{21}$ costs at most $1.001\eta\|U_{21}\|_F$, and replacing $\Lambda_{\mathcal M\mathcal P}U_{11}$ by $C_{\mathcal P\mathcal M}^T\mathbf R_{\mathcal P}$ costs at most $(5\eta+2\eta^2)h_0$. Inserting \eqref{h:eq7} makes the bound at most $40\eta h_0$. But the resulting matrix has entries $(C_{\mathcal P\mathcal M})_{ij}$ times
\[
\rho_i+\lambda D_j+D_j\rho_j/D_i\qquad(i\in\mathcal P,\ j\in\mathcal M),
\]
which are factors at least $.87$. Hence $h_0=0$ as claimed.

\subsubsection{The large block is exactly the identity}

Here are details to exclude an infinitesimal skew or symmetric displacement. Set $\mathsf J=U_{11}-I$, $j_F=\|\mathsf J\|_F$, $C_{\mathcal P}=U_{11}U_{11}^T-I$. Then
\[
\|\operatorname{diag}(\mathsf J)\|_F\le8\eta\,j_F,\qquad\|C_{\mathcal P}-\mathsf J-\mathsf J^T\|_F\le5\eta\,j_F,\qquad\|C_{\mathcal P}\|_F\le2.001\,j_F .
\]
The first bound uses $1-x\le s^2$, the second \eqref{h:eq6}. Each $|\gamma-D_i|\le4s$ by the large-coordinate estimate and $\alpha(s)\le2s$. Thus
\[
\big\|\lambda\gamma\mathsf J+(\mathsf J+\mathsf J^T)\mathbf R_{\mathcal P}\big\|_F\le100\,\eta\,j_F .
\]
For explicit bookkeeping, outside the diagonal $\mathbf Z_{\mathcal P}+\gamma\mathsf J$ on the first columns costs at most $(32\eta+64\eta^2)j_F$. On the diagonal, $|Z_{ii}|=x|b(x)-D_i|\le\gamma s^2$, so including $\gamma\mathsf J$ costs at most $16\eta j_F$. For the right side of \eqref{h:eq3}, $\|\Lambda_{\mathcal P\mathcal P}-C_{\mathcal P}\mathbf R_{\mathcal P}\|_F\le(\eta^2+2\eta)\|C_{\mathcal P}\|_F$ by bounding each diagonal correction by $2\eta$ times its row norm in $C_{\mathcal P}$. Multiplication by $U_{11}$, replacing $U_{11}$ by $I$ in $C_{\mathcal P}\mathbf R_{\mathcal P}U_{11}$, and dropping $\mathsf J\mathsf J^T$ together cost at most $21\eta j_F$. Right multiply the displayed estimate by $\mathbf R_{\mathcal P}^{-1}$ and take the Frobenius inner product with $\mathsf J$. The left side matrix has inner product at least $\lambda\gamma j_F^2$ because $\langle\mathsf J+\mathsf J^T,\mathsf J\rangle=\|\mathsf J+\mathsf J^T\|_F^2/2$. This forces $j_F=0$.

\subsubsection{A common rotation rules out the remaining block}

Suppose there are remaining rows. Restrict $U,C,\mathbf R,\mathbf Z,\Lambda$ to this block and its columns, so that \eqref{h:eq3} still holds. Take the largest absolute entry, say $x=u_{il}>0$ by signs. Set $e=e_l$, $u=u_i$, $s=\sqrt{1-x^2}$, $v=(e-xu)/s$ and $b_*=b(x)$. We use
\begin{equation}\label{h:eq8}
\phi(x)/x^2<.5271,\qquad b_*<.23\,x^2,\qquad b_*<.19\,x^2\ \text{ if }x\le.5 .
\end{equation}
By the positive series it suffices to check $.73$ and $.5$. For example $\alpha(.73)<.81833$ and $\alpha(.5)<.52360$, by the alternating sine polynomial through degree $7$ as lower bound at those proposed upper endpoints. For the first estimate one can use $\sqrt{1-.73^2}<.68345$ and the same arcsine bound. Consequently $A_j\le.5271$ and \eqref{h:eq2} gives $\max_j\rho_j/\rho_i\le1.055$ within this block.

Rotate all these rows in the $u,v$ plane with unit angular speed, fixing orthogonal directions. Student pair terms and lengths are constant. The quantity to maximize locally is the attraction $\sum_{jl}\rho_j\phi(u_{jl})$. Subtracting the constant quadratic contribution $\sum_{jl}\rho_ju_{jl}^2/2$ makes its component derivatives $T$. In the rotating block all arguments have magnitude below one. The second derivative is
\begin{equation}\label{h:eq9}
\sum_{ja}\rho_jT'(u_{ja})\dot u_{ja}^2-u^T\mathbf Mu-v^T\mathbf Mv,\qquad\mathbf M=U^T\mathbf RT(U).
\end{equation}
Indeed the acceleration is minus the projection onto the rotation plane. The matrix $\mathbf M$ is symmetric by stationarity under all common rotations in this block (the first variation pairs $\mathbf M$ with every skew matrix).

Every term in the sum is nonnegative. Just row $i$ contributes $\rho_i\mathcal Q$ where
\[
\mathcal Q=\sum_aT'(u_{ia})v_a^2\ge s(1-s)+\frac{3x^2}{s^2}\big(D_i-x^2b_*\big).
\]
Here $T'(t)\ge3b(t)$ termwise and $T'(x)s^2=s(1-s)$. Minimizing this lower bound minus $D_i$ over $x^2b_*\le D_i\le b_*$ gives
\begin{equation}\label{h:eq10}
\mathcal Q-D_i\ge s(1-s)-\max\{x^2,1-3x^2\}\,b_*>1.21\,b_* .
\end{equation}
For $x\le.5$ use $s(1-s)=x^2s/(1+s)>.46x^2$ and \eqref{h:eq8}. For $.5\le x\le.73$ use $s/(1+s)>.405$ and the maximum at most $.533$.

To bound the acceleration terms with errors proportional to $b_*$ even in high dimension, put $\mathsf c=Ce_i$ in row index space. We have
\[
\|\mathsf c\|\le2b_*,\qquad\|T(U)u\|\le8b_* .
\]
Indeed $\|Z_i\|\le b_*$ by the variance formula. By \eqref{h:eq3} and the minimum singular value of $U$ on row combinations, $\|\Lambda_{i,:}\|\le b_*/\sqrt{1-\eta}$. Its off-diagonal entries have magnitude at least $.87|\mathsf c_j|$. Also $\|\Lambda e_i\|\le2\|\mathsf c\|$ by \eqref{h:eq3}, using $|\alpha(t)|\le(1+\eta^2)|t|$ here and the diagonal bound $2\eta\|\mathsf c\|$. Now $T(U)u=(\operatorname{diag}(D)+\Lambda/\lambda)(e_i+\mathsf c)$, where $\operatorname{diag}(D)$ denotes the diagonal of the $D_j$'s. This gives the second bound using $D_j\le b_*$ and \eqref{h:eq5}.

It follows that
\[
|u^T\mathbf Mu-\rho_iD_i|\le8\eta\,b_*,\qquad|u^T\mathbf Me-\rho_ixb_*|\le2\eta\,b_*,\qquad e^T\mathbf Me\le1.055\,\rho_i(1+\eta)\,b_* .
\]
Use $Uu=e_i+\mathsf c$, $\|\mathsf c\|\le\eta$, and $\|T(U)e\|\le b_*\|Ue\|$. Substitution of $v$ gives
\[
u^T\mathbf Mu+v^T\mathbf Mv\le\rho_iD_i+\frac{\rho_i(1.055(1+\eta)-x^2)+12\eta}{1-x^2}\,b_*<\rho_i\big(D_i+1.13\,b_*\big),
\]
using $D_i\le b_*$, $\rho_i\ge.87$ and $1-x^2>.467$. By \eqref{h:eq10} the second derivative in \eqref{h:eq9} is positive. The attraction enters $\mathcal F$ with a minus sign and the student interactions are constant under this rotation, so the Hessian has a negative direction. This is a contradiction.

\subsubsection{Conclusion}

Thus all directions are distinct coordinate axes after merging. Then $A_i=\gamma$, $r_i=1+\delta/\gamma$, and $(\gamma+n)\delta=\gamma(k-n)$. If $n<k$, every length exceeds one, violating \eqref{h:eq4} at the repeated line. If $n=k$, the lengths are one and the fit is exact by Lemma~\ref{lem:exactfit}. This contradicts positive loss and completes both restricted results, and with them the proof of Theorem~\ref{thm:restricted-abs}. \hfill$\square$